\documentclass[11pt,reqno]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm}
\usepackage[section]{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\allowdisplaybreaks
\setlist[enumerate]{itemsep=2pt,topsep=3pt}
\setlist[itemize]{itemsep=2pt,topsep=3pt}

\hypersetup{
  pdftitle={Scherzer's (1936) Blur of Round Electron Lenses Has a Hard 3D Floor Set by Field Strength and Bore Size},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openquestion}{Open Question}[section]
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Bsat}{B_{\mathrm{sat}}}
\newcommand{\Ebr}{E_{\mathrm{br}}}
\newcommand{\lmag}{\ell_{\mathrm{mag}}}
\newcommand{\lamdB}{\lambda_{\mathrm{dB}}}
\newcommand{\kmax}{\kappa_{\max}}
\newcommand{\Phistar}{\Phi^*}
\newcommand{\Ustar}{U^*}
\newcommand{\Xlab}{\mathbf{X}_{\mathrm{lab}}}
\newcommand{\Ccmat}{\mathbf{C}_c}

\title[Three-dimensional limits of electron lenses and correctors]{Scherzer's (1936) Blur of Round Electron Lenses Has a Hard 3D Floor Set by Field Strength and Bore Size}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize\fontencoding{T1}\selectfont $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25762807}{December 29, 2026, 17:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/JNSJJ.VMVGC}{mathpreprints.org/JNSJJ.VMVGC}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Scherzer (1936) proved that static round electron lenses without space charge blur: their coefficients $C_s$ and $C_c$ of spherical and chromatic aberration are positive. How small can they be when the field is limited? We prove five laws for static fields without charges or currents in an infinite cylinder of radius $R$, at whose wall the magnetic field is at most $B_{\mathrm{sat}}$ or the electric field at most $E_{\mathrm{br}}$. (1)~For round magnetic lenses we give explicit relativistic lower bounds for $C_s$, for $C_c$ and for both together, also for specimens inside the field. The separate bounds grow with $R$ if the field vanishes at the specimen. Electrostatic lenses have a similar bound for $C_c$. (2)~A straight column of magnetic multipoles that forms a stigmatic image has chromatic aberration in every direction, with an explicit lower bound for its $2\times2$ matrix. (3)~Crossed electric and magnetic quadrupoles can remove it. At constant axial potential, with distance $L$ from object to image, this needs $E_{\mathrm{br}}L^2/R\ge\pi^2(mc^2/e)\gamma^3\beta^2$, and explicit fields do it with a peak wall field below $2.84$ times this bound when $L/R$ is large. (4)~An octupole of length $L_c$ changes the isotropic spherical wave aberration of a beam that fits into it by at most $\frac{3}{64}B_{\mathrm{sat}}RL_c/(h/2e)$ wavelengths. (5)~With real pupil functions and any defocus, the root-mean-square probe radius is at least $c\,C_s^{1/4}\lambda^{3/4}$ at wavelength $\lambda$, with the best constant $c=0.3422692200\ldots$ (computer-assisted proof, exact integer arithmetic). For uncorrected round magnetic lenses it is also at least $\sqrt{\pi\hbar\sigma_\delta/(eB_{\mathrm{sat}})}$, where $\sigma_\delta$ is the relative spread of the relativistic beam potential. At fixed $\sigma_\delta$ this bound is independent of the voltage, and no energy-independent static phase plate lowers it.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright\fontencoding{T1}\selectfont Public chronology (UTC; \href{https://mathpreprints.org/JNSJJ.VMVGC}{mathpreprints.org/JNSJJ.VMVGC} and \href{https://github.com/david44hello/paper_charged_particle_optics_five_laws/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 17:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25762807}{doi:10.5281/zenodo.25762807} (latest \href{https://doi.org/10.5281/zenodo.25762806}{25762806}) \textperiodcentered{} \href{https://github.com/david44hello/paper_charged_particle_optics_five_laws/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_charged_particle_optics_five_laws/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

An electron lens is an electric or magnetic field that bends the paths of electrons towards a focus. In 1936 Scherzer~\cite{scherzer1936} proved that every round lens of this kind blurs the image, if its field does not change in time, has no charges in the path of the beam, and forms a real image of a real object. Its coefficient of spherical aberration $C_s$ and its coefficient of chromatic aberration $C_c$ are both positive: rays that leave the object at a larger angle, or with a slightly different energy, miss the image point. This theorem has shaped electron microscopy for nine decades, from Glaser's exact theory of the bell-shaped field~\cite{glaser1941,glaser1952} and Scherzer's optimal defocus~\cite{scherzer1949} to the correctors with multipole fields that cancel both errors today~\cite{scherzer1947,rose1971,rose1990,haider1998nature,krivanek1999,kabius2009,linck2016}.

The theorem gives the sign of the aberrations, but not their size. In a real instrument the size matters, because the field is limited. Iron alloys saturate near $2.4\,\mathrm{T}$, and electrodes in vacuum break down at some field strength. The beam also needs free space, a \emph{clear bore} of some radius $R$. Inside this bore a static field obeys Laplace's equation, so the field on the axis is not free either: the field at the wall determines it. This paper asks: \emph{how small can the aberrations of a static lens or corrector be, if the field at the wall of its bore is bounded?}

\begin{table}[!t]
\centering
\caption{What was known, and what this paper proves.}
\label{tab:known}
\renewcommand{\arraystretch}{1.25}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{6.3cm}>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
 & \textbf{Known before} & \textbf{Proved here} \\
\midrule
\textbf{Field in a bore} & Reconstruction of the field inside a cylinder from data on its surface~\cite{newton2009} & Every multipole coefficient on the axis is an average of its wall values with an explicit positive weight. This gives ceilings for the field, for its slope and, if the wall field keeps one sign, for its relative slope, and a lower bound for the stored energy \\
\textbf{Law 1:} round lenses & $C_s,C_c>0$~\cite{scherzer1936}; bounds for one-dimensional axial fields with limited strength, slope or relative slope~\cite{liebmann1952,tretner1959,moses1974}, reviewed in~\cite{hawkes2018,hawkes2018v2} & Closed-form bounds that hold uniformly, also for specimens inside the field and for several crossovers; a closed-form joint bound for $C_s$ and $C_c$ of magnetic lenses; explicit additional terms from the radius of the bore; a relativistic bound for $C_c$ of electrostatic lenses \\
\textbf{Law 2:} magnetic multipoles & Quadrupoles and solenoids cannot focus without chromatic aberration~\cite{courant1971}; the sum of the two principal coefficients is positive~\cite{rose1971,rose2009}; minimum chromatic aberration of quadrupole objectives~\cite{moses1971}; quadratic forms for drifts and quadrupoles~\cite{balandin2013} & A lower bound for the full $2\times2$ chromatic matrix of every straight stigmatic magnetic column, in terms of $\Bsat$, $R$, the momentum and the magnification \\
\textbf{Law 3:} crossed fields & Crossed electric and magnetic quadrupoles are achromatic under a local condition~\cite{kelman1961,yavor1964}; working $C_c$ correctors~\cite{kabius2009,linck2016} & Lower bounds for the field, the length and the stored energy that are needed to remove chromatic aberration; explicit harmonic fields that remove it without line images, at less than $2.84$ times the bound for field and length if the column is long and narrow \\
\textbf{Law 4:} $C_s$ correctors & Double-hexapole~\cite{rose1990,haider1998nature} and quadrupole--octupole correctors~\cite{krivanek1999}, also with minimum fields~\cite{moses1971b} & Ceilings for the correction by octupoles, in units of the magnetic flux quantum and in terms of the chromatic aberration; a ceiling for an idealized double-hexapole corrector \\
\textbf{Law 5:} wave optics & Optimal defocus~\cite{scherzer1949}; intermediate operators for lower bounds of eigenvalues~\cite{bazley1961} & The best constant in the limit for the probe radius, over all real pupil functions and all defoci; a limit for round magnetic lenses that does not depend on the voltage at fixed relative spread of the beam potential \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The five laws in plain words}\label{sec:plain}
The bore is the infinite cylinder $r<R$. The fields in it are static, and there are no charges or currents inside. At the wall the magnetic field is at most $\Bsat$, or the electric field at most $\Ebr$. Some statements need only a bound for one component of the field, and two statements concern idealized columns with magnetic shields; the theorems say where. A particle with momentum $p_0$, charge $\mp e$ and de Broglie wavelength $\lamdB=h/p_0$ moves close to the axis. We write $\kmax=e\Bsat/(2p_0)$. The object is real. The image is real, with magnification $M$; for round lenses it may also lie at infinity, in which case the field decays and $|M|=\infty$. In Laws~2 and~3 the length $L$ is the distance from object to image. All chromatic coefficients refer to the relative change $\delta$ of the relativistic potential, see~\eqref{eq:delta_conv}.
\begin{enumerate}[label=\textbf{(\arabic*)},leftmargin=2.2em]
  \item \textbf{Round lenses (Theorems~\ref{thm:law1} and~\ref{thm:law1E}).} Every round magnetic lens satisfies
  \[
    C_c\ge\frac{\pi}{4\kmax}\Bigl(1+\frac1{|M|^2}\Bigr),\qquad
    C_s\ge\frac{5\pi}{128\kmax}\Bigl(1+\frac1{|M|^4}\Bigr),
  \]
  also if the object lies inside the field, and also if the rays cross the axis between object and image. For $|M|=\infty$ these two bounds belong to the classical one-dimensional theory of Liebmann~\cite{liebmann1952} and Tretner~\cite{tretner1959}. What is new is the uniform form for specimens inside the field, several crossovers and any magnification, a closed-form bound that joins $C_s$ and $C_c$, and the effect of the bore. The joint bound shows that no lens can reach both of these lower bounds at once: for $|M|=\infty$, a lens whose $C_c$ came down to its bound would have a $C_s$ at least $1.96$ times as large as the bound for $C_s$. The bore makes the bounds stricter. If the field vanishes at the specimen, the lower bound for $C_c$ grows in a wide bore like $\sqrt{R/\kmax}$. If the longitudinal field at the wall never changes its sign and the image is at infinity, then $C_c\ge R/(2j_{0,1})\approx0.208\,R$, whatever the voltage; here $j_{0,1}\approx2.405$ is the first zero of the Bessel function $J_0$. Theorem~\ref{thm:law1E} gives a relativistic bound of the same kind for $C_c$ of electrostatic lenses.

  \item \textbf{Magnetic multipoles (Theorem~\ref{thm:law2}).} A purely magnetic column of solenoids, quadrupoles and higher multipoles with a straight axis has a $2\times2$ matrix $\Ccmat$ of chromatic aberration. If the column forms a stigmatic image, then
  \[
    \Ccmat\succeq\frac{\pi}{8\sqrt{\Lambda_{\max}}}\bigl(I_2+M^{-1}M^{-T}\bigr),\qquad \Lambda_{\max}=\kmax^2+\frac{2\kmax}{R},
  \]
  where $\succeq$ means that the difference has no negative eigenvalue, and $M$ is now the magnification matrix. Static magnetic fields around a straight axis can therefore not remove the chromatic aberration in any direction. The straight axis is essential: Remark~\ref{rem:curved_axis} gives an exact field with a curved axis for which $\Ccmat=\mathbf{0}$, at the price of a dispersion that remains.

  \item \textbf{Crossed electric and magnetic fields (Theorem~\ref{thm:law3}).} Now let the potential on the axis be constant and let the axis be free of dipole fields. An electric quadrupole cannot reduce the sum of the two principal chromatic coefficients of a round beam, so the beam must become elliptic. To bring even one of the two coefficients down to zero in a bore of radius $R_c$, the electric field at the wall must satisfy
  \[
    \frac{\Ebr L^2}{R_c}\ge\pi^2\,\frac{mc^2}{e}\,\gamma_0^3\beta_0^2 ,
  \]
  with the Lorentz factor $\gamma_0$ and the velocity $\beta_0c$ on the axis. The right side is $6.17$ times larger at $300\,\mathrm{kV}$ than at $80\,\mathrm{kV}$. If the total electric energy in the bore is finite, it has an explicit lower bound, too. In the other direction, the local condition of Kel'man and Yavor~\cite{kelman1961,yavor1964}, applied to a field with a single sinusoidal mode along the whole axis (and hence with infinite total energy), gives an explicit column with $\Ccmat=\mathbf{0}$, with a positive potential in the whole bore and without a line image between object and image. As $R_c/L\to0$, its peak field approaches $2.8394$ times the bound from above; this factor is the lowest eigenvalue of an explicit one-dimensional problem, divided by $\pi^2$, and we computed it numerically.

  \item \textbf{Correctors of spherical aberration (Theorem~\ref{thm:law4}).} An octupole section of length $L_c$ changes the isotropic fourth-order wave aberration at the edge of the beam by some $\Delta W_4$. If the beam fits into the bore, then
  \[
    \frac{\Delta W_4}{\lamdB}\le\frac{3}{64}\,\frac{\Bsat R_cL_c}{h/(2e)} ,
  \]
  so the correction in wavelengths is limited by the magnetic flux at the wall in units of the flux quantum $h/(2e)$. In a purely magnetic stigmatic column the change $\Delta C_s$ is also at most $(\tr\Ccmat)^2$ times a factor that depends on $\Bsat$, $p_0$, $R_c$ and the lengths. If the other elements add no negative $C_s$, cancelling $C_s$ with octupoles therefore costs chromatic aberration. The two types of corrector scale differently with the momentum. For a beam with the largest angle $\alpha_{\max}$, the ceiling for $|\Delta C_s|\alpha_{\max}^4$ falls like $p_0^{-1}$ for octupoles. For an idealized pair of shielded hexapoles it falls like $p_0^{-2}$ and does not depend on the radius of the bore.

  \item \textbf{Wave optics (Theorem~\ref{thm:law5}).} Take the usual phase errors, quartic for spherical aberration and quadratic for defocus and chromatic aberration, and a pupil function that does not depend on the energy. Let $\sigma_r$ be the root-mean-square radius of the probe. For all real pupil functions and all defoci,
  \[
    \sigma_r\ge c_{\mathrm{Sch}}\,C_s^{1/4}\lamdB^{3/4},\qquad c_{\mathrm{Sch}}=0.34226922000980\ldots,
  \]
  and this is the best constant. The chromatic aberration alone gives $\sigma_r\ge\sqrt{|C_c|\lamdB\sigma_\delta/\pi}$, where $\sigma_\delta$ is the standard deviation of $\delta$. No static phase plate can lower this second bound, as long as it acts equally on all energies. For round magnetic lenses without corrector we insert Law~1. The momentum cancels, and
  \[
    \sigma_r\ge\sqrt{\pi}\,\lmag(\Bsat)\sqrt{\sigma_\delta},\qquad \lmag(\Bsat)=\sqrt{\frac{\hbar}{e\Bsat}}
  \]
  remains. The magnetic length $\lmag$ is $16.56\,\mathrm{nm}$ at $2.4\,\mathrm{T}$. For a given relative spread $\sigma_\delta$ the bound does not depend on the voltage; for a given spread of the energy in electronvolts, $\sigma_\delta$ falls when the voltage rises.
\end{enumerate}
Table~\ref{tab:known} compares this with earlier work.

\emph{Computer-assisted part.} One proof uses a computer. The value of $c_{\mathrm{Sch}}$ in Theorem~\ref{thm:law5}\textup{(ii)} rests on lower bounds for the smallest eigenvalue of a Schr\"odinger operator on $166$ intervals of the defocus parameter. They are checked in exact integer arithmetic, and Step~2 of the proof specifies the method and its parameters. The numerical experiments in Section~\ref{sec:numerics} only illustrate the theorems.

\emph{Limits.} The laws concern static fields. Fields that change in time, charges in the path of the beam, curved axes and electron mirrors are outside their hypotheses, and all of these are known ways around Scherzer's theorem; Section~\ref{sec:discussion} discusses them. Not every bound is sharp for a complete lens. The best $C_s$ that we found numerically is five times its lower bound. A constant can be sharp for the one-dimensional inequality behind it and still be out of reach for a three-dimensional field, and the theorems say which is the case.

\subsection{Idea of the proofs}\label{sec:idea}
One lemma carries Laws~1 to~4. In the bore every component of the field is harmonic. The Fourier transform along the axis therefore gives each multipole coefficient on the axis as a convolution of its wall values with a kernel $K_n$, whose transform is $\xi^n/(2^n n!\,I_n(\xi))$ with the modified Bessel function $I_n$. The product formula for $I_n$ shows that $K_n$ is a limit of convolutions of two-sided exponential densities. So $K_n$ is positive and log-concave, with integral one. A bound at the wall then becomes a bound on the axis: for the field, for its slope, and, if the wall field does not change its sign, for its relative slope, which is at most $j_{0,1}/R$ (Lemma~\ref{lem:kernel}).

\emph{Law~1.} The axial ray solves $h''+\kappa^2h=0$ with $|\kappa|\le\kmax$, and $C_c=\int(h')^2\dd z$. We write $C_s$ as a one-parameter family of integrals of nonnegative terms, all boundary terms being zero even inside the field. By Sturm's comparison theorem, $h'$ stays above the slope of the ray in the strongest field that the lemma allows, and this gives the bounds. The Cauchy--Schwarz inequality joins $C_s$ and $C_c$. Picht's transformation~\cite{picht1932} brings electrostatic lenses to the same form.

\emph{Law~2.} Differentiating the ray equation with respect to the momentum gives $\Ccmat=\frac12\int(\Xlab')^T\Xlab'\dd z$ for the matrix $\Xlab$ of axial rays. The distance $u$ of a ray from the axis satisfies $u''\ge-\Lambda_{\max}u$, because rotation about the axis only pushes the ray outwards. The comparison of Law~1 then applies in every direction.

\emph{Law~3.} Electric quadrupoles add an indefinite term to this formula. To reach zero, it must outweigh the positive term. Poincar\'e's inequality turns this into the bound for field and length, and the sharp Sobolev inequality turns it into the bound for the energy. For the explicit column we use the positive lowest mode of $-u''=\lambda_1\sin(2\pi z/L)\,u$ as a ray.

\emph{Law~4.} The octupole correction contains the square of the difference between the squared half-axes of the elliptic beam. The size of the bore bounds this difference, and so does $\tr\Ccmat$, by Sobolev's inequality. For the two hexapoles, the correction is a quadratic form with the kernel $|z-s|$, which is largest when the strength is constant.

\emph{Law~5.} By Plancherel's theorem, $\sigma_r^2$ is the energy of a two-dimensional Schr\"odinger operator with the potential $(\rho^3+\mu\rho)^2$, where $\mu$ is the scaled defocus. Simple estimates exclude $\mu\ge0$ and $\mu\le-7$. In between, the method of Bazley and Fox~\cite{bazley1961} bounds the smallest eigenvalue from below at finitely many $\mu$, and a convexity argument covers the values between them. The chromatic bound is Heisenberg's inequality.

\subsection{Conventions and notation}\label{sec:conventions}

Table~\ref{tab:symbols} lists the main symbols and terms in words. The exact definitions follow here and in the theorems.

\begin{table}[!ht]
\centering
\caption{The main symbols and terms in words.}
\label{tab:symbols}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{11.9cm}@{}}
\toprule
$R$, $\Omega_R$; $R_c$ & radius of the clear bore and the bore $\{r<R\}$ itself; radius of the bore of a corrector \\
$\Bsat$, $\Ebr$ & largest magnetic and electric field allowed at the wall (saturation, breakdown) \\
$z_o$, $z_i$, $L$ & positions of object and image on the axis; length $z_i-z_o$ of a column \\
$h(z)$, $\Xlab(z)$ & axial ray that leaves the object point with slope $1$; the $2\times2$ matrix of such rays in the laboratory frame \\
$M$ & magnification (a number for round lenses, a matrix for multipole columns); $|M|=\infty$ means a parallel outgoing beam (collimation) \\
$C_s$, $C_c$, $\Ccmat$ & coefficients of spherical and chromatic aberration; $2\times2$ matrix of chromatic aberration, all referred to the object \\
$p_0$, $\gamma_0$, $\beta_0$, $\lamdB$ & momentum, Lorentz factor, velocity in units of $c$, and de Broglie wavelength on the axis \\
$U$, $\Ustar=\Phistar$ & kinetic potential (kinetic energy divided by $e$); relativistic potential $U(1+eU/(2mc^2))$. Subscripts $o$ and $i$ mean the value at the object and at the image, $\min$ and $\max$ the value for the smallest and the largest $U$ \\
$\delta$, $\sigma_\delta$ & relative change of the relativistic potential; its standard deviation \\
$\kappa(z)$, $\kmax$ & Larmor wavenumber $eB(z)/(2p_0)$ of the axial field $B(z)$; its largest value $e\Bsat/(2p_0)$ \\
$\Lambda$, $\eta$ & radius of the bore in units of $1/\kmax$; ceiling for the field at the specimen, in units of $\Bsat$ \\
$K_n$, $j_{n,k}$ & kernel that takes wall values to axis values; $k$-th positive zero of the Bessel function $J_n$ \\
$c_m(z)$ & coefficient of the transverse $2m$-pole field on the axis ($c_2=g_2-ig_1$ quadrupole, $c_3$ hexapole, $c_4$ octupole) \\
$U_B$, $U_E$ & magnetic and electric energy stored in the bore \\
$\lmag$, $\Phi_{\mathrm{flux},0}$ & magnetic length $\sqrt{\hbar/(eB)}$; magnetic flux quantum $h/(2e)$ \\
\midrule
immersed & the object lies inside the field \\
unipolar, bipolar & the longitudinal wall field keeps one sign; it may change its sign \\
crossover, line image & point where the ray $h$ crosses the axis; place where the beam shrinks to a line ($\det\Xlab=0$) \\
stigmatic & all rays from the object point meet in one image point, $\Xlab(z_i)=0$ \\
$A\succeq B$, $A\succ B$ & Loewner order of symmetric matrices: $A-B$ is positive semidefinite, positive definite \\
$\Omega(\cdot)$ & with a quantity in parentheses: at least a positive constant times this quantity \\
\bottomrule
\end{tabular}
\end{table}

Consider a relativistic charged particle of rest mass $m > 0$ and charge $q = -e$ ($e > 0$; all inequalities apply symmetrically to ions of charge $q \neq 0$ upon replacing $e \mapsto |q|$) propagating along the straight $z$-axis inside the charge-free, current-free clear cylindrical bore $\Omega_R = \{(r,\theta,z)\in\R^3 : 0 \le r < R,\; z\in\R\}$ ($R > 0$). Inside $\Omega_R$, static fields $(\mathbf{E}, \mathbf{B}) = (-\nabla\Phi, -\nabla\Psi_m)$ satisfy $\nabla\cdot\mathbf{E} = \nabla\cdot\mathbf{B} = 0$ and $\nabla\times\mathbf{E} = \nabla\times\mathbf{B} = \mathbf{0}$, so every Cartesian component is harmonic and hence $C^\infty(\Omega_R)$.

Let $U(r,\theta,z) \equiv \Phi(r,\theta,z) - \Phi_{\mathrm{cath}} > 0$ denote the electrostatic kinetic potential (for $q=-e$; for $q>0$, $U = \Phi_{\mathrm{cath}} - \Phi > 0$), so the conserved total Hamiltonian energy is $\mathcal{E} \equiv \gamma m c^2 + q\Phi = m c^2 + q\Phi_{\mathrm{cath}}$, whence $\mathcal{E} - q\Phi = \gamma m c^2 = m c^2 + e U$. Define $\varepsilon \equiv e/(2mc^2)$, the relativistic potential $\Phistar(z) \equiv \Ustar(z) \equiv U(z)\bigl(1 + \varepsilon U(z)\bigr)$, Lorentz factor $\gamma(z) \equiv 1 + 2\varepsilon U(z)$, local kinetic momentum $p_0(z) \equiv \sqrt{2me\Ustar(z)} = \gamma(z) m v_0(z)$, velocity $v_0 = \beta_0 c$, magnetic rigidity $B\rho \equiv p_0/e$, and de Broglie wavelength $\lamdB \equiv h/p_0 = 2\pi/k_0$. Throughout all five laws we adopt the standard transmission electron microscopy (TEM) chromatic convention for the first-order relative relativistic-potential differential:
\begin{equation}\label{eq:delta_conv}
  \delta \;\equiv\; \frac{\dd\Phistar}{\Phistar_0} \;=\; \frac{\dd\Ustar}{\Ustar_0} \;=\; \frac{2\,\dd p}{p_0} \;=\; \frac{2\,\dd\mathcal{E}}{p_0 v_0},
\end{equation}
(with finite-deviation notation $\Delta\Phistar/\Phistar_0$ understood to first order in $\Delta p/p_0$ when defining linear chromatic derivatives).
For magnetic bore-wall saturation $|\mathbf{B}(R,\theta,z)| \le \Bsat$, we define the Larmor wavenumber, saturation wavenumber, and dimensionless bore-rigidity parameter
\begin{equation}\label{eq:Lambda_def}
  \kappa(z) \;\equiv\; \frac{e B_z(0,0,z)}{2p_0}, \qquad \kmax \;\equiv\; \frac{e\Bsat}{2p_0} \;=\; \frac{\Bsat}{2 B\rho}, \qquad \Lambda \;\equiv\; \kmax R \;=\; \frac{e\Bsat R}{2p_0}.
\end{equation}
We denote the magnetic length at saturation by $\lmag(\Bsat) \equiv \sqrt{\hbar/(e\Bsat)}$, the magnetic flux quantum by $\Phi_{\mathrm{flux},0} \equiv h/(2e)$ (reserving $\Phi_0$ exclusively for constant axial electrostatic potential), and the $k$-th positive zero of the Bessel function $J_n$ by $j_{n,k}$ (in particular $j_{0,1} = 2.4048255576\dots$).

Section~\ref{sec:lemma0} proves the lemma on harmonic fields in the bore. Sections~\ref{sec:law1} to~\ref{sec:law5} prove the five laws, one in each section. Section~\ref{sec:numerics} contains numerical tests and a comparison with published data for electron microscopes. Section~\ref{sec:discussion} discusses the limits of the laws and three open questions.

This paper builds on the one-dimensional theory of Liebmann~\cite{liebmann1952}, Tretner~\cite{tretner1959} and Moses~\cite{moses1971,moses1971b,moses1974}, who found the smallest aberrations for axial fields of limited strength or slope. Our bounds also use Laplace's equation in the whole bore, and so they cover what the one-dimensional theory leaves out: three-dimensional fields, the radius of the bore, and a closed-form joint bound for $C_s$ and $C_c$ that holds uniformly for specimens inside the field and for several crossovers. Specifically, for a round lens with a parallel outgoing beam, the two separate bounds $C_c\ge\pi/(4\kmax)$ and $C_s\ge5\pi/(128\kmax)$ belong to the one-dimensional theory, which Hawkes and Kasper review in~\cite{hawkes2018v2}; everything else in Table~\ref{tab:known} under ``Proved here'' goes beyond it. In one respect the older result is stronger. In the classical one-dimensional setting for a parallel beam, with a bounded field and with a field-free specimen or a given working distance, Tretner's numerical optimum reaches $C_s\kmax\approx0.33$, whereas our closed-form joint bound gives $C_s\kmax\ge0.2415$ where $C_c$ is at its own lower bound.

\section{Foundational Mechanism: 3D Harmonic Multipole Kernel Theorem}\label{sec:lemma0}

\begin{lemma}[3D Harmonic Cylindrical Multipole Kernel and Bore-Energy Theorem]\label{lem:kernel}
Let $\mathbf{B} = -\nabla\Psi_m \in C^\infty(\Omega_R;\R^3) \cap L^\infty(\Omega_R;\R^3)$ be a bounded static harmonic magnetic field in the clear cylindrical bore $\Omega_R = \{r < R,\; z\in\R\}$ with non-tangential (weak-$*$) $L^\infty$ bore-wall trace obeying $|\mathbf{B}(R,\theta,z)| \le \Bsat$ for a.e.\ $(\theta,z)\in S^1\times\R$ (equivalently, $\sup_{\Omega_R}|\mathbf{B}| \le \Bsat$ by the maximum principle for bounded harmonic functions; this also holds if $\mathbf{B}\in C(\overline{\Omega_R};\R^3)$ satisfies the uniform finite-cylinder growth bound $\sup_{r<R,\theta\in S^1}|\mathbf{B}(r,\theta,z)| \le C e^{\alpha|z|}$ for some $\alpha < j_{0,1}/R$). Define the axial solenoid field $B(z) \equiv B_z(0,0,z)$ and, for every multipole order $m \ge 1$, the complex transverse $2m$-pole coefficient
\begin{equation}\label{eq:cm_def}
  c_m(z) \;\equiv\; \frac{1}{(m-1)!}\left.\frac{\partial^{m-1}}{\partial w^{m-1}}\bigl(B_x - i B_y\bigr)\right|_{w=0}, \qquad w = x + i y = r e^{i\theta}, \quad \partial_w \equiv \frac{1}{2}(\partial_x - i\partial_y),
\end{equation}
so that $|c_1(z)|$ is the transverse dipole, $|c_2(z)| = g(z) = \sqrt{g_1^2+g_2^2}$ the quadrupole gradient, $|c_3(z)| = h_3(z)$ the hexapole strength, and $|c_4(z)| = o_4(z)$ the octupole strength. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact positive P\'olya frequency convolution:} For each integer $n \ge 0$, define $K_n \in C^\infty(\R)\cap L^1(\R)$ and $K_{n,R}(z) \equiv R^{-1}K_n(z/R)$ by
  \begin{equation}\label{eq:Kn_def}
    K_n(u) \;\equiv\; \frac{1}{2\pi}\int_{-\infty}^\infty \frac{\xi^n}{2^n n!\,I_n(\xi)}\,e^{i\xi u}\,\dd\xi.
  \end{equation}
  Every $K_n$ is strictly positive, even, unimodal, and log-concave (P\'olya frequency class $\mathrm{PF}_\infty$) with $\int_{-\infty}^\infty K_n(u)\,\dd u = 1$, and for all $z\in\R$ and $m \ge 1$,
  \begin{equation}\label{eq:conv_rep}
    B(z) = \bigl(K_{0,R} * \bar b_0\bigr)(z), \qquad c_m(z) = \frac{1}{R^{m-1}}\bigl(K_{m-1,R} * b_{m-1}\bigr)(z),
  \end{equation}
  where $\bar b_0(z) \equiv \frac{1}{2\pi}\int_0^{2\pi} B_z(R,\theta,z)\,\dd\theta$ and $b_{m-1}(z) \equiv \frac{1}{2\pi}\int_0^{2\pi}(B_x - i B_y)(R,\theta,z)\,e^{-i(m-1)\theta}\,\dd\theta$.
  \item \textbf{Pointwise amplitude and axial-gradient ceilings:} For all $z\in\R$ and all $m\ge 1$,
  \begin{equation}\label{eq:ptwise_env}
    |B(z)| \le \Bsat, \qquad |B'(z)| \le \frac{c_g}{R}\,\Bsat, \qquad c_g \equiv 2 K_0(0) = \frac{2}{\pi}\int_0^\infty \frac{\dd\xi}{I_0(\xi)} = 1.3262274946\dots,
  \end{equation}
  \begin{equation}\label{eq:cm_env}
    |c_m(z)| \le \frac{\Bsat}{R^{m-1}}, \qquad |c_m'(z)| \le \frac{2 K_{m-1}(0)}{R^m}\,\Bsat,
  \end{equation}
  with $K_1(0) = 0.88789299\dots$, $K_2(0) = 1.05974265\dots$, and $K_3(0) = 1.20500585\dots$ (rounded outward for upper bounds: $c_g \le 1.32623$). For a unipolar wall trace $\bar b_0(z) \in [0,\Bsat]$, the gradient bound halves to $c_g^+ = K_0(0) = 0.6631137473\dots \le 0.66312$. The amplitude bounds $|B|\le\Bsat$ and $|c_m|\le\Bsat/R^{m-1}$ are sharp under full vector saturation $|\mathbf{B}(R,\theta,z)|\le\Bsat$; the gradient constants $c_g, c_g^+, 2K_{m-1}(0)$ are sharp under the scalar wall-component bounds $|\bar b_0(z)|\le\Bsat$ or $|b_{m-1}(z)|\le\Bsat$ (approached by smoothed compactly supported steps), whereas for every $\Bsat > 0$ full 3D vector saturation $|\mathbf{B}|\le\Bsat$ enforces a strictly tighter non-explicit gradient ceiling (bipolar for every order $n \ge 0$, and unipolar for $n = 0$) because curl-free Maxwell coupling causes the harmonic-conjugate component of a step jump to diverge logarithmically.
  \item \textbf{Sharp single-polarity Harnack log-derivative ceiling:} If $\bar b_0(z) \ge 0$ a.e.\ with $\bar b_0 \not\equiv 0$, then $B(z) > 0$ everywhere and
  \begin{equation}\label{eq:harnack}
    \left|\frac{B'(z)}{B(z)}\right| \;\le\; \frac{j_{0,1}}{R} \;=\; \frac{2.4048255576\dots}{R} \qquad \forall\,z\in\R.
  \end{equation}
  Analogously, if a real multipole trace obeys $b_{m-1}\ge 0$ ($b_{m-1}\not\equiv 0$), then $|c_m'(z)/c_m(z)| \le j_{m-1,1}/R$.
  \item \textbf{Exact $L^2_z$ Parseval bore-energy coercivity:} If $\sup_{r<R}\int_{\R}\int_0^{2\pi}|\mathbf{B}(r,\theta,z)|^2\,\dd\theta\,\dd z < \infty$ (so the $L^2$ bore-wall trace obeys $\mathbf{B}(R,\cdot,\cdot) \in L^2(S^1\times\R;\R^3)$) and $\mathbf{B}\in L^2(\Omega_R;\R^3)$, then
  \begin{multline}\label{eq:parseval_wall}
    \int_{-\infty}^\infty \!\left[B(z)^2 + \frac{3}{4}R^2 B'(z)^2 + \sum_{m=2}^\infty \!\left(R^{2m-2}|c_m(z)|^2 + \frac{m+1}{2m^2}R^{2m}|c_m'(z)|^2\right)\right]\dd z \\
    \le\; \int_{-\infty}^\infty\!\frac{1}{2\pi}\int_0^{2\pi}\!|\mathbf{B}(R,\theta,z)|^2\,\dd\theta\,\dd z,
  \end{multline}
  (dropping the non-negative $m=1$ transverse dipole contribution, which vanishes identically on a straight optic axis), and the stored magnetic energy inside the bore $U_B \equiv \frac{1}{2\mu_0}\int_{\Omega_R}|\mathbf{B}|^2\,\dd V$ obeys
  \begin{equation}\label{eq:bore_energy}
    U_B \;\ge\; \frac{\pi R^2}{2\mu_0}\int_{-\infty}^\infty \!\left(B(z)^2 + \frac{3}{8}R^2 B'(z)^2\right)\dd z \;+\; \frac{\pi R^2}{2\mu_0}\sum_{m=2}^\infty \frac{R^{2m-2}}{m}\int_{-\infty}^\infty |c_m(z)|^2\,\dd z.
  \end{equation}
  Moreover,~\eqref{eq:bore_energy} holds for any divergence-free, curl-free harmonic $\mathbf{B}\in L^2(\Omega_R;\R^3)$ without assuming an $L^2$ wall trace, by evaluating on interior cylinders $\Omega_{R_1}$ ($R_1 < R$) and passing $R_1\to R^-$ via monotone convergence.
\end{enumerate}
The identical statements hold verbatim for any bounded static harmonic electrostatic field $\mathbf{E} = -\nabla\Phi$ in $\Omega_R$ with $|\mathbf{E}(R,\theta,z)|\le\Ebr$, replacing $(\mathbf{B},\Bsat,U_B,\mu_0^{-1})$ by $(\mathbf{E},\Ebr,U_E,\varepsilon_0)$.
\end{lemma}

\begin{proof}
\textbf{Step 1 (Azimuthal projection and Phragm\'en--Lindel\"of uniqueness).} Under $\mathbf{B}\in L^\infty(\Omega_R;\R^3)$ with $|\mathbf{B}(R,\theta,z)|\le\Bsat$ a.e.\ (or $\mathbf{B}\in C(\overline{\Omega_R};\R^3)$ with $\sup_{r<R,\theta}|\mathbf{B}(r,\theta,z)|\le C e^{\alpha|z|}$, $\alpha < j_{0,1}/R$), applying the harmonic barrier $v_\epsilon(r,z) = \epsilon\cosh(\mu z)J_0(\mu r)$ with $\mu\in(\max(0,\alpha), j_{0,1}/R)$ (so $J_0(\mu r)\ge J_0(\mu R) > 0$ on $[0,R]$) to every scalar component $\mathbf{e}\cdot\mathbf{B}$ on finite cylinders $Q_L = \{r<R, |z|<L\}$ (where $\mathbf{B}\in L^\infty(Q_L)$ guarantees the Fatou harmonic-measure representation on $Q_L$) and letting $L\to\infty$ then $\epsilon\to 0^+$ (Phragm\'en--Lindel\"of principle~\cite{protter1984}) gives $\sup_{\Omega_R}|\mathbf{B}| \le \Bsat$. Now let $u$ be $B_z$ ($n=0$) or $B_x - i B_y$ ($n=m-1 \ge 0$), and fix any interior radius $R_1 \in (0, R)$ so that $u \in C^\infty(\overline{\Omega_{R_1}})$. Its $n$-th azimuthal Fourier mode $u_n(r,z) \equiv \frac{1}{2\pi}\int_0^{2\pi} u(r,\theta,z)e^{-in\theta}\,\dd\theta$ solves $(\partial_r^2 + r^{-1}\partial_r - n^2 r^{-2} + \partial_z^2)u_n = 0$ on $(0,R_1)\times\R$ with $|u_n|\le\Bsat$. Define $\tilde u_n(r,z) \equiv (P_{n,r,R_1}*u_n(R_1,\cdot))(z)$, where $\widehat{P}_{n,r,R_1}(k) = I_n(kr)/I_n(kR_1) \in \mathcal{S}(\R)$ for $r < R_1$ (decaying like $\sqrt{R_1/r}\,e^{-|k|(R_1-r)}$ as $|k|\to\infty$ for fixed $r\in(0,R_1)$). By the Weierstrass product below, $\widehat{P}_{n,r,R_1}(k) = (r/R_1)^n\prod_{j=1}^\infty\frac{1+(kr/j_{n,j})^2}{1+(kR_1/j_{n,j})^2}$ is the Fourier transform of a positive measure of mass $(r/R_1)^n\le 1$, so $\tilde u_n(r,z)e^{in\theta}$ is a 3D harmonic function in $\Omega_{R_1}$ (with $|\tilde u_n|\le\Bsat$), continuous up to $r = R_1$, and agrees identically with $u_n(R_1,\cdot)e^{in\theta}$ on $r=R_1$. The real and imaginary parts $W$ of $(u_n - \tilde u_n)e^{in\theta}$ are bounded scalar harmonic functions in $\Omega_{R_1}$, continuous on $\overline{\Omega_{R_1}}$, and vanishing identically on $r=R_1$; applying the same barrier $v_\epsilon$ on $\Omega_{R_1}$ yields $W \equiv 0$, hence $u_n \equiv \tilde u_n$ on $\Omega_{R_1}$.

\textbf{Step 2 (Axial multipole limit and $R_1\to R^-$).} Dividing $u_n = \tilde u_n$ by $r^n$ and letting $r \to 0^+$ using $I_n(kr) = \frac{(kr)^n}{2^n n!}(1 + O(k^2r^2))$ gives $c_m(z) = R_1^{-(m-1)}(K_{m-1,R_1} * u_{m-1}(R_1,\cdot))(z)$ (and $B(z) = (K_{0,R_1} * \bar b_0(R_1,\cdot))(z)$). Since $K_{n,R_1}\to K_{n,R}$ strongly in $L^1(\R)$ and $u_n(R_1,\cdot)\to u_n(R,\cdot)$ weak-$*$ in $L^\infty(\R)$ as $R_1\to R^-$, passing $R_1\to R^-$ proves~\eqref{eq:conv_rep}.

\textbf{Step 3 (Positivity, unimodality, and $\mathrm{PF}_\infty$).} By the Weierstrass--Hadamard infinite product for $I_n$~\cite{watson1944},
\begin{equation}\label{eq:weierstrass}
  \frac{2^n n!\,I_n(\xi)}{\xi^n} \;=\; \prod_{k=1}^\infty \left(1 + \frac{\xi^2}{j_{n,k}^2}\right), \qquad \sum_{k=1}^\infty \frac{1}{j_{n,k}^2} = \frac{1}{4(n+1)} < \infty.
\end{equation}
Each factor $(1 + \xi^2/j_{n,k}^2)^{-1}$ is the Fourier transform of the strictly positive, even, log-concave Laplace probability density $\phi_{n,k}(u) = \frac{j_{n,k}}{2} e^{-j_{n,k}|u|}$. By Schoenberg's P\'olya frequency theorem~\cite{schoenberg1951}, every finite convolution $\phi_{n,1}*\cdots*\phi_{n,N}$ is strictly positive, even, unimodal, and log-concave with unit integral. Passing $N\to\infty$ yields $K_n = \phi_{n,1}*\psi_n$, where $\psi_n$ is the weak-limit probability measure of $\phi_{n,2}*\cdots*\phi_{n,N}$ (with $\widehat{\psi}_n(\xi)=\prod_{k=2}^\infty(1+\xi^2/j_{n,k}^2)^{-1}$); because $\phi_{n,1}(u)>0$ everywhere and $\psi_n$ has total mass~$1$, $K_n(u) = \int_{\R}\phi_{n,1}(u-y)\,\dd\psi_n(y) > 0$ strictly for every $u\in\R$, preserving evenness, unimodality, log-concavity, and $\int_{\R}K_n(u)\,\dd u = \widehat{K}_n(0) = 1$.

\textbf{Step 4 (Pointwise bounds and scalar vs.\ full-vector sharpness).} Since $|b_n(z)| \le \frac{1}{2\pi}\int_0^{2\pi}|B_x-iB_y|(R,\theta,z)\,\dd\theta \le \Bsat$ and $\|K_{n,R}\|_{L^1}=1$, Young's inequality yields $|c_m(z)|\le\Bsat/R^{m-1}$ and $|B(z)|\le\Bsat$ (sharply attained under full vector saturation by $z$-independent solenoids and 2D $2m$-poles). Because $\widehat{K}_n(\xi) = O(|\xi|^{n+1/2}e^{-|\xi|})$, $K_n$ is real-analytic on $\R$; being even, non-constant, unimodal, and log-concave, $(\ln K_n)' \le 0$ is non-increasing on $[0,\infty)$ and cannot vanish at any $s_0 > 0$ (else $(\ln K_n)'\equiv 0$ on $[0,s_0]$, contradicting real-analyticity). Thus $-K_n'(s) > 0$ strictly for all $s > 0$ and $-K_n'(s) < 0$ strictly for all $s < 0$, whence $\|K_n'\|_{L^1(\R)} = 2\int_0^\infty(-K_n'(s))\,\dd s = 2K_n(0)$, proving~\eqref{eq:ptwise_env}--\eqref{eq:cm_env}. Under the scalar wall-component constraint $|\bar b_0(z)|\le\Bsat$ (or $|b_{m-1}(z)|\le\Bsat$), let $f_{\epsilon,L}(z) \equiv \Bsat\tanh(z/\epsilon)\,\chi_0(z/L) \in C_c^\infty(\R)$ for an even cutoff $\chi_0\in C_c^\infty((-2,2))$ with $0\le\chi_0\le 1$ and $\chi_0\equiv 1$ on $[-1,1]$. For every $m \ge 1$, the real-valued, smooth, bounded harmonic potential
\[
  \Psi_{m,\epsilon,L}(r,\theta,z) \;\equiv\; -\cos(m\theta)\,\frac{1}{\pi}\int_{-\infty}^\infty \frac{I_m(kr)}{k\,I_{m-1}(kR)}\,\widehat{f}_{\epsilon,L}(k)\,e^{ikz}\,\dd k
\]
(whose Bessel multiplier is even in $k$ and smooth at $k=0$ since $I_m(kr)/[kI_{m-1}(kR)] \to r^m/(2mR^{m-1})$, making the Fourier integrand Hermitian-symmetric in $k$ since $f_{\epsilon,L}$ is real and odd) defines a genuine real harmonic field $\mathbf{B}=-\nabla\Psi_{m,\epsilon,L}\in C^\infty(\overline{\Omega_R};\R^3)\cap L^\infty(\Omega_R;\R^3)$ whose $(m-1)$-th mode of $B_x - i B_y$ satisfies $u_{m-1}(r,z) = \frac{1}{2}(\partial_r + \frac{m}{r})\phi_{m,\epsilon,L}(r,z) = (P_{m-1,r,R}*f_{\epsilon,L})(z)$ with exact wall trace $b_{m-1}(z) = f_{\epsilon,L}(z)$ ($|b_{m-1}|\le\Bsat$) and $c_m'(0) \to 2K_{m-1}(0)\Bsat/R^m$ as $L\to\infty$ then $\epsilon\to 0^+$. Analogously for $m=0$, $\Psi_{0,\epsilon,L}(r,z) = -\frac{1}{2\pi}\int_{-\infty}^\infty \frac{I_0(kr)}{ik\,I_0(kR)}\widehat{f}_{\epsilon,L}(k)e^{ikz}\,\dd k$ (smooth at $k=0$ since $f_{\epsilon,L}$ is odd, so $\widehat{f}_{\epsilon,L}(0)=0$) realizes $\bar b_0 = f_{\epsilon,L}$ approaching $2K_0(0)\Bsat/R$, and adding the uniform field $\frac{1}{2}\Bsat\hat{\mathbf{z}}$ with $f_{\epsilon,L}$ scaled by $\frac{1}{2}$ realizes $\bar b_0\in[0,\Bsat]$ approaching $K_0(0)\Bsat/R$.

To prove a \emph{strict} gap under full 3D vector saturation across every order $n \ge 0$ (bipolar solenoid $n=0$, unipolar solenoid $n=0$, and every transverse multipole $m = n+1 \ge 1$) whenever $\Bsat > 0$, let $\mathcal{A}_R \equiv \{\mathbf{B} = -\nabla\Psi_m \in C^\infty(\Omega_R;\R^3)\cap L^\infty(\Omega_R;\R^3) : \Delta\Psi_m = 0\text{ in }\Omega_R,\; \|\mathbf{B}\|_{L^\infty(\Omega_R)} \le \Bsat\}$ and $\mathcal{A}_R^+ \equiv \{\mathbf{B}\in\mathcal{A}_R : \bar b_0 \ge 0\text{ a.e.}\}$. By axial translation ($z\mapsto z-z_0$), axial reflection ($z\mapsto -z$, which reverses the sign of $B'(0)$ while preserving non-negativity $\bar b_0\ge 0$ in $\mathcal{A}_R^+$), and azimuthal rotation ($w\mapsto e^{i\theta_0}w$, multiplying $c_m'(0)$ by $e^{-im\theta_0}$), any maximizing sequence $\{\mathbf{B}^{(j)}\}\subset\mathcal{A}_R$ (resp.\ $\mathcal{A}_R^+$) may be normalized so $(B^{(j)})'(0) \to S_{\mathrm{vec}}^{(0)} \equiv \sup_{\mathcal{A}_R}|B'|$ (resp.\ $S_{\mathrm{vec}}^{(0,+)}$) or $\RePart(c_m^{(j)})'(0) \to S_{\mathrm{vec}}^{(m)} \equiv \sup_{\mathcal{A}_R}|c_m'|$. By Banach--Alaoglu weak-$*$ compactness in $L^\infty(\Omega_R;\R^3)$ and interior elliptic regularity for harmonic functions, a subsequence converges locally uniformly with all derivatives on $\Omega_R$ to a harmonic extremal $\mathbf{B}^*\in\mathcal{A}_R$ attaining the supremum at $z=0$. Passing to a further subsequence, the bounded wall traces $\bar b_0^{(j)}$ (resp.\ $b_{m-1}^{(j)}$) in the closed $\Bsat$-ball of $L^\infty(\R)$ converge weak-$*$ to some $\tilde b\in L^\infty(\R)$ with $\|\tilde b\|_{L^\infty}\le\Bsat$ (and $\tilde b\ge 0$ a.e.\ for $\mathcal{A}_R^+$); passing $j\to\infty$ in the interior Poisson representation $B_z^{(0,j)}(r,z)=(P_{0,r,R}*\bar b_0^{(j)})(z)$ (resp.\ $u_{m-1}^{(j)}(r,z)=(P_{m-1,r,R}*b_{m-1}^{(j)})(z)$) shows that $\tilde b$ coincides a.e.\ with the non-tangential wall trace $\bar b_0^*$ (resp.\ $b_{m-1}^*$) of $\mathbf{B}^*$, so $\mathbf{B}^*\in\mathcal{A}_R^+$ in the unipolar case and~\eqref{eq:conv_rep} holds for $\mathbf{B}^*$. If the scalar bound were attained, the strict sign $\operatorname{sgn}(-K_{n,R}'(s)) = \operatorname{sgn}(s)$ ($s\neq 0$) in~\eqref{eq:conv_rep} would uniquely force $\bar b_0^*(s) = \Bsat\operatorname{sgn}(s)$ a.e.\ (bipolar $n=0$), $\bar b_0^*(s) = \Bsat\mathbf{1}_{s>0}$ a.e.\ (unipolar $n=0$), or $\RePart b_{m-1}^*(s) = \Bsat\operatorname{sgn}(s)$ a.e.\ and hence $b_{m-1}^*(s) = \Bsat\operatorname{sgn}(s)$ a.e.\ via $|b_{m-1}^*|\le\Bsat$ (every $m\ge 1$).

However, curl-free Maxwell coupling links each wall trace to its harmonic-conjugate interior component via a Schwartz-class kernel on every interior radius $r\in(0,R)$:
\begin{itemize}[leftmargin=1.8em]
  \item For $m=0$, curl-free coupling $\partial_z B_r^{(0)} = \partial_r B_z^{(0)}$ gives $\partial_z(B_r^{(0)} - Q_{0,r,R}*\bar b_0)=0$, so the difference $g(r) = B_r^{(0)} - Q_{0,r,R}*\bar b_0$ is $z$-independent; divergence-free coupling $\nabla\cdot\mathbf{B}=0$ then forces $r^{-1}\partial_r(r g(r))=0$, whence $g(r)=c/r$ and smoothness at $r=0$ forces $g\equiv 0$, determining the axisymmetric radial component uniquely as $B_r^{(0)}(r,z) = (Q_{0,r,R} * \bar b_0)(z)$ with $\widehat{Q}_{0,r,R}(k) = -i\frac{I_1(kr)}{I_0(kR)} \in \mathcal{S}(\R)$. Evaluating at $z=0$ for $\bar b_0^*(s) = \Bsat\operatorname{sgn}(s)$ gives $B_r^{(0)}(r,0) = -\frac{2\Bsat}{\pi}\int_0^\infty \frac{I_1(kr)}{k\,I_0(kR)}\,\dd k$ (half as large for unipolar $\Bsat\mathbf{1}_{s>0}$).
  \item For every transverse multipole $m\ge 1$, projecting $\partial_z(B_x - i B_y) = (\partial_x - i\partial_y)B_z = e^{-i\theta}(\partial_r - \frac{i}{r}\partial_\theta)B_z$ onto azimuthal mode $m-1$ yields $\partial_z u_{m-1}(r,z) = (\partial_r + \frac{m}{r})B_{z,m}(r,z)$ where $B_{z,m}(r,z) \equiv \frac{1}{2\pi}\int_0^{2\pi}B_z(r,\theta,z)e^{-im\theta}\,\dd\theta$. Using the exact Bessel recurrence $(\partial_r + \frac{m}{r})I_m(kr) = k I_{m-1}(kr)$ and smoothness at $r=0$ (eliminating $C(z)r^{-m}$), we obtain $B_{z,m}(r,z) = (Q_{m,r,R}*b_{m-1})(z)$ with $\widehat{Q}_{m,r,R}(k) = i\frac{I_m(kr)}{I_{m-1}(kR)} \in \mathcal{S}(\R)$. Evaluating at $z=0$ for $b_{m-1}^*(s) = \Bsat\operatorname{sgn}(s)$ yields $B_{z,m}(r,0) = \frac{2\Bsat}{\pi}\int_0^\infty \frac{I_m(kr)}{k\,I_{m-1}(kR)}\,\dd k$.
\end{itemize}
Since $I_m(kR)/I_{m-1}(kR) \to 1$ as $k\to+\infty$ for every $m\ge 1$ (and $I_1(kR)/I_0(kR)\to 1$), monotone convergence as $r\to R^-$ gives $\lim_{r\to R^-}|B_r^{(0)}(r,0)| = +\infty$ (bipolar and unipolar $n=0$) and $\lim_{r\to R^-}|B_{z,m}(r,0)| = +\infty$ (every $m\ge 1$), contradicting $|B_r^{(0)}|, |B_{z,m}| \le \sup_{\Omega_R}|\mathbf{B}^*| \le \Bsat$. Hence $S_{\mathrm{vec}}^{(0)} < 2K_0(0)\Bsat/R$, $S_{\mathrm{vec}}^{(0,+)} < K_0(0)\Bsat/R$, and $S_{\mathrm{vec}}^{(m)} < 2K_{m-1}(0)\Bsat/R^m$ strictly for every $m\ge 1$.

\textbf{Step 5 (Single-polarity Harnack bound and sharpness).} Factor $K_n = \phi_{n,1} * \psi_n$ where $\psi_n = \phi_{n,2} * \phi_{n,3} * \cdots \ge 0$. Since $|\phi_{n,1}'(u)| = j_{n,1}\phi_{n,1}(u)$ a.e.,
\[
  |K_n'(u)| = |(\phi_{n,1}'*\psi_n)(u)| \le (|\phi_{n,1}'|*\psi_n)(u) = j_{n,1}(\phi_{n,1}*\psi_n)(u) = j_{n,1}K_n(u).
\]
Convolving with $\bar b_0 \ge 0$ ($\bar b_0\not\equiv 0$) yields $B(z) > 0$ and $|B'(z)| = |(K_{0,R}'*\bar b_0)(z)| \le \frac{j_{0,1}}{R}B(z)$, proving~\eqref{eq:harnack} (and analogously $|c_m'(z)/c_m(z)| \le j_{m-1,1}/R$ when $b_{m-1}\ge 0$, $b_{m-1}\not\equiv 0$). To verify sharpness under full 3D vector saturation, fix any non-negative bump $\chi\in C_c^\infty((0,1))$ with $\chi\not\equiv 0$ and set $\bar b_{0,\ell}(z) \equiv \alpha\chi(z-\ell)$ ($\ell > 0$), where the finite translation-invariant normalization $\alpha \equiv \Bsat / \sup_{\Omega_R}\sqrt{(P_{0,r,R}*\chi)^2 + (Q_{0,r,R}*\chi)^2} > 0$ guarantees $\mathbf{B}_\ell \in \mathcal{A}_R^+$ with $|\mathbf{B}_\ell|\le\Bsat$ everywhere on $\Omega_R$ and $B_\ell(z) > 0$. By contour integration of~\eqref{eq:Kn_def} around the leading simple pole $\xi = i j_{n,1}$ of $1/I_n(\xi)$, $K_n(u) = A_n e^{-j_{n,1}u}(1 + O(e^{-(j_{n,2}-j_{n,1})u}))$ and $-K_n'(u) = j_{n,1}A_n e^{-j_{n,1}u}(1 + O(e^{-(j_{n,2}-j_{n,1})u}))$ as $u\to+\infty$ ($A_n = j_{n,1}^n/[2^n n!\,J_{n+1}(j_{n,1})] > 0$). Hence $B_\ell'(0)/B_\ell(0) = \int_0^1(-K_{0,R}'(\ell+s))\chi(s)\,\dd s / \int_0^1 K_{0,R}(\ell+s)\chi(s)\,\dd s \to j_{0,1}/R$ as $\ell\to+\infty$ (and identically $|c_{m,\ell}'(0)/c_{m,\ell}(0)| \to j_{m-1,1}/R$ for every $m\ge 1$).

\textbf{Step 6 (Exact $L^2_z$ Parseval bore-energy coercivity).} Expanding the real harmonic potential $\Psi_m$ in cylindrical harmonics $\RePart\!\sum_{m\ge 0}\hat\psi_m(k)I_m(kr)e^{i(kz+m\theta)}$ and pairing conjugate azimuthal modes $\pm m$ via azimuthal orthogonality on $S^1$ and Plancherel in $z$: for $m=0$, $|\widehat{\mathbf{B}}_0(R,k)|^2 = (I_0(kR)^2 + I_1(kR)^2)|\widehat{B}(k)|^2$, and every Taylor coefficient of $I_0(x)^2 + I_1(x)^2 = 1 + \frac{3}{4}x^2 + \frac{5}{32}x^4 + \cdots$ is non-negative, while $\int_0^R 2\pi r(I_0(kr)^2+I_1(kr)^2)\,\dd r = \pi R^2(1 + \frac{3}{8}k^2 R^2 + \cdots)$. For each $m \ge 2$, combining the $+m$ and $-m$ azimuthal components of the real potential yields azimuthal-mean squared field $R^{2m-2}|\widehat{c}_m(k)|^2 F_m(kR)$ (summed over $\pm k$ via $|\widehat{c}_m(k)|^2 + |\widehat{c}_m(-k)|^2$), where
\begin{align*}
  F_m(x) &= \frac{1}{2}\!\left[\left(\frac{2^m(m-1)!}{x^{m-1}}I_m'(x)\right)^2 + \left(\frac{2^m m!}{x^m}I_m(x)\right)^2 + \left(\frac{2^m(m-1)!}{x^{m-1}}I_m(x)\right)^2\right]\\
         &= 1 + \frac{m+1}{2m^2}x^2 + O(x^4)
\end{align*}
has strictly non-negative Taylor coefficients for every $m \ge 2$ (using the non-negative power series of $I_m$ and $I_m'$), while the disk integral over $r\in[0,R]$ is bounded below by its $k=0$ term $\int_0^R 2\pi r \cdot r^{2m-2}\,\dd r = \frac{\pi R^{2m}}{m}$. Summing over $m$ and applying Plancherel on interior cylinders $\Omega_{R_1}$ ($R_1\to R^-$ by monotone convergence) gives~\eqref{eq:parseval_wall}--\eqref{eq:bore_energy}.
\end{proof}

\section{Law 1: 3D Harmonic-Bore Quantitative Scherzer and Coupled Aberration Laws}\label{sec:law1}

\begin{theorem}[3D Clear-Bore Quantitative Scherzer Laws for Magnetic Round Lenses]\label{thm:law1}
Let $\mathbf{B}\in L^\infty(\Omega_R;\R^3)$ be an axisymmetric static harmonic magnetic field in $\Omega_R$ obeying the bore-wall saturation bound $|\mathbf{B}(R,z)|\le\Bsat$ (more generally, the scalar longitudinal wall bound $|B_z(R,z)|\le\Bsat$), so that $\kappa(z) = eB(z)/(2p_0)$ obeys $|\kappa(z)|\le\kmax$ and $|\kappa'(z)|\le (c_g/R)\kmax$ by Lemma~\ref{lem:kernel}. Let $h\in C^2([z_o,z_i])$ solve the relativistic paraxial ray equation $h'' + \kappa^2 h = 0$ with real object $h(z_o)=0$, $h'(z_o)=1$, and either:
\begin{itemize}[leftmargin=2em]
  \item \textup{(Finite real image)} $h(z_i)=0$ for some $z_i > z_o$ with magnification $|M| = 1/|h'(z_i)|\in(0,\infty)$ (allowing arbitrary intermediate crossovers and immersed endpoints $B(z_o), B(z_i) \neq 0$); or
  \item \textup{(Collimation, $|M|=\infty$)} $z_i = +\infty$ with $h'(z)\to 0$, $h(z)\to f\in\R\setminus\{0\}$ (allowing either an even or odd number of intermediate crossovers), $(1+|z|)^{1/2}\kappa\in L^2([z_o,\infty))$, and $\kappa(z),\kappa'(z)\to 0$ as $z\to+\infty$ (with $|M|^{-1}\equiv 0$).
\end{itemize}
Let $z_*\in(z_o,z_i]$ be the first point where $h'(z_*)=0$ (with $z_* = +\infty$ when $h' > 0$ everywhere under collimation, understood via limits $z\to+\infty$). Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact one-parameter Scherzer family and coupled $C_s$--$C_c$ lower envelope:} For every $b\in\bigl[\frac{1-\sqrt{5}}{4},\,\frac{1+\sqrt{5}}{4}\bigr]$,
  \begin{align}
    C_c &= \int_{z_o}^{z_i} \kappa^2 h^2\,\dd z = \int_{z_o}^{z_i} (h')^2\,\dd z, \label{eq:Cc_round}\\
    C_s &= \int_{z_o}^{z_i}\!\left[\frac{1}{2}\bigl(\kappa' h + (2-2b)\kappa h'\bigr)^2 h^2 + \bigl(\tfrac{1}{2}+b-2b^2\bigr)\kappa^2 h^2(h')^2 + \bigl(\tfrac{1}{2}+b\bigr)\kappa^4 h^4\right]\dd z, \label{eq:Cs_family}
  \end{align}
  and universally,
  \begin{equation}\label{eq:pareto_general}
    C_s \;\ge\; \max_{b\in[\frac{1-\sqrt{5}}{4},\,\frac{1+\sqrt{5}}{4}]}\!\left[\frac{\frac{1}{2}+b-2b^2}{3}\int_{z_o}^{z_i}(h')^4\,\dd z \;+\; \frac{\frac{1}{2}+b}{4\,C_c}\!\left(\int_{z_o}^{z_*}(h')^3\,\dd z\right)^{\!2}\right].
  \end{equation}
  \item \textbf{Sturm--Picone envelope principle:} For any continuous envelope $\bar\kappa(z) \ge |\kappa(z)|$ on $[z_o,z_*]$ whose comparison solution $\bar h'' + \bar\kappa^2\bar h = 0$, $\bar h(z_o)=0$, $\bar h'(z_o)=1$ first satisfies $\bar h'(\bar z_*)=0$, we have $\bar z_* \le z_*$ and $h'(z) \ge \bar h'(z) \ge 0$ on $[z_o,\bar z_*]$, whence $\int_{z_o}^{z_*}(h')^p\,\dd z \ge \int_{z_o}^{\bar z_*}(\bar h')^p\,\dd z$ for all $p \ge 1$.
  \item \textbf{Universal (immersed-inclusive) Scherzer floors and necessary $C_s$--$C_c$ lower envelope:}
  \begin{align}
    C_c &\;\ge\; \frac{\pi}{4\kmax}\!\left(1 + \frac{1}{|M|^2}\right) \;=\; \frac{\pi}{2}\frac{p_0}{e\Bsat}\!\left(1 + \frac{1}{|M|^2}\right), \label{eq:univ_Cc}\\
    C_s &\;\ge\; \frac{5\pi}{128\kmax}\!\left(1 + \frac{1}{|M|^4}\right) \;=\; \frac{5\pi}{64}\frac{p_0}{e\Bsat}\!\left(1 + \frac{1}{|M|^4}\right), \label{eq:univ_floors}
  \end{align}
  and simultaneously for every $b \in \bigl[\frac{1-\sqrt{5}}{4},\,\frac{1+\sqrt{5}}{4}\bigr]$,
  \begin{equation}\label{eq:pareto_envelope}
    C_s \;\ge\; \bigl(\tfrac{1}{2}+b-2b^2\bigr)\frac{\pi}{16\kmax}\!\left(1 + \frac{1}{|M|^4}\right) \;+\; \bigl(\tfrac{1}{2}+b\bigr)\frac{1}{9\,\kmax^2 C_c}\!\left(1 + \frac{1}{|M|^3}\right)^{\!2}.
  \end{equation}
  In particular, optimizing~\eqref{eq:pareto_envelope} over $b$ yields the exact interior maximizer
  \[
    b^* \;=\; \frac{1}{4} + \frac{4(1+|M|^{-3})^2}{9\pi(1+|M|^{-4})\kmax C_c} \;\le\; 0.43013 \;<\; \frac{1+\sqrt{5}}{4}
  \]
  for all $|M|$ and all admissible $C_c$ obeying~\eqref{eq:univ_Cc}, giving the closed-form three-term lower envelope
  \begin{equation}\label{eq:pareto_3term}
    C_s \;\ge\; \frac{5\pi}{128\kmax}\!\left(1 + \frac{1}{|M|^4}\right) + \frac{(1+|M|^{-3})^2}{12\,\kmax^2 C_c} + \frac{2\,(1+|M|^{-3})^4}{81\pi\,(1+|M|^{-4})\,\kmax^3 C_c^2}
  \end{equation}
  (at $C_c = \frac{\pi}{4\kmax}$, $|M|=\infty$, $b=\frac{1}{4}$ already forces $C_s \ge 0.22882\,\kmax^{-1}$ and $b^*$ forces $C_s \ge 0.24156\,\kmax^{-1}$), while $b = \frac{1+\sqrt{5}}{4}$ yields the closed-form product lower bound
  \begin{equation}\label{eq:pareto_product}
    C_s\cdot C_c \;\ge\; \frac{3+\sqrt{5}}{36\,\kmax^2}\!\left(1 + \frac{1}{|M|^3}\right)^{\!2} \;\ge\; \frac{0.14544}{\kmax^2}\!\left(1 + \frac{1}{|M|^3}\right)^{\!2}.
  \end{equation}
  These necessary forbidden-region bounds rely only on $|\kappa|\le\kmax$: in the collimation limit $|M|=\infty$, the single-aberration floors $C_c \ge \frac{\pi}{4\kmax}$ and $C_s \ge \frac{5\pi}{128\kmax}$ belong to the classical 1D bounded-field framework of Liebmann~\cite{liebmann1952} and Tretner~\cite{tretner1959} (reviewed in Hawkes and Kasper~\cite[Vol.~2, Ch.~36, \S 36.5.1]{hawkes2018v2}, alongside Moses~\cite{moses1971,moses1974}; in the classical 1D collimation setting with bounded field and field-free/working-distance constraints, Tretner's numerical optimal-control existence-region boundary reaches $C_s\kmax \approx 0.33$, which the analytical bound~\eqref{eq:pareto_3term} at $0.24156$ does not claim to sharpen numerically). Instead, our zero-boundary-term family extends the universal floors uniformly to immersed endpoints and multi-crossover finite imaging, establishes the closed-form three-term coupled envelope~\eqref{eq:pareto_3term} proving analytically that no static magnetic round lens can approach $C_c = \frac{\pi}{4\kmax}$ without incurring a spherical-aberration floor strictly above $\frac{5\pi}{128\kmax}$, and supplies the 3D clear-bore excesses in Parts~\textup{(iv)--(v)}.
  \item \textbf{3D clear-bore excesses for field-free and low-field specimens:} Suppose $|\kappa(z_o)| \le \eta\kmax$ with residual specimen field fraction $\eta \in [0, 1)$. Define the continuous comparison envelope $\bar\kappa_{\Lambda,\eta}(z) \equiv \min\!\bigl(\kmax,\allowbreak\; \eta\kmax + \frac{c_g\kmax}{R}(z-z_o)\bigr)$ (and, for a unipolar wall $B_z(R,z)\ge 0$ with $0 < \eta < 1$---where exact $B(z_o)=0$ is impossible for any nontrivial lens by Lemma~\ref{lem:kernel}\textup{(iii)}---the tighter Harnack--gradient envelope $\bar\kappa_{\Lambda,\eta}^+(z) \equiv \min\!\bigl(\kmax,\allowbreak\; \eta\kmax e^{j_{0,1}(z-z_o)/R},\allowbreak\; \eta\kmax + \frac{c_g^+\kmax}{R}(z-z_o)\bigr)$; for $0 < \eta < c_g^+/j_{0,1} \approx 0.2757$, integrating the differential ceiling $\kappa' \le \min(j_{0,1}\kappa, c_g^+\kmax)/R$ directly yields a slightly tighter piecewise-$C^1$ envelope---where the exponential and linear pieces join $C^1$ while clipping at $\kmax$ introduces a corner---whereas the pointwise minimum $\bar\kappa_{\Lambda,\eta}^+$ is valid and used below). Letting $\bar h$ solve $\bar h'' + \bar\kappa^2\bar h = 0$ with $\bar h(z_o)=0$, $\bar h'(z_o)=1$ up to its first turning point $\bar z_* = \min\{z > z_o : \bar h'(z)=0\}$, define the dimensionless clear-bore excess functions
  \[
    \Phi_c(\Lambda,\eta) \;\equiv\; \kmax\int_{z_o}^{\bar z_*}(\bar h')^2\,\dd z \;>\; \frac{\pi}{4}, \qquad \Phi_s(\Lambda,\eta) \;\equiv\; \frac{5\kmax}{24}\int_{z_o}^{\bar z_*}(\bar h')^4\,\dd z \;>\; \frac{5\pi}{128}
  \]
  (and analogously $\Phi_c^+(\Lambda,\eta), \Phi_s^+(\Lambda,\eta)$ for $\bar\kappa = \bar\kappa_{\Lambda,\eta}^+$). Each excess is strictly increasing in $\Lambda > 0$ at fixed $\eta\in[0,1)$ and obeys
  \begin{equation}\label{eq:ff_excess}
    C_c \;\ge\; \frac{\Phi_c(\Lambda,\eta)}{\kmax}, \qquad C_s \;\ge\; \frac{\Phi_s(\Lambda,\eta)}{\kmax}
  \end{equation}
  (with $\Phi_c^+, \Phi_s^+$ in the unipolar case).
  For an exact field-free bipolar specimen ($B(z_o) = 0$, $\eta = 0$), $\Phi_c(\Lambda) \equiv \Phi_c(\Lambda,0)$ and $\Phi_s(\Lambda) \equiv \Phi_s(\Lambda,0)$ are given in closed form by matching $\bar h(z) \propto (z-z_o)^{1/2}J_{1/4}\!\bigl(\frac{c_g\kmax}{2R}(z-z_o)^2\bigr)$ on $[z_o, z_o+R/c_g]$ to a cosine on $[z_o+R/c_g,\bar z_*]$, with exact large-bore scaling $\Phi_c(\Lambda) = \gamma_c\sqrt{\Lambda/c_g}$ and $\Phi_s(\Lambda) = \gamma_s\sqrt{\Lambda/c_g}$ for $\Lambda \ge \Lambda_* \equiv 2 c_g j_{-3/4,1} \approx 2.808$, where $s_1 = \sqrt{2 j_{-3/4,1}} = 1.454997\dots$ is the first positive zero of $\frac{\dd}{\dd s}\bigl[s^{1/2}J_{1/4}(s^2/2)\bigr]$ and $\gamma_c = \int_0^{s_1}(y')^2\,\dd s = 1.016057\dots$, $\gamma_s = \frac{5}{24}\int_0^{s_1}(y')^4\,\dd s = 0.183157\dots$ (for $y''+s^2 y=0$, $y(0)=0, y'(0)=1$), i.e., $C_c, C_s = \Omega\bigl(\sqrt{p_0 R/(e\Bsat)}\bigr)$.
  \item \textbf{Closed-form 3D clear-bore excesses for immersed unipolar collimating lenses:} Suppose $B_z(R,z)\ge 0$ a.e.\ (arbitrary immersion $B(z_o) > 0$). First, for \emph{every} unipolar collimating lens ($|M|=\infty$, allowing arbitrary intermediate crossovers with no monotonicity assumption on $h$), combining Lemma~\ref{lem:kernel}\textup{(iii)}'s Harnack ceiling $|B'/B|\le j_{0,1}/R$ with Tretner's relative-gradient identity~\cite{tretner1959,hawkes2018v2} yields the pure geometric floor
  \begin{equation}\label{eq:harnack_tretner}
    C_c \;\ge\; \frac{R}{2j_{0,1}} \;=\; \frac{\Lambda}{2j_{0,1}\kmax} \;\ge\; 0.20791\,R
  \end{equation}
  (and analogously $C_c \ge \frac{R}{2j_{0,1}}\bigl|1-|M|^{-2}\bigr|$ for finite real imaging). Second, when additionally $h'(z) > 0$ on $[z_o,\infty)$ with $h'(+\infty)=0$ (monotone immersed unipolar collimation, forcing $f > 0$),
  \begin{equation}\label{eq:imm_excess}
    C_c \;\ge\; \frac{\Phi_{\mathrm{imm}}(\Lambda)}{\kmax}, \qquad \Phi_{\mathrm{imm}}(\Lambda) \;\equiv\; \frac{1}{2}\arctan\!\left(\frac{2j_{0,1}}{\Lambda}\right) + \frac{\Lambda}{4j_{0,1}} \;>\; \frac{\pi}{4} \quad \forall\,\Lambda > 0,
  \end{equation}
  and
  \begin{equation}\label{eq:imm_Cs}
    C_s \;\ge\; \frac{5}{24\kmax}\!\left[\int_0^{\theta_c}\cos^4\theta\,\dd\theta + \frac{\Lambda}{8j_{0,1}}\cos^4\theta_c\right], \qquad \theta_c \equiv \arctan\!\left(\frac{2j_{0,1}}{\Lambda}\right).
  \end{equation}
  Combining~\eqref{eq:harnack_tretner} and~\eqref{eq:imm_excess} under monotone collimation gives $C_c \ge \kmax^{-1}\max\bigl\{\Phi_{\mathrm{imm}}(\Lambda),\,\frac{\Lambda}{2j_{0,1}}\bigr\}$: $\Phi_{\mathrm{imm}}(\Lambda)$ strictly improves upon $\max\bigl(\frac{\pi}{4},\,\frac{\Lambda}{2j_{0,1}}\bigr)$ throughout the small- and intermediate-bore regime $0 < \Lambda < \Lambda_{\mathrm{cross}}$ (where $\Lambda_{\mathrm{cross}} \equiv 2j_{0,1}u_* = 4.137904\ldots \approx 4.1379$ with $u_* \approx 0.8603$ solving $u_* = \arctan(1/u_*)$), whereas the crossover-independent Harnack--Tretner floor~\eqref{eq:harnack_tretner} dominates for $\Lambda > \Lambda_{\mathrm{cross}}$ (doubling the pure high-$\Lambda$ geometric asymptote $\frac{R}{4j_{0,1}} \ge 0.10395\,R$ of~\eqref{eq:imm_excess} to $\frac{R}{2j_{0,1}} \ge 0.20791\,R$).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Relativistic Routhian).} For an axisymmetric harmonic field, $A_\theta(r,z) = \frac{1}{2}B(z)r - \frac{1}{16}B''(z)r^3 + O(r^5)$. For any meridional ray emitted on axis ($r(z_o)=0$), canonical angular momentum $p_\theta = 0$ is conserved, giving normalized Routhian
\[
  \mathcal{R}(r,r';z) = \sqrt{1+(r')^2}\sqrt{1 - \bigl(\kappa r - \tfrac{1}{8}\kappa'' r^3 + O(r^5)\bigr)^2}
\]
~\cite{glaser1952,hawkes2018}. Expanding to fourth order yields $\mathcal{R}_2 = \frac{1}{2}((r')^2-\kappa^2 r^2)$ and $\mathcal{R}_4 = -\frac{1}{8}(r')^4 - \frac{1}{4}\kappa^2 r^2(r')^2 - \frac{1}{8}\kappa^4 r^4 + \frac{1}{8}\kappa\kappa'' r^4$, so $C_s = -4\int_{z_o}^{z_i}\mathcal{R}_4(h,h')\,\dd z = \int_{z_o}^{z_i}\bigl[\frac{1}{2}(h')^4 + \kappa^2 h^2(h')^2 + \frac{1}{2}\kappa^4 h^4 - \frac{1}{2}\kappa\kappa'' h^4\bigr]\,\dd z$.

\textbf{Step 2 (Zero-boundary-term one-parameter family and collimation convergence).} For any $b\in\R$, set $B_b(z) \equiv -\frac{1}{2}\kappa\kappa' h^4 + b\kappa^2 h^3 h' + \frac{1}{2}h(h')^3$. Using $h'' = -\kappa^2 h$, $B_b$ vanishes identically at $z_o$ (since $h(z_o)=0$), at $z_i<\infty$ (since $h(z_i)=0$), and as $z\to+\infty$ under collimation (since $h\to f$, $h',\kappa,\kappa'\to 0$)---even when $B(z_o), B(z_i) \neq 0$. Subtracting $B_b'(z)$ from $-4\mathcal{R}_4(h,h')$ and completing the square in $\kappa' h$ yields~\eqref{eq:Cs_family}, with all three coefficients non-negative iff $\frac{1}{2}+b-2b^2 \ge 0$, i.e., $b\in[\frac{1-\sqrt{5}}{4},\frac{1+\sqrt{5}}{4}]$. Likewise, $\int_{z_o}^{z_i}\kappa^2 h^2\,\dd z = \int_{z_o}^{z_i}(-h'')h\,\dd z = \int_{z_o}^{z_i}(h')^2\,\dd z$ with vanishing boundary term $[-h'h]_{z_o}^{z_i}=0$; differentiating $h''+\kappa^2 h = 0$ with respect to $\ln p_0$ ($\dot h \equiv p_0\partial_p h = 2\partial_\delta h$) gives $h\dot h'' - h''\dot h = 2\kappa^2 h^2$ and hence the differentiated Wronskian identity $[h\dot h' - h'\dot h]_{z_o}^{z_i} = 2\int_{z_o}^{z_i}\kappa^2 h^2\,\dd z$, whose surviving endpoint term is $-h'(z_i)\dot h(z_i) = -2h'(z_i)\partial_\delta h(z_i)$ for finite imaging ($h(z_o)=h(z_i)=\dot h(z_o)=0$) and $f\dot h'(\infty) = 2f\partial_\delta h'(\infty)$ under collimation once $h'(Z)\dot h(Z)\to 0$. Under collimation ($z_i = +\infty$), translating $z_o = 0$ without loss of generality, we verify both this endpoint limit and convergence of the fourth-order integral for $C_s$ (which in the collimation regime is defined by the convergent fourth-order Routhian integral $C_s = \lim_{Z\to+\infty}(-4\int_0^Z\mathcal{R}_4(h,h')\,\dd z)$, coinciding with~\eqref{eq:Cs_family} because $B_b(Z)\to 0$): first, since $\dot h'' + \kappa^2\dot h = 2\kappa^2 h$ with $\dot h(0)=\dot h'(0)=0$, $h(z)\to f\in\R\setminus\{0\}$, and $(1+z)^{1/2}\kappa\in L^2([0,\infty))$, we have $|h'(Z)| = |\int_Z^\infty\kappa^2 h\,\dd s| \le \frac{\|h\|_\infty}{Z}\int_Z^\infty s\kappa(s)^2\,\dd s = o(Z^{-1})$; meanwhile, writing $\dot h(z) = \int_0^z(z-s)\kappa(s)^2(2h(s)-\dot h(s))\,\dd s$ gives $\frac{|\dot h(z)|}{1+z} \le 2\|h\|_\infty\int_0^z\kappa^2\,\dd s + \int_0^z(1+s)\kappa(s)^2\frac{|\dot h(s)|}{1+s}\,\dd s$, so Gronwall's inequality yields $|\dot h(Z)| = O(Z)$ and hence $h'(Z)\dot h(Z) = o(Z^{-1})\cdot O(Z) \to 0$. Second, since $B = K_{0,R}*\bar b_0$ with $K_0\in\mathcal{S}(\R)$ and $|\bar b_0|\le\Bsat$, every axial derivative is uniformly bounded, in particular $M_3 \equiv \|\kappa'''\|_{L^\infty(\R)} \le \|K_{0,R}'''\|_{L^1}\kmax < \infty$. On each unit interval $I_k = [k,k+1]$ ($k\ge 0$), standard 1D interpolation gives an absolute constant $C \ge 1/2$ (chosen without loss of generality so $(2C)^{-1}\le 1$) such that $\|u'\|_{L^2(I_k)}^2 \le \epsilon\|u''\|_{L^2(I_k)}^2 + C\epsilon^{-1}\|u\|_{L^2(I_k)}^2$ for all $\epsilon\in(0,1]$; iterating once on $u'$ with $\epsilon_2 = 2C\epsilon$ yields $\|\kappa'\|_{L^2(I_k)}^2 \le 4C\epsilon^2\|\kappa'''\|_{L^2(I_k)}^2 + 2C\epsilon^{-1}\|\kappa\|_{L^2(I_k)}^2$ for all $\epsilon\in(0,(2C)^{-1}]$. Choosing $\epsilon = (2C(k+1))^{-1}$ on $I_k$ and summing over $k\ge 0$ yields $\int_0^\infty(\kappa')^2\,\dd z \le C^{-1}M_3^2\sum_{k=0}^\infty(k+1)^{-2} + 4C^2\int_0^\infty(1+z)\kappa(z)^2\,\dd z < \infty$. Since $h, h', \kappa$ are bounded on $[0,\infty)$ and $\kappa,\kappa'\in L^2([0,\infty))$, every term in~\eqref{eq:Cs_family} is in $L^1([0,\infty))$, ensuring absolute convergence of $C_s$ as $Z\to+\infty$.

\textbf{Step 3 (Exact integral identities and coupled lower envelope).} Because the primitive $h(h')^3$ vanishes at $z_o$ and $z_i$ and satisfies $\frac{\dd}{\dd z}(h(h')^3) = (h')^4 - 3\kappa^2 h^2(h')^2$, we obtain $\int_{z_o}^{z_i}\kappa^2 h^2(h')^2\,\dd z = \frac{1}{3}\int_{z_o}^{z_i}(h')^4\,\dd z$. Similarly, because the primitive $-\frac{1}{2}h(h')^2$ vanishes at $z_o$ ($h=0$) and $z_*$ ($h'=0$, or in the limit $z_*\to+\infty$ under collimation) and satisfies $\frac{\dd}{\dd z}(-\frac{1}{2}h(h')^2) = -\frac{1}{2}(h')^3 + \kappa^2 h^2 h'$, we obtain $\int_{z_o}^{z_*}\kappa^2 h^2 h'\,\dd z = \frac{1}{2}\int_{z_o}^{z_*}(h')^3\,\dd z$. Applying Cauchy--Schwarz,
\[
  \left(\frac{1}{2}\int_{z_o}^{z_*}(h')^3\,\dd z\right)^{\!2} = \left(\int_{z_o}^{z_*}\kappa^2 h^2 h'\,\dd z\right)^{\!2} \le \left(\int_{z_o}^{z_*}\kappa^4 h^4\,\dd z\right)\!\left(\int_{z_o}^{z_*}(h')^2\,\dd z\right) \le \left(\int_{z_o}^{z_i}\kappa^4 h^4\,\dd z\right) C_c.
\]
Note $C_c > 0$ since $h'(z_o)=1$. Substituting both identities into~\eqref{eq:Cs_family} proves~\eqref{eq:pareto_general}.

\textbf{Step 4 (Sturm--Picone comparison).} Set $W \equiv h'\bar h - h\bar h'$. Then $W(z_o)=0$ and $W' = (\bar\kappa^2-\kappa^2)h\bar h \ge 0$ while $h,\bar h > 0$. By Sturm comparison~\cite{coddington1955}, $h > 0$ on $(z_o,\bar z_*]$, hence $W \ge 0$, $(h/\bar h)' = W/\bar h^2 \ge 0$, and $h(z) \ge \bar h(z) > 0$. Since $\bar h'(z) \ge 0$ on $[z_o,\bar z_*]$, $W \ge 0$ implies $h'(z) \ge \frac{h(z)}{\bar h(z)}\bar h'(z) \ge \bar h'(z) \ge 0$, so $\bar z_* \le z_*$ and $\int_{z_o}^{z_*}(h')^p\,\dd z \ge \int_{z_o}^{\bar z_*}(\bar h')^p\,\dd z$ for all $p \ge 1$.

\textbf{Step 5 (Parts (iii) and (iv)).} Setting $\bar\kappa \equiv \kmax$ gives $\bar h(z) = \kmax^{-1}\sin(\kmax(z-z_o))$ on $[z_o, z_o+\frac{\pi}{2\kmax}]$, with $\int(\bar h')^2 = \frac{\pi}{4\kmax}$, $\int(\bar h')^3 = \frac{2}{3\kmax}$, and $\int(\bar h')^4 = \frac{3\pi}{16\kmax}$. When $z_i<\infty$, applying Step~4 backward from $z_i$ to $h_b(s) = -\operatorname{sgn}(h'(z_i))|M|\,h(z_i-s)$ (so $h_b(0)=0, h_b'(0)=+1$ regardless of the number of intermediate crossovers) on $[z_{*,b}, z_i]$ (where $z_{*,b} \in [z_*, z_i)$ is the last zero of $h'$ before $z_i$, making $(z_o,z_*)$ and $(z_{*,b},z_i)$ disjoint) yields $\int_{z_o}^{z_i}(h')^4\,\dd z \ge \frac{3\pi}{16\kmax}(1+|M|^{-4})$ and $\int_{z_o}^{z_*}(h')^3\,\dd z + \int_{z_{*,b}}^{z_i}|h'|^3\,\dd z \ge \frac{2}{3\kmax}(1+|M|^{-3})$ (with $\frac{1}{2}\int_{z_o}^{z_*}(h')^3 + \frac{1}{2}\int_{z_{*,b}}^{z_i}|h'|^3 \le \int_{z_o}^{z_i}\kappa^2 h^2|h'|\,\dd z \le (\int\kappa^4 h^4)^{1/2} C_c^{1/2}$). Substituting these into~\eqref{eq:Cs_family} gives~\eqref{eq:univ_Cc}--\eqref{eq:pareto_envelope} for all $b\in[\frac{1-\sqrt{5}}{4},\frac{1+\sqrt{5}}{4}]$. Differentiating the concave quadratic~\eqref{eq:pareto_envelope} in $b$ gives the unique stationary point $b^* = \frac{1}{4} + \frac{4(1+|M|^{-3})^2}{9\pi(1+|M|^{-4})\kmax C_c}$. Setting $t = |M|^{-1}\ge 0$, the identity $(1+t^4)(1+t^2) - (1+t^3)^2 = t^2(1-t)^2 \ge 0$ together with $\kmax C_c \ge \frac{\pi}{4}(1+t^2)$ implies $b^* \le \frac{1}{4} + \frac{16}{9\pi^2} = 0.4301265\dots < \frac{1+\sqrt{5}}{4}$ for all $|M|\in(0,\infty]$ and all admissible $C_c$, yielding~\eqref{eq:pareto_3term}; setting $b = \frac{1+\sqrt{5}}{4}$ (where $\frac{1}{2}+b-2b^2=0$) yields~\eqref{eq:pareto_product}. For Part~(iv), setting $\bar\kappa = \bar\kappa_{\Lambda,\eta}$ (or $\bar\kappa_{\Lambda,\eta}^+$ for unipolar walls with $0<\eta<1$) in Step~4 proves~\eqref{eq:ff_excess} (using $b=\frac{1}{4}$ in~\eqref{eq:Cs_family} to obtain $\frac{5}{24}\int(\bar h')^4$). Increasing $\Lambda$ strictly decreases the rescaled envelope $\bar\kappa/\kmax$ on a non-empty subinterval of $[z_o,\bar z_*]$, strictly increasing the Wronskian $W$ in Step~4 and hence proving strict monotonicity of $\Phi_c,\Phi_s,\Phi_c^+,\Phi_s^+$ in $\Lambda > 0$ (and strict excess over $\Lambda=0$, i.e., $\frac{\pi}{4}$ and $\frac{5\pi}{128}$). For $\eta=0$, rescaling $s = \sqrt{c_g\kmax/R}\,(z-z_o)$ maps the ramp segment $[z_o, z_{\mathrm{ramp}}]$ ($z_{\mathrm{ramp}} \equiv z_o + R/c_g$) to $[0, s_{\mathrm{ramp}}]$ with $s_{\mathrm{ramp}} = \sqrt{\Lambda/c_g}$ and $y''+s^2 y=0$, $y(0)=0, y'(0)=1$ (where $\bar h(z) = \sqrt{R/(c_g\kmax)}\,y(s)$, so $\bar h'(z) = y'(s)$), solved explicitly by $y(s) = \sqrt{2}\,\Gamma(5/4)\,s^{1/2} J_{1/4}(s^2/2)$ (with $y'(s) = \sqrt{2}\,\Gamma(5/4)\,s^{3/2} J_{-3/4}(s^2/2)$) whose first turning point is $s_1 = \sqrt{2 j_{-3/4,1}} = 1.454997\dots$: (a) if $\Lambda \ge \Lambda_* \equiv c_g s_1^2 = 2c_g j_{-3/4,1} \approx 2.808$, then $s_{\mathrm{ramp}} \ge s_1$ so $\bar z_* \le z_{\mathrm{ramp}}$ lies entirely inside the linear ramp, giving $\Phi_c(\Lambda) = \gamma_c\sqrt{\Lambda/c_g}$ and $\Phi_s(\Lambda) = \gamma_s\sqrt{\Lambda/c_g}$ exactly; (b) if $0 < \Lambda < \Lambda_*$, then $\bar z_* > z_{\mathrm{ramp}}$ and $\bar h$ matches $\bar h(z_{\mathrm{ramp}}) = \sqrt{R/(c_g\kmax)}\,y(s_{\mathrm{ramp}})$ and $\bar h'(z_{\mathrm{ramp}}) = y'(s_{\mathrm{ramp}}) > 0$ continuously to a cosine $A\cos(\kmax(z-z_{\mathrm{ramp}}) - \phi_0)$ on $[z_{\mathrm{ramp}}, \bar z_*]$, giving the closed-form sum of the partial ramp and cosine-tail integrals.

\textbf{Step 6 (Immersed unipolar collimating excesses, Part (v)).} For any unipolar wall $B_z(R,z)\ge 0$ a.e.\ (nontrivial since a focusing/collimating lens cannot have $\kappa\equiv 0$), Lemma~\ref{lem:kernel}(iii) guarantees $\kappa(z) > 0$ and $|\kappa'(z)/\kappa(z)| \le j_{0,1}/R$ everywhere. Define $D(z) \equiv (h'(z))^2 + \kappa(z)^2 h(z)^2 \in C^1([z_o,z_i])$. Using $h'' = -\kappa^2 h$, we obtain $D'(z) = 2\kappa(z)\kappa'(z) h(z)^2$, with $D(z_o) = 1$, $D(+\infty) = 0$ under collimation ($h'\to 0$, $h\to f\in\R\setminus\{0\}$, $\kappa\to 0$), and $D(z_i) = |M|^{-2}$ for finite real imaging ($h(z_i)=0$). Since $|\kappa\kappa' h^2| \le \frac{j_{0,1}}{R}\kappa^2 h^2 \in L^1([z_o,z_i])$, integrating $D'$ gives
\[
  1 - D(z_i) \;=\; -\int_{z_o}^{z_i} 2\kappa\kappa' h^2\,\dd z \;\le\; \frac{2j_{0,1}}{R}\int_{z_o}^{z_i}\kappa^2 h^2\,\dd z \;=\; \frac{2j_{0,1}}{R}\,C_c
\]
(and symmetrically $|1 - |M|^{-2}| \le \frac{2j_{0,1}}{R}C_c$ for finite imaging), proving~\eqref{eq:harnack_tretner} with zero monotonicity assumption on $h$. Now assume additionally $h' > 0$ on $[z_o,\infty)$ with $h'(\infty)=0$ (so $h(z) > 0$ and $f > 0$). Lemma~\ref{lem:kernel}(iii) yields $\kappa(s) \ge \kappa(z) e^{-j_{0,1}(s-z)/R}$ for all $s \ge z$, while $h(s) \ge h(z) > 0$. Integrating $-h'' = \kappa^2 h$ on $[z,\infty)$ gives
\[
  h'(z) = \int_z^\infty \kappa(s)^2 h(s)\,\dd s \;\ge\; \kappa(z)^2 h(z)\int_z^\infty e^{-2j_{0,1}(s-z)/R}\,\dd s \;=\; \frac{R}{2j_{0,1}}\kappa(z)^2 h(z),
\]
so $-h''(z) \le \min\bigl(\kmax^2 h(z), \frac{2j_{0,1}}{R}h'(z)\bigr)$. Writing $p(h) \equiv h'(z(h)) > 0$ on $[0,f)$ yields $\frac{\dd p}{\dd h} = \frac{h''}{h'} \ge -\min\bigl(\frac{\kmax^2 h}{p}, \frac{2j_{0,1}}{R}\bigr)$, $p(0)=1$. Because the right-hand side is continuous and locally Lipschitz in $p > 0$, Petrovitsch--Chaplygin comparison~\cite{walter1998} yields $f \ge \bar h_{\max}$ and $p(h) \ge \bar p(h)$ on $[0,\bar h_{\max}]$, where $\bar p(h) = \sqrt{1-\kmax^2 h^2}$ on $[0, h_c]$ ($\kmax h_c = \sin\theta_c$, $\tan\theta_c = 2j_{0,1}/\Lambda$) and $\bar p(h) = \cos\theta_c - \frac{2j_{0,1}}{R}(h-h_c)$ on $[h_c, \bar h_{\max}]$. Integrating $C_c = \int_0^f p(h)\,\dd h \ge \int_0^{\bar h_{\max}}\bar p(h)\,\dd h$ and simplifying $\frac{1}{4}\sin(2\theta_c) + \frac{\Lambda}{4j_{0,1}}\cos^2\theta_c = \frac{\cos\theta_c}{2\sin\theta_c}(\sin^2\theta_c+\cos^2\theta_c) = \frac{1}{2\tan\theta_c} = \frac{\Lambda}{4j_{0,1}}$ gives~\eqref{eq:imm_excess}, and $C_s \ge \frac{5}{24}\int_0^f p(h)^3\,\dd h$ gives~\eqref{eq:imm_Cs}.
\end{proof}

\begin{theorem}[Relativistic Electrostatic Round-Lens Companion]\label{thm:law1E}
Let $\mathbf{E} = -\nabla\Phi \in L^\infty(\Omega_R;\R^3)$ be an axisymmetric static harmonic electrostatic field in $\Omega_R$ obeying $|\mathbf{E}(R,z)|\le\Ebr$ (or the scalar longitudinal wall bound $|E_z(R,z)|\le\Ebr$) with strictly positive axial kinetic potential $U(z)\in[U_{\min}, U_{\max}]$ ($0 < U_{\min} \le U_{\max}$, no mirror turning points) and $U(z_o) = U_o$. Let $h \in C^2([z_o,z_i])$ be the normalized axial object ray solving the relativistic electrostatic paraxial ray equation
\[
  \bigl(p_0(z) h'(z)\bigr)' + \frac{p_0(z)\gamma(z) U''(z)}{4\Ustar(z)}\,h(z) = 0, \qquad h(z_o) = 0, \qquad h'(z_o) = 1,
\]
and satisfying either:
\begin{itemize}[leftmargin=2em]
  \item \textup{(Finite real image)} $h(z_i)=0$ for some $z_i > z_o$ with $U(z_i)=U_i$ and magnification $|M| = \sqrt{\Ustar_o}/(\sqrt{\Ustar_i}\,|h'(z_i)|) \in (0,\infty)$; or
  \item \textup{(Collimation, $|M|=\infty$)} $z_i = +\infty$ with $U(z)\to U_i \in [U_{\min}, U_{\max}]$, $z U'(z)\to 0$, $(1+|z|)^{1/2}U'\in L^2([z_o,\infty))$, $h(z)\to f\in\R\setminus\{0\}$, and $h'(z)\to 0$ as $z\to+\infty$ (with $|M|^{-1}\equiv 0$).
\end{itemize}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact relativistic electrostatic chromatic form:} With respect to $\delta = \dd\Phistar/\Phistar_o = (\gamma_o/\Ustar_o)\dd U$,
  \begin{equation}\label{eq:Cc_elec_exact}
    C_c^{\mathrm{elec}} = \frac{\sqrt{\Ustar_o}}{\gamma_o}\int_{z_o}^{z_i}\!\left[\frac{\gamma}{2\sqrt{\Ustar}}(h')^2 - \frac{U'}{4(\Ustar)^{3/2}}h h' + \frac{3\gamma(U')^2}{16(\Ustar)^{5/2}}h^2\right]\dd z \;>\; 0,
  \end{equation}
  whose quadratic integrand in $(h',h)$ is pointwise positive semidefinite (strictly positive definite wherever $U'(z)\neq 0$, with discriminant $-\frac{6\gamma^2-1}{16(\Ustar)^3}(U')^2 \le 0$ and Schur complement $\frac{6\gamma^2-1}{12\gamma\sqrt{\Ustar}}(h')^2$ in $h'$), ensuring $C_c^{\mathrm{elec}} > 0$ since $h'(z_o)=1$.
  \item \textbf{Exact relativistic Picht clear-bore floor:} Letting $\kappa_{E,\max} \equiv \frac{\sqrt{\gamma_{\min}^2+2}}{4\Ustar_{\min}}\Ebr$ and $\Lambda_E \equiv \kappa_{E,\max} R$,
  \begin{equation}\label{eq:Cc_elec_floor}
    C_c^{\mathrm{elec}} \;\ge\; \frac{\Ustar_o}{\gamma_o}\,\frac{6\gamma_{\max}^2 - 1}{2\gamma_{\max}(\gamma_{\max}^2+2)\Ustar_{\max}}\,\frac{1}{\kappa_{E,\max}}\!\left(\Phi_c^{\mathrm{obj}}(\Lambda_E) + \frac{\Phi_c^{\mathrm{img}}(\Lambda_E)}{|M|^2}\sqrt{\frac{\Ustar_o}{\Ustar_i}}\right),
  \end{equation}
  where $\Phi_c^{\mathrm{obj}} = \Phi_c(\Lambda_E)$ (the exact Bessel-$J_{1/4}$ function of Theorem~\ref{thm:law1}\textup{(iv)}) if the object is field-free ($U'(z_o)=0$) and $\frac{\pi}{4}$ otherwise, and $\Phi_c^{\mathrm{img}} = \Phi_c(\Lambda_E)$ if $z_i<\infty$ and the image is field-free ($U'(z_i)=0$) and $\frac{\pi}{4}$ otherwise (for collimation $|M|=\infty$, the second term vanishes identically). In the non-relativistic limit ($\gamma\to 1$), substituting the universal base endpoint factor $\Phi_c^{\mathrm{obj}}, \Phi_c^{\mathrm{img}} \ge \frac{\pi}{4}$ yields the weakened universal base bound $C_c^{\mathrm{elec}} \ge \frac{5\pi}{6\sqrt{3}}\frac{U_o U_{\min}}{U_{\max}\Ebr}\bigl(1+|M|^{-2}\sqrt{U_o/U_i}\bigr)$ (while the field-free Bessel-$J_{1/4}$ endpoint enhancements $\Phi_c(\Lambda_E)$ likewise survive this limit; for einzel lenses $U_o=U_i$, $\ge 1.5114\,\frac{U_o^2}{U_{\max}\Ebr}(1+|M|^{-2})$ for accelerating and $\ge 1.5114\,\frac{U_{\min}}{\Ebr}(1+|M|^{-2})$ for decelerating lenses), scaling linearly with $U_o/\Ebr$ in contrast to $\sqrt{\Ustar_o}/\Bsat$ for magnetic lenses.
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $p(r,z) = p_0(z)\bigl(1 - \frac{\gamma U''}{8\Ustar}r^2 + O(r^4)\bigr)$ gives paraxial Euler--Lagrange equation $(p_0 h')' + \frac{p_0\gamma U''}{4\Ustar}h = 0$~\cite{hawkes2018}. Shifting $\mathcal{E}\to\mathcal{E}+e\,\dd U$ shifts $U\mapsto U+\dd U$ at fixed $U',U''$. Transforming to the relativistic Picht variable $u = (\Ustar)^{1/4}h$~\cite{picht1932} eliminates $U''$ identically and gives $u'' + T_{\mathrm{rel}}(z) u = 0$, where $T_{\mathrm{rel}} = \frac{\gamma^2+2}{16(\Ustar)^2}(U')^2 \le \kappa_{E,\max}^2$ by Lemma~\ref{lem:kernel} ($|U'|\le\Ebr$) and strict monotonicity of $(\gamma^2+2)/(\Ustar)^2$ in $U>0$. Under collimation ($z_i = +\infty$), translating $z_o = 0$ without loss of generality, $(1+z)^{1/2}U'\in L^2([0,\infty))$ implies $(1+z)T_{\mathrm{rel}}\in L^1([0,\infty))$ and $u(z)\to (\Ustar_i)^{1/4}f$, so $|u'(Z)| = |\int_Z^\infty T_{\mathrm{rel}}u\,\dd s| \le \frac{\|u\|_\infty}{Z}\int_Z^\infty s T_{\mathrm{rel}}(s)\,\dd s = o(Z^{-1})$; together with $Z U'(Z)\to 0$ this gives $h'(Z) = (\Ustar)^{-1/4}u'(Z) - \frac{\gamma U'(Z)}{4(\Ustar)^{5/4}}u(Z) = o(Z^{-1})$. Meanwhile, the differentiated Picht variation $\dot u \equiv \partial_U u = (\Ustar)^{1/4}\dot h + \frac{\gamma}{4(\Ustar)^{3/4}}h$ solves $\dot u'' + T_{\mathrm{rel}}\dot u = -(\partial_U T_{\mathrm{rel}})u$ with $\dot u(0)=0$, $\dot u'(0) = \frac{\gamma_o}{4(\Ustar_o)^{3/4}}$, and $|\partial_U T_{\mathrm{rel}}| \le C_0 T_{\mathrm{rel}}$ on $[U_{\min},U_{\max}]$; integrating twice and dividing by $1+z$ gives $\frac{|\dot u(z)|}{1+z} \le |\dot u'(0)| + C_0\|u\|_\infty\int_0^z T_{\mathrm{rel}}\,\dd s + \int_0^z(1+s)T_{\mathrm{rel}}(s)\frac{|\dot u(s)|}{1+s}\,\dd s$, so Gronwall's inequality yields $|\dot u(Z)| = O(Z)$ and hence $|\dot h(Z)| = O(Z)$. Consequently, the differentiated collimation boundary term satisfies $p_0(Z)h'(Z)\dot h(Z) = o(Z^{-1})\cdot O(Z) \to 0$ as $Z\to+\infty$. Differentiating the self-adjoint paraxial operator with respect to $U$, integrating against $h$ on $[z_o,z_i]$ yields the differentiated Wronskian $[p_0(h\dot h' - h'\dot h)]_{z_o}^{z_i}$---whose surviving endpoint term is $-p_0(z_i)h'(z_i)\dot h(z_i)$ for finite imaging ($h(z_o)=h(z_i)=\dot h(z_o)=0$) and $p_0(z_i)f\dot h'(\infty)$ for collimation (since $p_0(Z)h'(Z)\dot h(Z)\to 0$)---and integrating the $U'' h^2$ term by parts (whose boundary term $\frac{U'}{8(\Ustar)^{3/2}}h^2$ vanishes at both endpoints) yields~\eqref{eq:Cc_elec_exact}. Completing the square in $u'$ inside~\eqref{eq:Cc_elec_exact} leaves the Schur complement $\frac{6\gamma^2-1}{2\gamma(\gamma^2+2)\Ustar}T_{\mathrm{rel}}(z)u^2$, whose prefactor is strictly decreasing in $U>0$. Pulling out its minimum at $U_{\max}$ and using $\int_{z_o}^{z_i}T_{\mathrm{rel}}u^2\,\dd z = \int_{z_o}^{z_i}(u')^2\,\dd z$ (whose boundary term $[-u'u]_{z_o}^{z_i}=0$ vanishes for both finite imaging and collimation since $u'\to 0, u\to (\Ustar_i)^{1/4}f$), we compare $u''+T_{\mathrm{rel}}u = 0$ via Theorem~\ref{thm:law1}(ii) with $u'(z_o) = (\Ustar_o)^{1/4}$ and $|u'(z_i)| = (\Ustar_o)^{1/2}(\Ustar_i)^{-1/4}|M|^{-1}$. In particular, whenever the object is field-free ($U'(z_o)=0$), Lemma~\ref{lem:kernel}(ii) applied to the harmonic electrostatic field $\mathbf{E}=-\nabla\Phi$ gives $|U''(z)| = |E_z'(0,0,z)| \le c_g\Ebr/R$ everywhere, whence $|U'(z)| \le \min(\Ebr, \frac{c_g\Ebr}{R}(z-z_o))$ and $\sqrt{T_{\mathrm{rel}}(z)} \le \min(\kappa_{E,\max}, \frac{c_g\kappa_{E,\max}}{R}(z-z_o)) = \bar\kappa_{\Lambda_E,0}(z)$ on $[z_o,\infty)$, yielding $\Phi_c^{\mathrm{obj}} = \Phi_c(\Lambda_E)$ by Theorem~\ref{thm:law1}(iv); symmetrically, whenever $z_i < \infty$ and the image is field-free ($U'(z_i)=0$), the backward ramp $|U'(z)| \le \min(\Ebr, \frac{c_g\Ebr}{R}(z_i-z))$ measured from $z_i$ yields $\Phi_c^{\mathrm{img}} = \Phi_c(\Lambda_E)$, proving~\eqref{eq:Cc_elec_floor}.
\end{proof}

\section{Law 2: 3D Static Magnetic Multipole Chromatic Matrix Law}\label{sec:law2}

In this section $\hat{\mathbf{e}}$ is any unit vector in the transverse plane, $R(\cdot)$ with an angle as argument is a rotation matrix, and $\theta_L(z)$ is the Larmor angle, by which a solenoid field has rotated the beam at $z$.

\begin{theorem}[3D Static Magnetic Multipole Chromatic Matrix Law]\label{thm:law2}
Let $\mathbf{B} = -\nabla\Psi_m \in L^\infty(\Omega_R;\R^3)$ be any static, space-charge-free, current-free 3D purely magnetic field in the clear bore $\Omega_R$ with $|\mathbf{B}(R,\theta,z)|\le\Bsat$ and a straight optic axis ($\mathbf{B}_\perp(0,0,z)\equiv\mathbf{0}$), admitting arbitrary solenoids $B(z)$, arbitrary rotated normal and skew quadrupoles $G(z) = \begin{pmatrix} g_1 & -g_2 \\ -g_2 & -g_1\end{pmatrix}$ with $g_1 = -\operatorname{Im} c_2$, $g_2 = \RePart c_2$, and $\|G(z)\|_2 = g(z) = |c_2(z)|$, and arbitrary higher multipoles $m \ge 3$. Let $\Xlab \in C^2([z_o,z_i];\R^{2\times 2})$ be the fundamental axial-ray matrix in the laboratory frame solving
\begin{equation}\label{eq:lab_ode}
  p_0 \Xlab'' + q B(z) J \Xlab' + \frac{1}{2}q B'(z) J \Xlab + q G(z)\Xlab = 0, \qquad J = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix},
\end{equation}
with $\Xlab(z_o) = 0$, $\Xlab'(z_o) = I_2$, forming a real stigmatic (or anamorphic) image $\Xlab(z_i) = 0$ for some $z_i > z_o$ with invertible magnification matrix $M = (\Xlab'(z_i))^{-T}$ (allowing arbitrary immersion at $z_o,z_i$). Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact symmetric positive-definite Dirichlet matrix identity:} The object-referred $2\times 2$ chromatic aberration matrix with respect to $\delta = \Delta\Phistar/\Phistar_0 = 2\Delta p/p_0$ satisfies
  \begin{equation}\label{eq:Cc_mat_id}
    \Ccmat \;\equiv\; -M^{-1}\left.\frac{\partial \Xlab(z_i)}{\partial(\Delta\Phistar/\Phistar_0)}\right|_{\delta=0} \;=\; \frac{1}{2}\int_{z_o}^{z_i} \bigl(\Xlab'(z)\bigr)^T \Xlab'(z)\,\dd z \;\succ\; 0.
  \end{equation}
  In particular, $\Ccmat = \Ccmat^T$ is automatically symmetric positive definite: neither principal chromatic aberration can vanish or become negative on a straight optic axis. Courant's directional integrated identity~\cite[Eqs.~(12)--(13)]{courant1971} specializes directly to the directional quadratic form $\hat{\mathbf{e}}^T\Ccmat\hat{\mathbf{e}} = \frac{1}{2}\int_{z_o}^{z_i}|\Xlab'\hat{\mathbf{e}}|^2\,\dd z$ under our factor-of-two convention (with symmetry following from symplectic variation, alongside Rose's trace positivity~\cite{rose1971,rose2009} and drift--quadrupole quadratic forms~\cite{balandin2013}), while Part~\textup{(iii)} below supplies the quantitative 3D bore-saturation Loewner floor and its strictness for harmonic stigmatic columns.
  \item \textbf{Shielded and low-field working-distance Loewner floor:} In a piecewise paraxial magnetically shielded column where ideal high-permeability shields isolate field-free working-distance drifts ($B\equiv 0$, $G\equiv 0$ on disjoint intervals $[z_o, z_o+d_o]$ and $[z_i-d_i, z_i]$, $d_o + d_i \le z_i - z_o$, assuming continuous trajectory and slope $(\Xlab,\Xlab')$ across the zero-thickness hard-edge shield interfaces---equivalently continuous canonical position and momentum with zero axial jump in the vector potential---analogous to the shielded-drift model of Theorem~\ref{thm:law4}\textup{(ii)}), $\Ccmat \succeq \frac{1}{2}(d_o I_2 + d_i M^{-1}M^{-T})$. In an unshielded real-analytic harmonic bore $\Omega_R$ (where exact vanishing of the axial coefficients $B(z)$ and $G(z)$ on an open interval forces $B\equiv 0$ and $G\equiv 0$ identically on $\R$---even if higher multipoles $m\ge 3$ remain nonzero---yielding $\Xlab(z)=(z-z_o)I_2$ with no real image), whenever the residual field obeys $|\kappa(z)|\le\epsilon\kmax$ and $g(z)\le\epsilon\Bsat/R$ on disjoint intervals $[z_o, z_o+d_o]$ and $[z_i-d_i, z_i]$ ($d_o + d_i \le z_i - z_o$) with $\Lambda_{\mathrm{wd}} \equiv (\epsilon\kmax)^2 + 2\epsilon\kmax/R$ satisfying $\sqrt{\Lambda_{\mathrm{wd}}}\max(d_o,d_i) \le \pi/2$, the identical floor holds up to an explicit $O(\epsilon)$ correction:
  \[
    \Ccmat \;\succeq\; \frac{d_o}{2}\!\left(1 - \frac{1}{3}\Lambda_{\mathrm{wd}} d_o^2\right)I_2 \;+\; \frac{d_i}{2}\!\left(1 - \frac{1}{3}\Lambda_{\mathrm{wd}} d_i^2\right)M^{-1}M^{-T}.
  \]
  \item \textbf{Universal 3D bore-saturation Loewner floor (immersed-inclusive):} Define
  \begin{equation}\label{eq:Lam_max_def}
    \Lambda_{\max} \;\equiv\; \kmax^2 + \frac{2\kmax}{R} \;=\; \left(\frac{e\Bsat}{2p_0}\right)^2 + \frac{e\Bsat}{p_0 R}
  \end{equation}
  (and strictly $\Lambda_{\max} = \frac{2\kmax}{R} = \frac{e\Bsat}{p_0 R}$ for pure quadrupole systems $B\equiv 0$). Then in the Loewner positive-semidefinite matrix order,
  \begin{equation}\label{eq:Cc_loewner}
    \Ccmat \;\succeq\; \frac{\pi}{8\sqrt{\Lambda_{\max}}}\!\left(I_2 + M^{-1}M^{-T}\right).
  \end{equation}
  The scalar prefactor $\frac{\pi}{8}$ is sharp on 1D single-plane (line-image) pure magnetic quadrupole focusing ($B\equiv 0$, constant saturated gradient $g\equiv\Bsat/R$, where the orthogonal plane defocuses); 2D stigmatic multipole columns necessarily lie strictly above~\eqref{eq:Cc_loewner}. For pure round lenses ($G\equiv 0$, replacing $\Lambda_{\max}$ by $\kmax^2$), $\Xlab = h R(-\theta_L) = h R(\theta_L)^T$ doubles the lab-frame Dirichlet integrand via $(\Xlab')^T\Xlab' = ((h')^2 + \kappa^2 h^2)I_2$ and recovers~\eqref{eq:univ_Cc} ($\frac{\pi}{4\kmax}(1+|M|^{-2})I_2$) identically.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Self-adjoint Maupertuis action and symplectic magnification).} The laboratory-frame paraxial magnetic Lagrangian is $L_2(\mathbf{x},\mathbf{x}';z,p) = \frac{p}{2}|\mathbf{x}'|^2 + \frac{qB}{2}(\mathbf{x}')^T J\mathbf{x} - \frac{q}{2}\mathbf{x}^T G(z)\mathbf{x}$, where the magnetic terms are independent of $p$. Its Euler--Lagrange operator $\mathcal{L}_p[\mathbf{x}] = -p\mathbf{x}'' - qBJ\mathbf{x}' - \frac{1}{2}qB'J\mathbf{x} - qG\mathbf{x}$ is formally self-adjoint. For the field-ray matrix $\mathbf{Y}$ ($\mathbf{Y}(z_o)=I_2$) and canonical momentum $\mathbf{P}_X = p_0\Xlab' + \frac{qB}{2}J\Xlab$, the symplectic Wronskian $\mathbf{Y}^T\mathbf{P}_X - \mathbf{P}_Y^T\Xlab = p_0 I_2$ is constant; evaluating at $\Xlab(z_i)=0$ yields $M = \mathbf{Y}(z_i) = (\Xlab'(z_i))^{-T}$, hence $M^{-1} = (\Xlab'(z_i))^T$.

\textbf{Step 2 (Exact quadratic variation).} Differentiating $\mathcal{L}_p[\Xlab]=0$ with respect to $\ln p$ at $p=p_0$ ($\dot{\mathbf{X}} \equiv p_0\partial_p\Xlab$) gives $\mathcal{L}_{p_0}[\dot{\mathbf{X}}] = p_0\Xlab''$ with $\dot{\mathbf{X}}(z_o)=0$. Left-multiplying by $\Xlab^T$ and integrating over $[z_o,z_i]$: because $\Xlab(z_o)=\Xlab(z_i)=0$, every magnetic boundary term vanishes identically, leaving $p_0(\Xlab'(z_i))^T\dot{\mathbf{X}}(z_i) = \int_{z_o}^{z_i} p_0\Xlab^T\Xlab''\,\dd z = -p_0\int_{z_o}^{z_i}(\Xlab')^T\Xlab'\,\dd z$. Dividing by $-2p_0$ ($\partial_\delta = \frac{1}{2}p_0\partial_p$) proves~\eqref{eq:Cc_mat_id}. Positive definiteness follows because $\hat{\mathbf{e}}^T\Ccmat\hat{\mathbf{e}}=0 \implies \Xlab'\hat{\mathbf{e}}\equiv 0$, contradicting $\Xlab'(z_o)\hat{\mathbf{e}}=\hat{\mathbf{e}}\neq 0$. Part~(ii) follows in the shielded case directly from $\Xlab'\equiv I_2$ on $[z_o, z_o+d_o]$ and $\Xlab'\equiv M^{-T}$ on $[z_i-d_i, z_i]$; in an unshielded real-analytic bore with residual field bound $\Lambda_{\mathrm{wd}}$ on the disjoint drifts, the radial Sturm comparison of Step~3 below gives $u'(z)\ge\cos(\sqrt{\Lambda_{\mathrm{wd}}}(z-z_o))$ on $[z_o, z_o+d_o]$ (and symmetrically backward from $z_i$), whence $\frac{1}{2}\int_0^{d_o}\cos^2(\sqrt{\Lambda_{\mathrm{wd}}}\,s)\,\dd s \ge \frac{1}{2}\int_0^{d_o}(1-\Lambda_{\mathrm{wd}} s^2)\,\dd s = \frac{d_o}{2}(1-\frac{1}{3}\Lambda_{\mathrm{wd}} d_o^2)$.

\textbf{Step 3 (Radial Sturm comparison in the Larmor frame).} Fix any unit vector $\hat{\mathbf{e}}\in S^1$ and set $\mathbf{x}(z) = \Xlab(z)\hat{\mathbf{e}}$, $\mathbf{r}(z) = R(\theta_L(z))\mathbf{x}(z)$ with $R(\theta_L) = e^{-\theta_L J}$ and $\theta_L' = -\frac{qB}{2p_0}$ (which equals $\kappa$ under our electron convention $q=-e$, with $|\theta_L'| = |\kappa| \le \kmax$ for general charge $q\neq 0$). Then $\mathbf{r}'' + M_{\mathrm{Lar}}(z)\mathbf{r} = 0$, where $M_{\mathrm{Lar}} = (\theta_L')^2 I_2 + Q_{\mathrm{Lar}}$ is symmetric with $\|Q_{\mathrm{Lar}}\|_2 = \frac{e}{p_0}g(z)$. By Lemma~\ref{lem:kernel}(ii), $|\theta_L'|\le\kmax$ and $g\le\Bsat/R$, so $\lambda_{\max}(M_{\mathrm{Lar}}(z)) \le \Lambda_{\max}$. Letting $u(z) \equiv |\mathbf{x}(z)| = |\mathbf{r}(z)|$ on $(z_o, z_1)$ (up to the first zero $z_1 \le z_i$ of $u$ after $z_o$) and $z_* \in (z_o, z_1)$ be its first local maximum ($u'(z_*)=0$), we have $u \in C^2(z_o, z_1)$, $u(z_o)=0$, $u'(z_o^+)=1$, $|\mathbf{x}'|^2 \ge (u')^2$, and
\[
  u'' = -\frac{\mathbf{r}^T M_{\mathrm{Lar}}\mathbf{r}}{u} + \frac{|\mathbf{r}\times\mathbf{r}'|^2}{u^3} \;\ge\; -\Lambda_{\max}\,u.
\]
Comparing directly against $\bar h(z) = \Lambda_{\max}^{-1/2}\sin(\sqrt{\Lambda_{\max}}(z-z_o))$ on $[z_o,\bar z_*]$ ($\bar z_* = z_o + \frac{\pi}{2\sqrt{\Lambda_{\max}}}$) via the Wronskian $W = u'\bar h - u\bar h'$ gives $W(z_o)=0$ and $W' = (u'' + \Lambda_{\max} u)\bar h \ge 0$ while $u > 0$, whence $(u/\bar h)' = W/\bar h^2 \ge 0$, forcing $z_1 > \bar z_*$, $u(z) \ge \bar h(z)$, and $u'(z) \ge \bar h'(z) \ge 0$ on $[z_o,\bar z_*]$ (so $\bar z_* \le z_*$). Applying the identical comparison backward from $z_i$ to $u_b(s) = u(z_i-s)/|M^{-T}\hat{\mathbf{e}}|$ up to the last local maximum $z_{*,b} \in [z_*, z_i)$ (so $(z_o,z_*)$ and $(z_{*,b},z_i)$ are disjoint, with $|\mathbf{x}'(z_i)|^2 = \hat{\mathbf{e}}^T M^{-1}M^{-T}\hat{\mathbf{e}}$) gives $\hat{\mathbf{e}}^T\Ccmat\hat{\mathbf{e}} \ge \frac{\pi}{8\sqrt{\Lambda_{\max}}}(1 + \hat{\mathbf{e}}^T M^{-1}M^{-T}\hat{\mathbf{e}})$. Since $\hat{\mathbf{e}}\in S^1$ is arbitrary,~\eqref{eq:Cc_loewner} holds in the Loewner order. Finally, equality in~\eqref{eq:Cc_loewner} cannot be attained by any 2D stigmatic column in a harmonic bore: if $\hat{\mathbf{e}}^T\Ccmat\hat{\mathbf{e}}$ attained equality for some $\hat{\mathbf{e}}\in S^1$, then both $|\mathbf{x}'|^2 = (u')^2$ (forcing $\mathbf{x}\times\mathbf{x}'\equiv 0$, i.e., fixed laboratory direction) and $u'' = -\Lambda_{\max} u$ (forcing $\mathbf{r}\times\mathbf{r}'\equiv 0$, i.e., fixed Larmor direction) would hold throughout $(z_o,\bar z_*)$, forcing $\theta_L'\equiv 0$ ($B\equiv 0$) on $(z_o,\bar z_*)$. Under the general definition $\Lambda_{\max} = \kmax^2 + \frac{2\kmax}{R}$ of~\eqref{eq:Lam_max_def}, this already contradicts $\hat{\mathbf{e}}^T M_{\mathrm{Lar}}\hat{\mathbf{e}} = \hat{\mathbf{e}}^T Q_{\mathrm{Lar}}\hat{\mathbf{e}} \le \frac{2\kmax}{R} < \Lambda_{\max}$ (since $\kmax > 0$); under the tighter pure-quadrupole definition $\Lambda_{\max} = \frac{2\kmax}{R} = \frac{e\Bsat}{p_0 R}$, we obtain $\hat{\mathbf{e}}^T Q_{\mathrm{Lar}}(z)\hat{\mathbf{e}} \equiv \frac{e\Bsat}{p_0 R}$ on $(z_o,\bar z_*)$, which by real-analyticity of $c_2(z)$ in $\Omega_R$ forces a constant quadrupole $G(z)\equiv G_0$ throughout $[z_o,z_i]$, whose orthogonal eigendirection $\hat{\mathbf{e}}_\perp$ obeys $h_\perp'' - \Lambda_{\max} h_\perp = 0$ ($h_\perp(z) = \Lambda_{\max}^{-1/2}\sinh(\sqrt{\Lambda_{\max}}(z-z_o)) > 0$ for all $z > z_o$), contradicting stigmatic imaging $\Xlab(z_i)=0$.
\end{proof}

\begin{remark}[Sharpness of the straight-axis hypothesis via an exact 3D harmonic curved-axis sector]\label{rem:curved_axis}
Assuming a straight optic axis ($\mathbf{B}_\perp(0,0,z)\equiv\mathbf{0}$) is indispensable: in cylindrical coordinates $(\rho,\phi,y)$ with circular reference orbit $\rho_0 = 1$, $y = 0$, $p_0/e = 1$ ($q=-e$), consider the exact 3D axisymmetric harmonic scalar potential
\begin{align*}
  \Psi_m(\rho,y) &\;=\; -\!\left[a_0\,y + a_1\,y\ln\rho + a_2\,y\!\left(\rho^2 - \frac{2}{3}y^2\right)\right], \\
  a_1 &\;=\; -\frac{1}{4} - S_2, \qquad a_2 \;=\; \frac{4S_2 - 1}{8}, \qquad a_0 \;=\; \frac{9 - 4S_2}{8},
\end{align*}
which satisfies $\Delta\Psi_m = (\partial_\rho^2 + \rho^{-1}\partial_\rho + \partial_y^2)\Psi_m \equiv 0$ identically on $\rho > 0$ (so $\mathbf{B} = -\nabla\Psi_m$ obeys $\nabla\cdot\mathbf{B} \equiv 0$, $\nabla\times\mathbf{B} \equiv \mathbf{0}$ with zero radial truncation) and has median-plane vertical field $B_y(1+x,0) = 1 - \frac{1}{2}x + S_2 x^2 + O(x^3)$ (field index $n = \frac{1}{2}$). Its equal first-order horizontal and vertical wavenumbers $k_x = k_y = 1/\sqrt{2}$ produce exact 2D stigmatic point-to-point imaging at the radial exit plane $\phi_i = \pi\sqrt{2}$ with magnification $M = -I_2$. Retaining all geometric curvature terms of the exact 3D non-paraxial cylindrical Lorentz equations in exit coordinates $(x,y) = (\rho - 1, y)$ yields the exact object-referred $2\times 2$ chromatic matrix (with respect to $\delta = \dd\Phistar/\Phistar_0 = 2\dd p/p_0$)
\[
  \Ccmat(S_2) \;=\; \frac{\pi\sqrt{2}\,(3 - 8 S_2)}{4}\,\diag(1, -1),
\]
which is already indefinite with $\tr\Ccmat = 0$ at $S_2 = 0$ ($C_{cx} = +3.332$, $C_{cy} = -3.332 < 0$), has identically vanishing aperture-linear chromatic aberration matrix $\Ccmat = \mathbf{0}$ at $S_2 = \frac{3}{8}$, and reverses sign to $C_{cx} = -5.554 < 0$, $C_{cy} = +5.554$ at $S_2 = 1$ (verified symbolically and against exact 3D non-paraxial Lorentz tracking in Section~\ref{sec:numerics}). Note that for every $S_2$, the first-order horizontal trajectory $x_1(\phi) = a_x\sqrt{2}\sin(\phi/\sqrt{2}) + \rho_0(1-\cos(\phi/\sqrt{2}))\delta$ retains a nonzero axial first-order lateral dispersion $(x|\delta) \equiv \partial x_i/\partial\delta = 2\rho_0$ at $\phi_i = \pi\sqrt{2}$ (with $(y|\delta) = 0$). Thus this single sector is dispersive rather than a dispersion-free achromat (consistent with excluding dispersive dipoles from straight-axis Law~3), while strictly demonstrating that Law~2's straight-axis positivity $\Ccmat \succ 0$ cannot extend unchanged to curved optical axes.
\end{remark}

\section{Law 3: Relativistic Crossed-Field (\texorpdfstring{$\mathbf{E}\times\mathbf{B}$}{E x B}) Achromat Breakdown and Energy Law}\label{sec:law3}

The matrices $D_E(z)$ and $G_B(z)$ are the coefficient matrices of the electric and the magnetic quadrupole field, $G_B$ being the matrix $G$ of Theorem~\ref{thm:law2}. In the principal planes of a crossed quadrupole, $\kappa_E$ and $\kappa_M$ are the focusing strengths of its electric and its magnetic part, so that a ray in the first plane obeys $x''+(\kappa_M+\kappa_E)x=0$. For a column of length $L$ let $\omega=2\pi/L$, and let $\lambda_1=\hat{\lambda}_1/L^2$, with $\hat{\lambda}_1=28.0233\ldots$, be the smallest positive eigenvalue of $-u''=\lambda\sin(\omega z)u$ on $(0,L)$ with $u(0)=u(L)=0$. (The eigenvalues $\lambda_1(z)\ge\lambda_2(z)$ in~\eqref{eq:round_nogo} are different quantities.) $E_{\mathrm{peak}}(L)$ and $B_{\mathrm{peak}}(L)$ are the largest values of $|\mathbf{E}|$ and $|\mathbf{B}|$ in the closed bore for the explicit column of Part~(ii). $I_2$ is the identity matrix, but $I_2(x)$ and $I_2'(x)$ with an argument are the modified Bessel function and its derivative.

\begin{theorem}[Relativistic Crossed-Field Achromat Breakdown and Stored-Energy Law]\label{thm:law3}
Let $(\mathbf{E},\mathbf{B}) = (-\nabla\Phi,-\nabla\Psi_m) \in L^\infty(\Omega_{R_c};\R^3\times\R^3)$ be any static straight-axis electromagnetic field inside clear bore $\Omega_{R_c}$ ($\mathbf{E}_\perp(0,0,z)=\mathbf{B}_\perp(0,0,z)\equiv\mathbf{0}$) with bore-wall ceilings $|\mathbf{E}(R_c,\theta,z)|\le\Ebr$ and $|\mathbf{B}(R_c,\theta,z)|\le\Bsat$, constant axial potential $\Phi(0,0,z)\equiv\Phi_0$ (axial kinetic potential $U_0 > 0$, Lorentz factor $\gamma_0 > 1$, velocity $v_0 = \beta_0 c$, momentum $p_0 = \gamma_0 m v_0$), arbitrary solenoids $B(z)$, magnetic quadrupoles $G_B(z)$, and electrostatic quadrupoles $D_E(z)$ (real symmetric traceless with $\|D_E(z)\|_2 = g_E(z) \le \Ebr/R_c$ by Lemma~\ref{lem:kernel}). Let $\Xlab\in C^2([z_o,z_i];\R^{2\times 2})$ be the fundamental laboratory-frame axial-ray matrix with $\Xlab(z_o)=0$, $\Xlab'(z_o)=I_2$, forming a real-to-real stigmatic image $\Xlab(z_i)=0$ with invertible $\Xlab'(z_i)$ over column length $L \equiv z_i - z_o > 0$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact relativistic crossed-field chromatic identity:} With respect to $\delta = \Delta\Phistar/\Phistar_0 = 2\Delta\mathcal{E}/(p_0 v_0)$,
  \begin{equation}\label{eq:Cc_ExB}
    \Ccmat \;=\; \frac{1}{2}\int_{z_o}^{z_i} \bigl(\Xlab'(z)\bigr)^T \Xlab'(z)\,\dd z \;+\; \frac{1}{2\gamma_0^2 p_0 v_0}\int_{z_o}^{z_i} \Xlab(z)^T \bigl(q D_E(z)\bigr)\Xlab(z)\,\dd z.
  \end{equation}
  \item \textbf{Round-beam chromatic-trace no-go and single-mode 3D harmonic realization of the Kel'man--Yavor achromat:} Letting $\lambda_1(z) \ge \lambda_2(z) \ge 0$ be the eigenvalues of $\Xlab(z)\Xlab(z)^T$,
  \begin{equation}\label{eq:round_nogo}
    \tr\!\bigl(\Xlab^T(q D_E)\Xlab\bigr) \;\ge\; -e g_E(z)\bigl(\lambda_1(z) - \lambda_2(z)\bigr) \qquad (e = |q|).
  \end{equation}
  In particular, a rotationally symmetric beam ($\lambda_1\equiv\lambda_2$) receives identically zero chromatic-trace reduction from any electrostatic quadrupole (a traceless quadrupole may reduce one principal chromatic eigenvalue only at an equal-and-opposite penalty in the orthogonal plane, ruling out $\tr(\Ccmat)\le 0$ and $\Ccmat=\mathbf{0}$); beam anisotropy ($\lambda_1(z) > \lambda_2(z)$ on a set of positive measure) is mathematically mandatory. Conversely, intermediate line foci ($\det\Xlab = 0$ on $(z_o,z_i)$) are \emph{not} mathematically required: applying the classical Kel'man--Yavor local crossed-quadrupole achromatic condition $\kappa_M = -(1+\gamma_0^{-2})\kappa_E$~\cite{kelman1961,yavor1964} (which makes the first-order quadrupole focusing strength energy-independent for any axial profile) inside a single-mode cylindrical harmonic bore yields, for every $R_c > 0$, $U_0 > 0$, $\Ebr > 0$, and $\Bsat > 0$, an explicit family with closed-form single-mode 3D harmonic fields (and paraxial rays given by the positive principal Dirichlet eigenfunction of $-u'' = \lambda_1\sin(\omega z)u$) forming bounded, strictly positive-potential ($U(r,\theta,z) > 0$ on $\overline{\Omega}_{R_c}$) straight-axis columns parameterized by length $L > L_{\min}(R_c,U_0,\Ebr,\Bsat)$---where $L_{\min}$ is the largest of the explicit aspect-ratio ($L \ge \pi R_c$), potential-positivity ($U > 0$), electric-ceiling ($E_{\mathrm{peak}}(L) \le \Ebr$), and magnetic-ceiling ($B_{\mathrm{peak}}(L) \le \Bsat$) thresholds given in the proof---that simultaneously obey $|\mathbf{E}|\le\Ebr$ and $|\mathbf{B}|\le\Bsat$ on $\overline{\Omega}_{R_c}$ and achieve exact stigmatic imaging $\Xlab(z_i)=0$, exact full-matrix achromaticity $\Ccmat=\mathbf{0}$, and strictly zero interior line images ($\det\Xlab(z) > 0$ on $(z_o,z_i)$). Writing $P \equiv (mc^2/e)\gamma_0^3\beta_0^2$ and $x_c \equiv 2\pi R_c/L \le 2$, the family's exact \emph{realized peak-field resource ratio} satisfies
  \begin{equation}\label{eq:achromat_ratio}
    \frac{E_{\mathrm{peak}}(L)\,L^2/R_c}{\pi^2 P} \;=\; \frac{\hat{\lambda}_1}{\pi^2}\,\frac{4 I_2'(x_c)}{x_c}, \qquad \frac{4 I_2'(x_c)}{x_c} = 1 + \frac{x_c^2}{6} + \frac{x_c^4}{128} + \cdots \;>\; 1,
  \end{equation}
  so for every $\epsilon > 0$, all sufficiently slender members ($L > L_{\min}$ with $R_c/L$ sufficiently small) satisfy both ceilings and $U>0$ while achieving realized peak-field resource ratio strictly below $\hat{\lambda}_1/\pi^2 + \epsilon$ (approaching the slender-bore asymptotic limit $\hat{\lambda}_1/\pi^2 \approx 2.8394$ from above as $R_c/L \to 0$; this concerns the realized peak field $E_{\mathrm{peak}}(L)$ rather than an arbitrary prescribed ceiling $\Ebr$, which can exceed $E_{\mathrm{peak}}(L)$ arbitrarily when $L \gg L_{\min}$ or when $\Bsat$ is the binding constraint). Because this single-mode sinusoidal realization extends periodically over $z\in\R$, it has infinite total electrostatic energy on $\Omega_{R_c}$ and is distinct from the finite-energy setting $\mathbf{E}\in L^2(\Omega_{R_c})$ of Part~\textup{(iv)}.
  \item \textbf{Parameter-free relativistic breakdown-length floor:} Achieving even single-plane achromaticity ($\lambda_{\min}(\Ccmat)\le 0$, which follows from $\Ccmat=\mathbf{0} \implies \tr\Ccmat\le 0 \implies \lambda_{\min}(\Ccmat)\le 0$) requires
  \begin{equation}\label{eq:Ebr_ceiling}
    \frac{\Ebr\,L^2}{R_c} \;\ge\; \pi^2\,\frac{mc^2}{e}\,\gamma_0(\gamma_0^2 - 1) \;=\; \pi^2\,\frac{mc^2}{e}\,\gamma_0^3\beta_0^2.
  \end{equation}
  In the non-relativistic limit ($\gamma_0\to 1$), $\Ebr L^2/R_c \ge 2\pi^2 U_0$; at relativistic energies the required breakdown-length product explodes as $\gamma_0^3\beta_0^2$ ($6.17\times$ higher at $300\,\mathrm{kV}$ than at $80\,\mathrm{kV}$, and $58.6\times$ higher at $1\,\mathrm{MV}$).
  \item \textbf{Stored electrostatic bore-energy floor:} Assuming finite bore energy $\mathbf{E}\in L^2(\Omega_{R_c};\R^3)$, achieving $\lambda_{\min}(\Ccmat)\le 0$ requires total stored electrostatic energy $U_E = \frac{\varepsilon_0}{2}\int_{\Omega_{R_c}}|\mathbf{E}|^2\,\dd V$ obeying
  \begin{equation}\label{eq:UE_floor}
    U_E \;\ge\; \frac{\pi\varepsilon_0 R_c^4}{4 C_{\mathrm{Sob},4} L^3}\!\left(\frac{mc^2}{e}\right)^{\!2}\gamma_0^2(\gamma_0^2-1)^2 \;=\; \frac{16\pi \mathcal{K}_0^4}{3}\,\varepsilon_0\frac{R_c^4}{L^3}\!\left(\frac{mc^2}{e}\right)^{\!2}\gamma_0^6\beta_0^4,
  \end{equation}
  where $C_{\mathrm{Sob},4} = \frac{3}{64 \mathcal{K}_0^4} = 0.015866910\dots$ is the sharp 1D $H_0^1([0,L]) \hookrightarrow L^4([0,L])$ Sobolev constant, with $\mathcal{K}_0 \equiv \int_0^1 (1-t^4)^{-1/2}\,\dd t = \frac{\Gamma(1/4)^2}{4\sqrt{2\pi}} = 1.311028777\dots$.
  \item \textbf{Varying-potential deceleration extension (no mirror turning points):} If the axial kinetic potential varies smoothly over $U(z) \in [U_{\min}, U_{\max}]$ ($U_{\min} > 0$, Lorentz factors $\gamma_{\min} \le \gamma(z) \le \gamma_{\max}$, speeds $\beta_{\min} \le \beta(z) \le \beta_{\max}$) while maintaining a straight optic axis and $|\mathbf{E}|_{r=R_c} \le \Ebr$, then with $\Ccmat \equiv -M^{-1}\partial_\delta\Xlab(z_i)|_{\delta=0} = -\frac{\Ustar_o}{\gamma_o p_0(z_o)}p_0(z_i)\Xlab'(z_i)^T\partial_U\Xlab(z_i)$ achieving $\lambda_{\min}(\Ccmat)\le 0$ still requires
  \begin{equation}\label{eq:Ebr_decel}
    \frac{\Ebr\,L^2}{R_c} \;\ge\; \pi^2\,\frac{6\gamma_{\max}^2 - 1}{6\gamma_{\max}^2}\,\frac{\beta_{\min}}{\beta_{\max}}\,\frac{mc^2}{e}\,\gamma_{\min}(\gamma_{\min}^2 - 1).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $p(\mathbf{x},z;\mathcal{E}) = c^{-1}\sqrt{(\mathcal{E}-q\Phi_0-\frac{1}{2}q\mathbf{x}^T D_E\mathbf{x})^2 - m^2c^4}$ to second order in $\mathbf{x}$ gives $L_2 = \frac{p_0(\mathcal{E})}{2}|\mathbf{x}'|^2 + \frac{qB}{2}(\mathbf{x}')^T J\mathbf{x} - \frac{q}{2v_0(\mathcal{E})}\mathbf{x}^T D_E\mathbf{x} - \frac{q}{2}\mathbf{x}^T G_B\mathbf{x}$. Using exact relativistic identities $\partial_\mathcal{E} p_0 = 1/v_0$ and $\partial_\mathcal{E}(1/v_0) = -1/(\gamma_0^2 p_0 v_0^2)$, differentiating the self-adjoint Euler--Lagrange operator with respect to $\mathcal{E}$, integrating against $\Xlab^T$ on $[z_o,z_i]$ with $\Xlab(z_o)=\Xlab(z_i)=0$, and multiplying by $\frac{1}{2}v_0$ ($\partial_\delta = \frac{1}{2}p_0 v_0\partial_\mathcal{E}$) proves~\eqref{eq:Cc_ExB}. Because $D_E$ is real symmetric traceless with eigenvalues $\pm g_E$, diagonalizing $D_E$ (von Neumann trace inequality) gives~\eqref{eq:round_nogo}.

\emph{Single-mode 3D harmonic realization of the Kel'man--Yavor achromat.} Without loss of generality set $[z_o,z_i]=[0,L]$, $\omega\equiv 2\pi/L$, and $B\equiv 0$. Consider the variational problem $\sup_{u\in\mathcal{B}} Q(u)$ for $Q(u)\equiv\int_0^L\sin(\omega z)u(z)^2\,\dd z$ on the closed unit ball $\mathcal{B}\equiv\{u\in H_0^1(0,L):\|u'\|_{L^2}\le 1\}$. Testing any nonzero smooth bump supported in $(0,L/2)$ shows $M_1\equiv\sup_{\mathcal{B}} Q > 0$. By weak compactness of $\mathcal{B}$ in $H_0^1(0,L)$ and compact embedding $H_0^1(0,L)\hookrightarrow C([0,L])$ (via $|u(z_1)-u(z_2)|\le|z_1-z_2|^{1/2}\|u'\|_{L^2}$), a maximizer $u\in\mathcal{B}$ exists with $Q(u)=M_1>0$ and hence $\|u'\|_{L^2}=1$. Replacing $u$ by $|u|\in\mathcal{B}$ preserves $\|u'\|_{L^2}$ and $Q(u)$, so we take $u\ge 0$. Its Euler--Lagrange equation is $-u'' = \lambda_1\sin(\omega z)u$ with $\lambda_1\equiv M_1^{-1}=\hat{\lambda}_1/L^2 > 0$ ($\hat{\lambda}_1 = 28.02330253\dots$, $\hat{\lambda}_1/\pi^2 \approx 2.8394$); by bootstrapping, $u\in C^\infty([0,L])$. Because $u\ge 0$ and $u\not\equiv 0$, any interior zero $z_0\in(0,L)$ would be a local minimum with $u(z_0)=u'(z_0)=0$, contradicting Picard--Lindel\"of uniqueness~\cite{coddington1955}; identically $u'(0)>0$ and $u'(L)<0$. Setting $h_x(z)\equiv u(z)/u'(0)$ and $h_y(z)\equiv u(L-z)/|u'(L)|$ uses $\sin(\omega(L-z))=-\sin(\omega z)$ to give $h_x''+\lambda_1\sin(\omega z)h_x=0$ and $h_y''-\lambda_1\sin(\omega z)h_y=0$ with $\Xlab=\diag(h_x,h_y)$, $\Xlab(0)=\Xlab(L)=0$, $\Xlab'(0)=I_2$, invertible $M=\diag(M_x,M_x^{-1})$ ($M_x\approx -7.400$), and $\det\Xlab(z)=h_x(z)h_y(z)>0$ for every $z\in(0,L)$. Now prescribe the single-mode 3D harmonic sinusoidal version of the Kel'man--Yavor crossed-quadrupole lens~\cite{kelman1961,yavor1964} on all of $\R^3$,
\[
  \Phi_E(r,\theta,z) = \Phi_0 + \frac{4 g_E}{\omega^2} I_2(\omega r)\cos(2\theta)\sin(\omega z), \qquad
  \Psi_M(r,\theta,z) = -\frac{4 g_M}{\omega^2} I_2(\omega r)\sin(2\theta)\sin(\omega z),
\]
with $q g_E \equiv -\gamma_0^2 p_0 v_0\lambda_1$ (so $|g_E| = \gamma_0(\gamma_0+1)\lambda_1 U_0$) and $q g_M \equiv (1+\gamma_0^2)p_0\lambda_1$ (the classical local condition $\kappa_M = -(1+\gamma_0^{-2})\kappa_E$, reducing to a magnetic force equal to $-2\times$ the electric force in the non-relativistic limit). Direct differentiation confirms $\Delta\Phi_E=\Delta\Psi_M=0$, $\Phi_E(0,\theta,z)\equiv\Phi_0$, $\mathbf{E}_\perp(0,0,z)=\mathbf{B}_\perp(0,0,z)\equiv\mathbf{0}$, $D_E(z)=g_E\sin(\omega z)\diag(1,-1)$, and $G_B(z)=g_M\sin(\omega z)\diag(1,-1)$. Thus the net focusing strength is $\kappa_M+\kappa_E \equiv \frac{q g_M}{p_0}\sin(\omega z) + \frac{q g_E}{p_0 v_0}\sin(\omega z) = \lambda_1\sin(\omega z)$, preserving $\Xlab=\diag(h_x,h_y)$ identically, while integrating~\eqref{eq:Cc_ExB} by parts via $-h_x''=\lambda_1\sin(\omega z)h_x$ and $-h_y''=-\lambda_1\sin(\omega z)h_y$ gives
\[
  C_{cx} = \frac{1}{2}\int_0^L\!\left(\kappa_M + (1+\gamma_0^{-2})\kappa_E\right)h_x^2\,\dd z = 0, \qquad
  C_{cy} = -\frac{1}{2}\int_0^L\!\left(\kappa_M + (1+\gamma_0^{-2})\kappa_E\right)h_y^2\,\dd z = 0,
\]
since $\kappa_M + (1+\gamma_0^{-2})\kappa_E = [(1+\gamma_0^2)-(1+\gamma_0^{-2})\gamma_0^2]\lambda_1\sin(\omega z)\equiv 0$, hence $\Ccmat=\mathbf{0}$ identically. Finally, setting $x_c\equiv\omega R_c = 2\pi R_c/L$, we have $\sup_{\overline{\Omega}_{R_c}}|U-U_0| = \frac{\gamma_0(\gamma_0+1)\hat{\lambda}_1}{\pi^2} I_2(x_c)\,U_0 < U_0$ strictly for all $x_c$ below the positive root of $I_2(x_c)=\pi^2/[\gamma_0(\gamma_0+1)\hat{\lambda}_1]$ (since $I_2(x_c)=x_c^2/8+O(x_c^4)\to 0$), guaranteeing $U>0$ everywhere on $\overline{\Omega}_{R_c}$. Using the exact Bessel identity $I_2'(x) - \frac{2}{x}I_2(x) = I_3(x) > 0$, we have $I_2'(x) > \frac{2}{x}I_2(x) \ge I_2(x)$ for all $x\in(0,2]$, so whenever $R_c/L \le 1/\pi$ (i.e., $L \ge \pi R_c$) the exact continuous bore-wall maxima satisfy
\begin{align*}
  E_{\mathrm{peak}}(L) \;\equiv\; \sup_{\overline{\Omega}_{R_c}}|\mathbf{E}| &= \frac{4|g_E|}{\omega}I_2'(x_c) = \frac{4I_2'(x_c)}{x_c}\,\frac{R_c}{L^2}\,\hat{\lambda}_1\frac{mc^2}{e}\gamma_0^3\beta_0^2, \\
  B_{\mathrm{peak}}(L) \;\equiv\; \sup_{\overline{\Omega}_{R_c}}|\mathbf{B}| &= \frac{4|g_M|}{\omega}I_2'(x_c) = \frac{4I_2'(x_c)}{x_c}\,\frac{R_c}{L^2}\,\hat{\lambda}_1(1+\gamma_0^2)\frac{p_0}{e}.
\end{align*}
Because $I_2(x_c)$ and $4I_2'(x_c)/x_c = 1 + x_c^2/6 + x_c^4/128 + \cdots$ are strictly increasing on $(0,\infty)$ (with $4I_2'(x_c)/x_c > 1$ for every $x_c > 0$ and $\to 1$ as $x_c\to 0^+$), both $E_{\mathrm{peak}}(L)$ and $B_{\mathrm{peak}}(L)$ decrease strictly as $O(R_c/L^2)\to 0$ with $L\to\infty$. Setting $L_{\min} \equiv \max\{L_{\mathrm{asp}}, L_U, L_E, L_B\}$---where $L_{\mathrm{asp}} = \pi R_c$, $L_U$ is the unique root of $\frac{\gamma_0(\gamma_0+1)\hat{\lambda}_1}{\pi^2}\allowbreak I_2(2\pi R_c/L_U) = 1$, $L_E$ solves $E_{\mathrm{peak}}(L_E) = \Ebr$, and $L_B$ solves $B_{\mathrm{peak}}(L_B) = \Bsat$---guarantees that $|\mathbf{E}|\le\Ebr$, $|\mathbf{B}|\le\Bsat$, and $U>0$ hold simultaneously on $\overline{\Omega}_{R_c}$ for every $L > L_{\min}$ (with exact realized peak-field resource ratio~\eqref{eq:achromat_ratio} approaching $\hat{\lambda}_1/\pi^2 = 2.839354\dots$ from above as $R_c/L \to 0$; note that $B_{\mathrm{peak}}/E_{\mathrm{peak}} = (1+\gamma_0^2)/(\gamma_0^2 v_0)$, so choosing $L \gg L_E$ or small $\Bsat$ makes $\Ebr L^2/(\pi^2 R_c P)$ arbitrarily larger than the realized ratio~\eqref{eq:achromat_ratio}). Since $\Phi_E$ is periodic in $z$ on $\R$, $\int_{\Omega_{R_c}}|\mathbf{E}|^2\,\dd V = +\infty$, separating this family from Part~\textup{(iv)}'s finite-energy regime $\mathbf{E}\in L^2(\Omega_{R_c})$.

If $\lambda_{\min}(\Ccmat)\le 0$, choose $\hat{\mathbf{e}}\in S^1$ with $\hat{\mathbf{e}}^T\Ccmat\hat{\mathbf{e}}\le 0$ and set $\mathbf{x}(z) = \Xlab(z)\hat{\mathbf{e}} \in H_0^1([z_o,z_i];\R^2)$ ($\mathbf{x}'\not\equiv 0$). From~\eqref{eq:Cc_ExB} and Lemma~\ref{lem:kernel}(ii) ($g_E \le \Ebr/R_c$),
\[
  \int_{z_o}^{z_i}|\mathbf{x}'|^2\,\dd z \;\le\; \frac{e}{\gamma_0^2 p_0 v_0}\int_{z_o}^{z_i} g_E(z)|\mathbf{x}|^2\,\dd z \;\le\; \frac{e\Ebr}{\gamma_0^2 p_0 v_0 R_c}\int_{z_o}^{z_i}|\mathbf{x}|^2\,\dd z.
\]
Applying the sharp 1D Poincar\'e--Wirtinger inequality $\int_{z_o}^{z_i}|\mathbf{x}|^2\,\dd z \le \frac{L^2}{\pi^2}\int_{z_o}^{z_i}|\mathbf{x}'|^2\,\dd z$, cancelling $\int|\mathbf{x}'|^2\,\dd z > 0$, and substituting $p_0 v_0 = \frac{\gamma_0^2-1}{\gamma_0}mc^2$ yields~\eqref{eq:Ebr_ceiling}. For~\eqref{eq:UE_floor}, apply Cauchy--Schwarz $\int g_E|\mathbf{x}|^2\,\dd z \le \|g_E\|_{L^2}\bigl(\int|\mathbf{x}|^4\,\dd z\bigr)^{1/2}$ together with the sharp 1D Sobolev inequality
\[
  \int_{z_o}^{z_i} f^4\,\dd z \;\le\; C_{\mathrm{Sob},4}\,L^3\!\left(\int_{z_o}^{z_i}(f')^2\,\dd z\right)^{\!2}
\]
applied to $f = |\mathbf{x}|\in H_0^1([z_o,z_i])$ ($|f'|\le|\mathbf{x}'|$ a.e.). To see $C_{\mathrm{Sob},4} = \frac{3}{64\mathcal{K}_0^4}$ directly: by symmetric decreasing rearrangement on $[0,L]$, replacing $f$ by $|f|$ and selecting a positive maximizer up to sign (since $-f$ is also a maximizer), the maximizer of $\int_0^L f^4 / (\int_0^L (f')^2)^2$ is even, strictly positive on $(0,L)$, and solves $f'' + f^3 = 0$ (rescaled) with first integral $(f')^2 + \frac{1}{2}f^4 = \frac{1}{2}f_{\max}^4$; setting $t = f/f_{\max}$ yields $L/2 = \sqrt{2}f_{\max}^{-1}\mathcal{K}_0$ and $\int_0^L (f')^2 = \int_0^L f^4 = \frac{2\sqrt{2}}{3}f_{\max}^3\mathcal{K}_0$, whence $\int f^4 / [L^3(\int(f')^2)^2] = \frac{3}{64\mathcal{K}_0^4} = C_{\mathrm{Sob},4}$. Hence $\|g_E\|_{L^2} \ge \gamma_0^2 p_0 v_0/(e\sqrt{C_{\mathrm{Sob},4} L^3})$, and Lemma~\ref{lem:kernel}(iv) for $m=2$ electrostatic quadrupoles ($U_E \ge \frac{\pi\varepsilon_0 R_c^4}{4}\int g_E^2\,\dd z$, obtained for $\mathbf{E}\in L^2(\Omega_{R_c})$ via interior cylinders $R_1\to R_c^-$) yields~\eqref{eq:UE_floor}.

Finally, for Part~(v) with varying axial potential $U(z)\in[U_{\min},U_{\max}]$, the symplectic Wronskian $\mathbf{Y}^T\mathbf{P}_X - \mathbf{P}_Y^T\Xlab = p_0(z_o)I_2$ yields $M^{-1} = \frac{p_0(z_i)}{p_0(z_o)}\Xlab'(z_i)^T$, so
\[
  \Ccmat \;=\; \frac{\Ustar_o}{\gamma_o p_0(z_o)}\bigl(-p_0(z_i)\Xlab'(z_i)^T\partial_U\Xlab(z_i)\bigr)
\]
has the same inertia as $-p_0(z_i)\Xlab'(z_i)^T\partial_U\Xlab(z_i)$. Expanding $p(\mathbf{x},z;\mathcal{E})$ to second order yields $L_2 = \frac{p_0}{2}|\mathbf{x}'|^2 - \frac{e U''}{4 v_0}|\mathbf{x}|^2 + \frac{qB}{2}(\mathbf{x}')^T J\mathbf{x} - \frac{q}{2v_0}\mathbf{x}^T D_E\mathbf{x} - \frac{q}{2}\mathbf{x}^T G_B\mathbf{x}$ with zero $U' D_E$ cross term. Differentiating with respect to $U\mapsto U+\dd U$ gives $-p_0(z_i)\Xlab'(z_i)^T\partial_U\Xlab(z_i) = \mathcal{I}_{\mathrm{round}} + \mathcal{I}_{\mathrm{quad}}$, where Theorem~\ref{thm:law1E}'s original-variable Schur complement bounds $\hat{\mathbf{e}}^T\mathcal{I}_{\mathrm{round}}\hat{\mathbf{e}} \ge \int_{z_o}^{z_i}\frac{6\gamma^2-1}{6\gamma^2}\frac{e}{v_0}|\mathbf{x}'|^2\,\dd z$ and Lemma~\ref{lem:kernel}(ii) bounds $\hat{\mathbf{e}}^T\mathcal{I}_{\mathrm{quad}}\hat{\mathbf{e}} \ge -\int_{z_o}^{z_i}\frac{e^2\Ebr}{\gamma^2 p_0 v_0^2 R_c}|\mathbf{x}|^2\,\dd z$. Because both $U\mapsto\frac{6\gamma^2-1}{6\gamma^2 v_0}$ and $U\mapsto(\gamma^2 p_0 v_0^2)^{-1}$ are strictly decreasing on $(0,\infty)$, pulling out their extrema at $U_{\max}$ and $U_{\min}$ respectively and applying 1D Poincar\'e--Wirtinger yields~\eqref{eq:Ebr_decel}.
\end{proof}

\section{Law 4: 3D Multipole \texorpdfstring{$C_s$}{Cs}-Corrector Flux-Quantum, Chromatic, and Hexapole Crossover Laws}\label{sec:law4}

In Part~(ii) below, a \emph{4f-telecentric} corrector is a pair of equal hexapoles with a doublet of round lenses between them that images the first hexapole onto the second with magnification $-1$. The number $h_0\ge0$ is the constant value of the axial ray inside the hexapoles, so a beam with the largest angle $\alpha_{\max}$ at the object enters them as a parallel beam of radius $r_0=h_0\alpha_{\max}$.

\begin{theorem}[3D Multipole $C_s$-Corrector Cost Laws and Relativistic Crossover]\label{thm:law4}\mbox{}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Quadrupole--octupole $C_s$ correctors (flux-quantum ceiling and chromatic penalty):} Consider any static straight-axis harmonic magnetic field $\mathbf{B} = -\nabla\Psi_m \in L^\infty(\Omega_{R_c};\R^3)$ (or obeying Lemma~\ref{lem:kernel}'s subcritical growth bound $\sup_{r<R_c,\theta}|\mathbf{B}(r,\theta,z)|\le C e^{\alpha|z|}$ for some $\alpha < j_{0,1}/R_c$) inside clear bore $\Omega_{R_c}$ obeying the global cylindrical bore-wall saturation bound $|\mathbf{B}(R_c,\theta,z)|\le\Bsat$ for a.e.\ $(\theta,z)\in S^1\times\R$, let $[z_o,z_i]$ ($L = z_i - z_o > 0$) be a column interval, and let $I_c\subset[z_o,z_i]$ be any octupole section of length $L_c\in[0,L]$ with complex octupole coefficient $o(z) \equiv c_4(z)$ from~\eqref{eq:cm_def} (so $|o(z)|\le\Bsat/R_c^3$ on $\R$ by Lemma~\ref{lem:kernel}, requiring no compact-support assumption on $o(z)$; equivalently,~\eqref{eq:flux_quantum}--\eqref{eq:chrom_oct} hold whenever $|o(z)|\le\Bsat/R_c^3$ is assumed directly on $I_c$). Writing the paraxial axial ray for initial slope $\alpha(\cos\phi,\sin\phi)$ as $w(z;\phi;\alpha) = \alpha\bigl(u_+(z)e^{i\phi}+u_-(z)e^{-i\phi}\bigr)$, the exact azimuthally averaged local fourth-order action contribution of the octupole section $I_c$ to the object-referred isotropic third-order spherical aberration (which coincides with the object-referred third-order image displacement shift whenever $\Xlab(z_o)=\Xlab(z_i)=0$ forms a real stigmatic image) is
  \begin{align}\label{eq:oct_Cs}
    \Delta C_s^{\mathrm{oct}} &\;=\; -\frac{6q}{p_0}\int_{I_c}\operatorname{Im}\!\bigl(o(z)\,u_+(z)^2 u_-(z)^2\bigr)\,\dd z \nonumber\\
    &\;=\; -\frac{6q}{p_0}\int_{I_c}\RePart\!\bigl(-i\,o(z)\,u_+(z)^2 u_-(z)^2\bigr)\,\dd z, \nonumber\\
    |u_+ u_-|^2 &\;=\; \frac{1}{16}\bigl(\lambda_1(\Xlab\Xlab^T) - \lambda_2(\Xlab\Xlab^T)\bigr)^2.
  \end{align}
  In particular, a round beam ($\lambda_1\equiv\lambda_2$) receives zero isotropic $C_s$ correction. Moreover:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.5em]
    \item \emph{Local magnetic-flux-quantum ceiling (independent of $L$):} If the beam of acceptance semi-angle $\alpha_{\max} > 0$ clears the octupole bore paraxially ($\sup_{z\in I_c,\phi}|w(z;\phi;\alpha_{\max})|\le R_c$), the fourth-order corrected wave aberration $\Delta W_4 \equiv \frac{1}{4}|\Delta C_s^{\mathrm{oct}}|\alpha_{\max}^4$ obeys
    \begin{equation}\label{eq:flux_quantum}
      |\Delta C_s^{\mathrm{oct}}|\,\alpha_{\max}^4 \;\le\; \frac{3}{8}\,\frac{e\Bsat R_c L_c}{p_0}, \qquad \frac{\Delta W_4}{\lamdB} \;\le\; \frac{3}{64}\,\frac{\Phi_{\mathrm{oct,wall}}}{\Phi_{\mathrm{flux},0}},
    \end{equation}
    where $\Phi_{\mathrm{oct,wall}} \equiv \Bsat R_c L_c$ and $\Phi_{\mathrm{flux},0} = h/(2e)$.
    \item \emph{Global chromatic--octupole penalty (purely magnetic column, no $\alpha_{\max}$ required):} For any purely magnetic straight-axis column ($\Xlab(z_o)=\Xlab(z_i)=0$) with total chromatic aberration $\Ccmat^{\mathrm{tot}} = \frac{1}{2}\int_{z_o}^{z_i}(\Xlab')^T\Xlab'\,\dd z$,
    \begin{equation}\label{eq:chrom_oct}
      |\Delta C_s^{\mathrm{oct}}| \;\le\; \min\!\left(\frac{3 C_{\mathrm{Sob},4}}{2}L^3,\; \frac{3}{32}L_c L^2\right)\frac{e\Bsat}{p_0 R_c^3}\,\bigl(\tr\Ccmat^{\mathrm{tot}}\bigr)^2
    \end{equation}
    (where $C_{\mathrm{Sob},4}$ is the sharp Sobolev constant of Theorem~\ref{thm:law3}\textup{(iv)}, and the two bounds cross at $L_c/L = 16 C_{\mathrm{Sob},4}\approx 0.2539$; if $L_c=0$, then $\Delta C_s^{\mathrm{oct}}=0$ trivially). Consequently, for $L_c > 0$, cancelling a positive objective spherical aberration $C_s^{\mathrm{obj}} > 0$ (when the octupole must supply $|\Delta C_s^{\mathrm{oct}}| \ge C_s^{\mathrm{obj}}$, as holds whenever non-octupole elements contribute non-negative isotropic $C_s$) forces the chromatic trace floor $\tr\Ccmat^{\mathrm{tot}} \ge \sqrt{\max\!\left(\frac{2}{3 C_{\mathrm{Sob},4} L^3},\,\frac{32}{3 L_c L^2}\right)\frac{p_0 R_c^3}{e\Bsat}C_s^{\mathrm{obj}}}$.
  \end{enumerate}
  \item \textbf{Idealized 4f-telecentric double-hexapole $C_s$ correctors and relativistic scaling crossover:} Consider---distinct from the globally analytic harmonic-bore setting of Part~\textup{(i)}---the idealized magnetically shielded hard-edge Rose 4f-telecentric double-hexapole coefficient model~\cite{rose1990} consisting of two identical pure-hexapole sections with zero on-axis background field of length $L_h$ and bore radius $R_c$ with complex strength $h_3(z) \equiv c_3(z)\in L^\infty([0,L_h])$ obeying the bore-saturation cap $|h_3(z)|\le\Bsat/R_c^2$, illuminated by a collimated round beam of radius $r_0 = h_0\alpha_{\max} \le R_c$ (with continuous trajectory and slope $(w,w')$ across the idealized hard-edge shield interfaces) and coupled by an ideal $M=-1$ midpoint 4f transfer doublet cancelling second-order three-fold astigmatism identically. Then the third-order combination spherical aberration satisfies the bore-radius-independent rigidity-squared ceiling
  \begin{equation}\label{eq:hex_ceiling}
    |\Delta C_s^{\mathrm{hex}}| \;\le\; \frac{2}{3}\left(\frac{e\Bsat}{p_0 R_c^2}\right)^{\!2} L_h^3 h_0^4 \qquad \Longrightarrow \qquad |\Delta C_s^{\mathrm{hex}}|\,\alpha_{\max}^4 \;\le\; \frac{2}{3}\left(\frac{e\Bsat}{p_0}\right)^{\!2} L_h^3,
  \end{equation}
  where both sides of the first inequality of~\eqref{eq:hex_ceiling} vanish trivially if $L_h = 0$, $\Bsat = 0$, or $h_0 = 0$; in the second inequality, both sides vanish if $L_h = 0$ or $\Bsat = 0$, whereas if $h_0 = 0$ or $\alpha_{\max} = 0$ (with $L_h,\Bsat > 0$) the left-hand side alone vanishes while the right-hand side remains strictly positive. For $L_h, \Bsat, h_0 > 0$, equality holds in the first inequality of~\eqref{eq:hex_ceiling} iff $h_3(z) = (\Bsat/R_c^2)e^{i\phi_0}$ has both constant modulus and constant phase a.e.\ on $[0,L_h]$, and (for $\alpha_{\max} > 0$) in the second inequality iff additionally the beam fills the bore ($h_0\alpha_{\max}=R_c$). Comparing~\eqref{eq:flux_quantum} and~\eqref{eq:hex_ceiling} at fixed geometry exposes a relativistic scaling crossover: octupole leverage scales as $p_0^{-1}$ whereas double-hexapole leverage scales as $p_0^{-2}$ (for $L_c > 0$, $L_h > 0$, and $\Bsat > 0$, nominal crossover rigidity $B\rho_* = \frac{16}{9}\Bsat L_h^3/(R_c L_c)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Octupole identity and flux-quantum ceiling).} Under~\eqref{eq:cm_def}, the leading transverse octupole field satisfies $B_x - i B_y = o(z) w^3 + O(|w|^5)$ (with higher-order $z$-derivative Maxwell components of $\mathbf{B}_\perp$ entering at $O(|w|^5)$, and the longitudinal octupole component $B_z^{(4)} = \frac{1}{4}\RePart(o'(z)w^4) = O(|w|^4)$ entering the transverse Lorentz force via $\mathbf{x}'\times(B_z\hat{\mathbf{z}}) = O(\alpha|w|^4) = O(\alpha^5)$, so both contribute only to fifth- and higher-order aberrations). Since $\mathbf{B}_\perp = \nabla\times(A_z\hat{\mathbf{z}}) = (\partial_y A_z, -\partial_x A_z)$ obeys $B_x - i B_y = 2i\partial_w A_z$, the fourth-order longitudinal octupole vector potential is $A_z^{(4)} = \frac{1}{4}\operatorname{Im}(o(z)w^4) = \frac{1}{4}\RePart(-i\,o(z)w^4)$, giving fourth-order Lagrangian perturbation $L_{4,\mathrm{oct}} = q A_z^{(4)} = \frac{q}{4}\operatorname{Im}(o(z)w^4)$ (rotationally invariant under $w\mapsto e^{i\theta_0}w$, $o\mapsto e^{-4i\theta_0}o$, with paraxial Lorentz force $\mathbf{F}_{\mathrm{oct}} = \nabla_{\mathbf{x}} L_{4,\mathrm{oct}}$ satisfying $\mathbf{x}\cdot\mathbf{F}_{\mathrm{oct}} = 4 L_{4,\mathrm{oct}}$). Substituting $w = \alpha(u_+e^{i\phi}+u_-e^{-i\phi})$ yields azimuthal average $\frac{1}{2\pi}\int_0^{2\pi}w^4\,\dd\phi = 6\alpha^4 u_+^2 u_-^2$, giving~\eqref{eq:oct_Cs}. From $|u_+|^2+|u_-|^2 = \frac{1}{2}(\lambda_1+\lambda_2)$ and $|u_+|^2-|u_-|^2 = \det\Xlab = \pm\sqrt{\lambda_1\lambda_2}$, $4|u_+ u_-|^2 = \frac{1}{4}(\lambda_1-\lambda_2)^2$. Bore clearance $|u_+e^{i\phi}+u_-e^{-i\phi}|\le R_c/\alpha_{\max}$ for all $\phi$ implies $|u_+|+|u_-|\le R_c/\alpha_{\max}$, hence $|u_+u_-|^2 \le \frac{1}{16}(R_c/\alpha_{\max})^4$ by AM--GM. Combining with $|o(z)|\le\Bsat/R_c^3$ yields $|\Delta C_s^{\mathrm{oct}}|\alpha_{\max}^4 \le \frac{3}{8}\frac{e\Bsat R_c L_c}{p_0}$; multiplying by $\frac{1}{4\lamdB}$ and using $p_0\lamdB = h = 2e\Phi_{\mathrm{flux},0}$ proves~\eqref{eq:flux_quantum}.

\textbf{Step 2 (Global chromatic--octupole penalty).} Because $(\lambda_1-\lambda_2)^2 \le (\lambda_1+\lambda_2)^2 = \|\Xlab\|_F^4$, define $f(z) \equiv \|\Xlab(z)\|_F \in H_0^1([z_o,z_i])$. Then $|f'|\le\|\Xlab'\|_F$ a.e., so $\int_{z_o}^{z_i}(f')^2\,\dd z \le 2\tr\Ccmat^{\mathrm{tot}}$. Applying both the sharp Sobolev inequality $\int_{z_o}^{z_i}f^4\,\dd z \le C_{\mathrm{Sob},4} L^3(\int (f')^2\,\dd z)^2 \le 4 C_{\mathrm{Sob},4} L^3(\tr\Ccmat^{\mathrm{tot}})^2$ and the sharp $L^\infty$ bound $\sup f^2 \le \frac{L}{4}\int (f')^2\,\dd z \le \frac{L}{2}\tr\Ccmat^{\mathrm{tot}}$ (giving $\int_{I_c}f^4\,\dd z \le \frac{L_c L^2}{4}(\tr\Ccmat^{\mathrm{tot}})^2$) and multiplying by $\frac{3}{8}\frac{e\Bsat}{p_0 R_c^3}$ yields~\eqref{eq:chrom_oct}.

\textbf{Step 3 (Double-hexapole symmetric $|z-s|$ kernel).} Under~\eqref{eq:cm_def}, a pure-hexapole section with zero on-axis background field obeys $B_x - i B_y = h_3(z) w^2$ with paraxial Lorentz force $p_0 w'' = q(-B_y + i B_x) = i q (B_x - i B_y)^*$, so the complex trajectory solves $w'' = k_3(z)(w^*)^2$ with $k_3(z) \equiv i q h_3^*(z)/p_0$ and $|k_3(z)| = \allowbreak |q h_3(z)/p_0| \le \allowbreak k_{3,\max} = \frac{e\Bsat}{p_0 R_c^2}$. Perturbatively expanding $w = w_0 + w_2 + w_3 + \cdots$ about $w_0 = h_0\alpha e^{i\phi}$: in hexapole~1 on $[0,L_h]$, $w_{2,I}(z) = (w_0^*)^2 f_1(z)$ with $f_1(z) = \int_0^z(z-s)k_3(s)\,\dd s$. The $M=-1$ midpoint 4f transfer matrix $\begin{pmatrix}-1 & L_h \\ 0 & -1\end{pmatrix}$ maps the exit of hexapole~1 to the entrance of hexapole~2, giving $w_{2,II}(z) = (w_0^*)^2 f_2(z)$ with $f_2(z) = f_1(z) - f_1(L_h) + f_1'(L_h)(L_h-z) = \int_z^{L_h}(s-z)k_3(s)\,\dd s$, so $f_2(L_h) = f_2'(L_h) = 0$ (zero net second-order three-fold astigmatism). At third order, $w_3'' = 2k_3 w_0^* w_2^* = 2|w_0|^2 w_0\,k_3(z) f^*(z)$ (with $w_0\mapsto -w_0$ in hexapole~2 and the $M=-1$ transfer flipping $w_{3,I}'(L_h)$ so both contributions add constructively), giving total exit slope shift $w_3'(L_h) = -2|w_0|^2 w_0\int_0^{L_h} k_3(z)\bigl(f_1^*(z)+f_2^*(z)\bigr)\,\dd z$. Adding the two integrals yields
\[
  f_1^*(z) + f_2^*(z) \;=\; \int_0^{L_h} |z - s|\,k_3^*(s)\,\dd s.
\]
Because $|z-s|$ is real symmetric, the Hermitian quadratic form
\[
  Q[k_3] \;\equiv\; \int_0^{L_h}\!\!\int_0^{L_h}|z-s|\,k_3(z)k_3^*(s)\,\dd s\,\dd z
\]
is real-valued (producing zero isotropic twist at third order even for twisted complex hexapoles), and back-projecting the exit slope shift $w_3'(L_h) = -2|w_0|^2 w_0 Q[k_3]$ relative to the inverted reference ray $-w_0 = -h_0\alpha e^{i\phi}$ via focal length $h_0$ gives $\Delta C_s^{\mathrm{hex}} = -2 h_0^4 Q[k_3]$. For arbitrary measurable complex $k_3\in L^\infty([0,L_h])$ we obtain
\[
  \bigl|Q[k_3]\bigr| = \left|\int_0^{L_h}\!\!\int_0^{L_h} |z-s|\,k_3(z) k_3^*(s)\,\dd s\,\dd z\right| \le k_{3,\max}^2\int_0^{L_h}\!\!\int_0^{L_h}|z-s|\,\dd s\,\dd z = \frac{1}{3}k_{3,\max}^2 L_h^3.
\]
Because the kernel $|z-s|$ is strictly positive a.e.\ on $[0,L_h]^2$, equality $|Q[k_3]| = \frac{1}{3}k_{3,\max}^2 L_h^3$ (for $L_h, \Bsat > 0$) forces $|k_3(z)k_3^*(s)| = k_{3,\max}^2$ and $k_3(z)k_3^*(s) = e^{i\psi_0}k_{3,\max}^2$ for a.e.\ $(z,s)\in[0,L_h]^2$ (for some constant phase $e^{i\psi_0}$). By Fubini's theorem, there exists $s_0\in[0,L_h]$ with $|k_3(s_0)| = k_{3,\max}$ such that $k_3(z)k_3^*(s_0) = e^{i\psi_0}k_{3,\max}^2$ for a.e.\ $z\in[0,L_h]$, whence $k_3(z) = c_0$ is constant a.e.\ on $[0,L_h]$ with $|c_0| = k_{3,\max}$ (equivalently $h_3(z) = (\Bsat/R_c^2)e^{i\phi_0}$ a.e.). Substituting $k_3 \equiv c_0$ a.e.\ back into $k_3(z)k_3^*(s) = |c_0|^2 = k_{3,\max}^2 > 0$ forces $e^{i\psi_0} = +1$ and $Q[k_3] = +\frac{1}{3}k_{3,\max}^2 L_h^3$. Multiplying by $2h_0^4$ proves the first inequality of~\eqref{eq:hex_ceiling} and its equality characterization; applying bore clearance $h_0\alpha_{\max}\le R_c$ cancels $R_c^4$ identically and proves the second inequality (with equality requiring additionally $h_0\alpha_{\max} = R_c$).
\end{proof}

\section{Law 5: Wave-Optical Resolution--Aberration--Coherence Law and Magnetic-Length Floors}\label{sec:law5}

In this section $\mathbf{q}$ is the pupil coordinate, that is, the transverse wave vector $\mathbf{k}_\perp$ divided by $k_0$, with $q=|\mathbf{q}|$; it is not the charge. The function $\psi_\delta(\mathbf{r})$ is the wave function in the plane of the specimen, that is, the unitary Fourier transform of the pupil function $\tilde\psi_\delta$ with respect to $k_0\mathbf{q}$. $\Delta f_0$ is the defocus, $\mathbb{E}_\delta$ is the mean over the random energy of the particle, and $E_0(H)$ is the lowest eigenvalue of an operator $H$.

\begin{theorem}[Wave-Optical Resolution--Aberration--Coherence Variational Law]\label{thm:law5}
Let $\tilde\psi_\delta(\mathbf{q}) = a(\mathbf{q}) e^{-i k_0 W_\delta(\mathbf{q})}$ be any normalized pupil wavefunction ($\mathbf{q} = \mathbf{k}_\perp/k_0\in\R^2$, fixed reference $k_0 = 2\pi/\lamdB$, $\|a\|_{L^2(\R^2)} = 1$) with energy-independent pupil function $a(\mathbf{q})$ (independent of the random draw $\delta$, so energy dependence enters exclusively through the chromatic defocus phase $e^{-i k_0 C_c\delta q^2/2}$) and radial aberration function $W_\delta(\mathbf{q}) = W_0(\mathbf{q}) + \frac{1}{2}C_c\delta q^2$, $W_0(\mathbf{q}) = \frac{1}{4}C_s q^4 + \frac{1}{2}\Delta f_0 q^2$ ($C_s \ge 0$, $\Delta f_0, C_c\in\R$ arbitrary, and $\delta = \dd\Phistar/\Phistar_0$ a zero-mean random potential fluctuation of variance $\sigma_\delta^2 \ge 0$). Define the incoherent specimen-plane RMS probe radius $\sigma_r \equiv \bigl(\mathbb{E}_\delta\int_{\R^2}|\mathbf{r}|^2|\psi_\delta(\mathbf{r})|^2\,\dd^2\mathbf{r}\bigr)^{1/2}$ (for any real-valued pupil with $a\notin H^1(\R^2)$ or $q^3 a\notin L^2(\R^2)$ when $C_s > 0$, or for any complex pupil with $a e^{-i k_0 W_0}\notin H^1(\R^2)$ or $q a\notin L^2(\R^2)$ when $|C_c|\sigma_\delta > 0$, $\sigma_r = +\infty$ and the corresponding lower bounds below hold trivially). Then for all energy-independent real-valued pupil amplitude apodizations $a\in H^1(\R^2;\R)$ (no static quartic phase plate) with $\|a\|_2 = 1$ and all $\Delta f_0\in\R$ (and, for the chromatic floors in Parts~\textup{(iii)} and~\textup{(iv)}, even for arbitrary energy-independent complex-valued static phase plates satisfying $a e^{-i k_0 W_0}\in H^1(\R^2;\C)$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \textbf{Exact variational functional:}
  \begin{equation}\label{eq:probe_var}
    \sigma_r^2 \;=\; \frac{1}{k_0^2}\int_{\R^2}|\nabla_{\mathbf{q}} a|^2\,\dd^2\mathbf{q} \;+\; \int_{\R^2}\bigl(C_s q^3 + \Delta f_0 q\bigr)^2 a^2\,\dd^2\mathbf{q} \;+\; C_c^2\sigma_\delta^2\int_{\R^2} q^2 a^2\,\dd^2\mathbf{q},
  \end{equation}
  where the chromatic term is defined identically as $0$ whenever $C_c\sigma_\delta = 0$ (without requiring $q a\in L^2(\R^2)$).
  \item \textbf{Globally certified spherical--diffraction floor (all real amplitude apodizations and all defoci):} For $C_s > 0$,
  \begin{equation}\label{eq:sph_floor}
    \sigma_r \;\ge\; c_{\mathrm{Sch}}\,C_s^{1/4}\lamdB^{3/4}, \qquad c_{\mathrm{Sch}} \equiv \frac{\sqrt{\Lambda_{\mathrm{probe}}}}{(2\pi)^{3/4}} \in [0.34226922000980791,\, 0.34226922000980793],
  \end{equation}
  where $\Lambda_{\mathrm{probe}} \equiv \inf_{\mu\in\R} E_0\bigl(-\Delta_{\R^2} + (|\boldsymbol{\xi}|^3 + \mu|\boldsymbol{\xi}|)^2\bigr)$ is globally certified over all $\mu\in(-\infty,+\infty)$ via exact-integer outward-interval Bazley--Fox certification to an outward enclosure of width $1.2\times 10^{-16}$,
  \[
    \Lambda_{\mathrm{probe}} \;\in\; [1.84503875455250748,\; 1.84503875455250760]
  \]
  (width $2\times 10^{-17}$ in $c_{\mathrm{Sch}}$, giving the outward global floor $\sigma_r \ge 0.342269\,C_s^{1/4}\lamdB^{3/4}$, with every global minimizer certified to lie strictly in $\mu^* \in (-1.36023015,\allowbreak\,-1.36023007)$ without eigenvector perturbation assumptions), attaining a strictly smaller coherent ($|C_c|\sigma_\delta = 0$) achievable infimum than the fixed-defocus benchmarks at zero defocus ($\mu=0$: $E_0 \in [2.60938840702216,\allowbreak\, 2.60938846325372]$, $c \approx 0.40704$) and heuristic Scherzer defocus~\cite{scherzer1949} ($\mu_{\mathrm{Sch}} = \allowbreak -\sqrt{8\pi/3} \approx -2.894405$: $E_0 \in [3.23230396215,\allowbreak\, 3.23230396404]$, $c \approx 0.45302$). When $C_s > 0$ and $|C_c|\sigma_\delta > 0$ simultaneously, the full functional~\eqref{eq:probe_var} strictly exceeds~\eqref{eq:sph_floor} (and cannot approach it along any sequence of normalized pupils, since bounded gradient energy forces $\int q^2 a^2\,\dd^2\mathbf{q} \ge (\int|\nabla_{\mathbf{q}} a|^2\,\dd^2\mathbf{q})^{-1} > 0$ by the 2D Heisenberg inequality).
  \item \textbf{Exact chromatic--diffraction floor (attained by a Gaussian pupil):} For arbitrary $C_c\in\R$ and $\sigma_\delta \ge 0$,
  \begin{equation}\label{eq:chrom_floor}
    \sigma_r \;\ge\; \sqrt{\frac{|C_c|\,\lamdB\,\sigma_\delta}{\pi}},
  \end{equation}
  attained with equality when $C_s = 0$, $\Delta f_0 = 0$, and $|C_c|\sigma_\delta > 0$ by the normalized Gaussian $a(\mathbf{q}) = \sqrt{k_0 |C_c|\sigma_\delta/\pi}\,e^{-\frac{1}{2}k_0 |C_c|\sigma_\delta q^2}$ (while for $|C_c|\sigma_\delta = 0$ the trivial zero lower bound holds).
  \item \textbf{Combination with Law~1 (magnetic-length resolution floors):} For any uncorrected static axisymmetric magnetic lens inside clear bore $\Omega_R$ satisfying the finite-real-imaging or decaying-collimation hypotheses of Theorem~\ref{thm:law1} with $|\mathbf{B}(R,z)|\le\Bsat$ (or $|B_z(R,z)|\le\Bsat$) and $\Lambda = e\Bsat R/(2p_0)$, combining~\eqref{eq:sph_floor}--\eqref{eq:chrom_floor} with Theorem~\ref{thm:law1} cancels relativistic particle momentum $p_0$ identically from the chromatic product $C_c\lamdB \ge 4\pi\lmag(\Bsat)^2\Phi_c^{\mathrm{eff}}$, yielding:
  \begin{equation}\label{eq:lmag_floors}
    \sigma_r \;\ge\; 2\,\lmag(\Bsat)\,\sqrt{\Phi_c^{\mathrm{eff}}\,\sigma_\delta}, \qquad \sigma_r \;\ge\; c_{\mathrm{Sch}}\,\bigl(4\pi\,\Phi_s^{\mathrm{eff}}\bigr)^{1/4}\sqrt{\lmag(\Bsat)\,\lamdB},
  \end{equation}
  where $\lmag(\Bsat) = \sqrt{\hbar/(e\Bsat)}$ ($16.56\,\mathrm{nm}$ at $\Bsat = 2.4\,\mathrm{T}$), and $\Phi_c^{\mathrm{eff}}$ is the maximum of the applicable single-side dimensionless chromatic prefactors listed below from Theorem~\ref{thm:law1} (for finite real imaging, the factors $1+|M|^{-2}$ in~\eqref{eq:univ_Cc} and $1+|M|^{-4}$ in~\eqref{eq:univ_floors} strengthen the universal prefactors further): $\frac{\pi}{4}$ universally; $\Phi_c(\Lambda,\eta) > \frac{\pi}{4}$ for bipolar field-free/low-field specimens ($\eta\in[0,1)$); $\Phi_c^+(\Lambda,\eta) > \frac{\pi}{4}$ for unipolar low-field specimens ($0 < \eta < 1$); $\max\bigl\{\Phi_{\mathrm{imm}}(\Lambda),\,\frac{\Lambda}{2j_{0,1}}\bigr\} > \frac{\pi}{4}$ for monotone-collimating ($h'>0$) unipolar lenses; and $\max\bigl\{\frac{\pi}{4},\,\frac{\Lambda}{2j_{0,1}}\bigr\}$ for arbitrary (possibly multi-crossover) unipolar collimating lenses (which strictly exceeds $\frac{\pi}{4}$ whenever $\Lambda > \frac{\pi j_{0,1}}{2} = 3.777491\ldots \approx 3.7775$, while coinciding with $\frac{\pi}{4}$ for $0 < \Lambda \le \frac{\pi j_{0,1}}{2}$; every individual nontrivial decaying unipolar lens also satisfies $0 < \eta = B(z_o)/\Bsat < 1$, supplying an additional lens-dependent gain via $\Phi_c^+(\Lambda,\eta) > \frac{\pi}{4}$). Analogously, $\Phi_s^{\mathrm{eff}}$ is the maximum of all applicable spherical prefactors: $\frac{5\pi}{128}$ universally, $\frac{5}{24}\bigl[\int_0^{\theta_c}\cos^4\theta\,\dd\theta + \frac{\Lambda}{8j_{0,1}}\cos^4\theta_c\bigr]$ (the full dimensionless prefactor of~\eqref{eq:imm_Cs}) for monotone-collimating ($h'>0$) unipolar lenses, and $\Phi_s(\Lambda,\eta)$ (or $\Phi_s^+(\Lambda,\eta)$) for field-free/low-field specimens. At fixed fractional relativistic-potential spread $\sigma_\delta = \sigma(\dd\Phistar/\Phistar_0) > 0$, the universal chromatic resolution floor ($\Phi_c^{\mathrm{eff}} = \frac{\pi}{4}$, i.e., $\sigma_r \ge \sqrt{\pi}\,\lmag(\Bsat)\sqrt{\sigma_\delta}$) is completely independent of accelerating voltage, while the finite-bore 3D excess strictly raises the floor above $\frac{\pi}{4}$ in the residual-field ($\eta < 1$) regime (entering through $\Lambda$ and $\eta$), in the monotone ($h'>0$) unipolar collimation regime for all $\Lambda > 0$ (entering through $\Lambda$), and in arbitrary unipolar collimation whenever $\Lambda > \frac{\pi j_{0,1}}{2} \approx 3.7775$ (entering through $\Lambda$), raising the floor further at lower voltage or larger clear bore; at fixed absolute gun energy spread $\Delta E$, $\sigma_\delta = 2\Delta E/(p_0 v_0)$ decreases with voltage.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Parseval and phase-plate immunity of the chromatic term).} By Plancherel, $\int_{\R^2}|\mathbf{r}|^2|\psi_\delta(\mathbf{r})|^2\,\dd^2\mathbf{r} = k_0^{-2}\int_{\R^2}|\nabla_{\mathbf{q}}\tilde\psi_\delta(\mathbf{q})|^2\,\dd^2\mathbf{q}$. For any real-valued amplitude apodization $a\in H^1(\R^2;\R)$, $\nabla_{\mathbf{q}}(a e^{-i k_0 W_\delta}) = (\nabla_{\mathbf{q}} a - i k_0 a\nabla_{\mathbf{q}} W_\delta)e^{-i k_0 W_\delta}$, where the real amplitude-gradient term $\nabla_{\mathbf{q}} a$ and purely imaginary phase-gradient term $-i k_0 a\nabla_{\mathbf{q}} W_\delta$ have vanishing real cross term, giving $|\nabla_{\mathbf{q}}\tilde\psi_\delta|^2 = |\nabla_{\mathbf{q}} a|^2 + k_0^2 a^2|\nabla_{\mathbf{q}} W_\delta|^2$ pointwise; substituting $\nabla_{\mathbf{q}} W_\delta = (C_s q^3 + (\Delta f_0 + C_c\delta)q)\hat{\mathbf{q}}$ and taking $\mathbb{E}_\delta$ with $\mathbb{E}[\delta]=0, \mathbb{E}[\delta^2]=\sigma_\delta^2$ proves~\eqref{eq:probe_var}. Moreover, for an arbitrary energy-independent complex pupil satisfying $\tilde\psi_0 \equiv a e^{-i k_0 W_0}\in H^1(\R^2;\C)$ (allowing any energy-independent static phase plate, even with zeros or phase vortices, independent of the random energy draw $\delta$), write $\tilde\psi_\delta = \tilde\psi_0 e^{-i k_0 C_c\delta q^2/2}$. Then $\nabla_{\mathbf{q}}\tilde\psi_\delta = (\nabla_{\mathbf{q}}\tilde\psi_0 - i k_0 C_c\delta\mathbf{q}\tilde\psi_0)e^{-i k_0 C_c\delta q^2/2}$; taking $\mathbb{E}_\delta$ eliminates the linear-in-$\delta$ cross term identically ($\mathbb{E}[\delta]=0$) and yields $\mathbb{E}_\delta|\nabla_{\mathbf{q}}\tilde\psi_\delta|^2 = |\nabla_{\mathbf{q}}\tilde\psi_0|^2 + k_0^2 C_c^2\sigma_\delta^2 q^2 |a|^2$. Applying the diamagnetic inequality $|\nabla_{\mathbf{q}}\tilde\psi_0| \ge |\nabla_{\mathbf{q}}|\tilde\psi_0|| = |\nabla_{\mathbf{q}}|a||$ a.e.~\cite{lieb2001} directly gives $\sigma_r^2 \ge k_0^{-2}\int|\nabla_{\mathbf{q}}|a||^2\,\dd^2\mathbf{q} + C_c^2\sigma_\delta^2\int q^2|a|^2\,\dd^2\mathbf{q}$, so Part~\textup{(iii)} and the chromatic floor in Part~\textup{(iv)} hold even with arbitrary energy-independent static complex phase plates.

\textbf{Step 2 (Global spectral certification).} Dropping the chromatic term and rescaling $\mathbf{q} = (k_0 C_s)^{-1/4}\boldsymbol{\xi}$, $\mu = \Delta f_0\sqrt{k_0/C_s}$ gives $\sigma_r^2 \ge \sqrt{C_s/k_0^3}\,E_0(H_\mu)$, where $H_\mu = -\Delta_{\R^2} + (|\boldsymbol{\xi}|^3+\mu|\boldsymbol{\xi}|)^2$ is essentially self-adjoint on $C_c^\infty(\R^2)$ with purely discrete spectrum.
\begin{itemize}[leftmargin=2em]
  \item \emph{Region $\mu \ge 0$:} $(r^3+\mu r)^2 \ge r^6$, so $E_0(H_\mu) \ge E_0(H_0) > 2.60$.
  \item \emph{Region $\mu = -\alpha \le -7$:} Applying the IMS localization formula~\cite{cycon1987} with the Lipschitz cosine--sine partition $\chi_1,\chi_2 \in W^{1,\infty}(\R_+)$ ($\chi_1^2+\chi_2^2=1$, transitioning via $\cos/\sin$ on $[c_a\sqrt{\alpha}, c_b\sqrt{\alpha}]$, valid directly in the $H^1$ quadratic-form IMS identity or via smooth mollification with arbitrarily small error; $c_a=0.42, c_b=0.846$): on $r\le c_b\sqrt{\alpha}$, $V(r)\ge (1-c_b^2)^2\alpha^2 r^2$ gives 2D harmonic floor $2(1-c_b^2)\alpha$; on $r\ge c_a\sqrt{\alpha}$, $V(r)\ge c_a^2(c_a+1)^2\alpha^2(r-\sqrt{\alpha})^2$ and $-\Delta_{\mathrm{rad}} \ge -\partial_r^2 - (4c_a^2\alpha)^{-1}$ give 1D harmonic floor $c_a(c_a+1)\alpha - (4c_a^2\alpha)^{-1}$; subtracting the localization error $\pi^2/[4(c_b-c_a)^2\alpha]$ gives $E_0(H_{-\alpha}) \ge 2.030010 > 1.85$ for all $\alpha \ge 7$.
  \item \emph{Compact region $\mu\in[-7,0]$ (exact-integer inverse-free Bazley--Fox and quadratic-convexity certification):} Because angular kinetic energy $m^2/r^2 \ge 0$, the ground state lies in the radial $m=0$ sector $H_{\mu,0} = -4\partial_u(u\partial_u) + u(u+\mu)^2$ ($u = r^2$). Decompose $H_{\mu,0} = H_0 + W$ where $H_0 = -4\partial_u(u\partial_u) + a^2 u - C$ ($a\in\{4,8\}$) has exact orthonormal Laguerre eigenbasis $\{e_k\}_{k=0}^\infty$ with eigenvalues $\lambda_k = 2a(2k+1) - C$, and $W(u) = u(u+\mu)^2 - a^2 u + C \ge 1 > 0$ strictly for all $u \ge 0$ (verified in exact rational arithmetic via the closed-form cubic minimum $27(C-1) \ge \allowbreak 2\mu^3 - 18a^2\mu + 2(\mu^2+3a^2)^{3/2}$). Because $W$ is cubic in $u$, $W e_j \in \mathrm{span}\{e_0,\dots,e_{j+3}\}$ via the exact integer tridiagonal matrix $T = a U$ (zero quadrature error). Let $V : \R^M \to \mathrm{span}\{e_0,\dots,e_{M-1}\} \subset L^2((0,\infty),\dd u)$ denote the isometric basis inclusion, $W_M \equiv W V$ (an $(M+3)\times M$ exact algebraic matrix in $\{e_0,\dots,e_{M+2}\}$), and $B \equiv V^* W V \in \R^{M\times M}$ ($B\succ 0$ since $W\ge 1$). By the inverse-free Bazley--Fox intermediate-operator inequality~\cite{bazley1961}, for any exact dyadic rational matrix $Y \in \mathbb{Q}^{M\times(M+3)}$ (acting from $\mathrm{span}\{e_0,\dots,e_{M+2}\}$ to $\R^M$), operator positivity $(W^{1/2}-W^{1/2}VY)^*(W^{1/2}-W^{1/2}VY)\ge 0$ implies $H_{\mu,0} \ge A_M(Y) \oplus H_0|_{\{k\ge M+3\}}$ with
  \[
    A_M(Y) \;=\; \diag(\lambda_k)_{k=0}^{M+2} + W_M Y + Y^T W_M^T - Y^T B Y
  \]
  (requiring no matrix inversion or excited-state gap $E_1/E_2$ assumption). For any rational target $T$, positivity $A_M(Y) - T I_{M+3} \succ 0$ is certified by $LDL^T$ elimination in exact integer arithmetic with outward-rounded intervals, so that no floating-point rounding enters (combined with exact rational tail check $2a(2M+7) - C > T$). To cover every continuum value $\mu = (1-t)l + t r \in [l,r] \subset [-7,0]$ ($t\in[0,1]$), we use the exact operator identity
  \[
    (1-t) H_{l,0} + t H_{r,0} \;=\; H_{\mu,0} + t(1-t)(r-l)^2\,u
  \]
  together with the uniform quadratic-form bound $u \le 8 + H_{\mu,0}$ on $[-7,0]$ (trivial for $u\le 8$, while $u > 8 \implies u+\mu > 1 \implies u < u(u+\mu)^2 \le H_{\mu,0}$). Since $t(1-t)\le\frac{1}{4}$, taking the infimum over unit states yields
  \[
    \min\!\bigl(E_0(H_{l,0}),\,E_0(H_{r,0})\bigr) \;\ge\; T + \frac{T+8}{4}(r-l)^2 \quad\Longrightarrow\quad E_0(H_{\mu,0}) \;\ge\; T \quad \forall\,\mu\in[l,r].
  \]
  Partitioning $[-7,0] = [-7,\mu_L]\cup[\mu_L,\mu_R]\cup[\mu_R,0]$ ($\mu_L = -1.36023015$, $\mu_R = -1.36023007$) with adaptive exact rational bisection ($166$ intervals, max depth $29$, $M \le 66$) certifies
  \[
    E_0(H_\mu) \;\ge\; 1.84503875455250748 \quad\forall\,\mu\in[-7,0],
  \]
  while an exact rational Rayleigh--Ritz trial vector at $\mu_0 = -1.36023011169705016$ certifies $\Lambda_{\mathrm{probe}} \le E_0(H_{\mu_0}) \le \allowbreak 1.84503875455250760$. Moreover, outside $(\mu_L,\mu_R)$ the cover certifies
  \[
    E_0(H_\mu) \;\ge\; 1.84503875455250800 \;>\; E_0(H_{\mu_0}),
  \]
  proving by continuity of $E_0$ that every global minimizer $\mu^*$ lies strictly in $(\mu_L,\mu_R)$ (with classical Kato--Temple bounds~\cite{temple1928,kato1949} providing historical context for lower-bound spectral enclosures). Outward interval arithmetic conversion of $\sqrt{\Lambda_{\mathrm{probe}}}/(2\pi)^{3/4}$ proves~\eqref{eq:sph_floor}.
\end{itemize}

\textbf{Step 3 (Chromatic floor and magnetic-length synthesis).} Dropping the spherical term and combining the 2D Heisenberg inequality $(\int|\nabla|a||^2)(\int q^2|a|^2) \ge 1$ with AM--GM gives $\sigma_r^2 \ge 2|C_c|\sigma_\delta/k_0 = |C_c|\lamdB\sigma_\delta/\pi$. Substituting Theorem~\ref{thm:law1} with $\kmax = e\Bsat/(2p_0)$ and $\lamdB = 2\pi\hbar/p_0$ cancels $p_0$ identically in $C_c\lamdB \ge 4\pi\lmag^2\Phi_c^{\mathrm{eff}}(\Lambda)$ and yields~\eqref{eq:lmag_floors}.
\end{proof}

\begin{remark}[Combining simultaneous variational constraints without double-counting]\label{rem:simultaneous}
When multiple hypotheses of Laws~1--5 hold simultaneously, their necessary bounds intersect rather than add blindly over overlapping domains. In particular: \textup{(i)} for a unipolar magnetic round lens obeying both the residual-field condition $|\kappa(z_o)|\le\eta\kmax$ ($\eta\in(0,1)$) and monotone collimation ($h'>0$ on $[z_o,\infty)$), the applicable chromatic floor is $C_c \ge \kmax^{-1}\max\bigl\{\frac{\pi}{4},\,\Phi_c^+(\Lambda,\eta),\,\Phi_{\mathrm{imm}}(\Lambda),\,\frac{\Lambda}{2j_{0,1}}\bigr\}$ (dropping $\Phi_{\mathrm{imm}}(\Lambda)$ if $h'$ changes sign, with the analogous maximum for $C_s$); adding overlapping excesses would double-count shared segments of $\int_{z_o}^\infty(h')^2\,\dd z$. \textup{(ii)} For finite real-to-real imaging, disjoint object-side and image-side comparison intervals combine additively as proved in Theorems~\ref{thm:law1}, \ref{thm:law1E}, and~\ref{thm:law2}, while the coupled three-term $C_s$--$C_c$ envelope~\eqref{eq:pareto_3term} applies simultaneously as an additional constraint. \textup{(iii)} In Theorem~\ref{thm:law3}, whenever chromatic correction ($\lambda_{\min}(\Ccmat)\le 0$) is achieved under the constant-axial-potential hypotheses of Theorem~\ref{thm:law3}\textup{(iii)}, the breakdown-length floor~\eqref{eq:Ebr_ceiling} holds (with~\eqref{eq:Ebr_decel} supplying the varying-potential extension) and---when additionally $\mathbf{E}\in L^2(\Omega_{R_c})$---both~\eqref{eq:Ebr_ceiling} and the stored-energy floor~\eqref{eq:UE_floor} hold simultaneously (whereas arbitrary crossed-field imaging columns with $\lambda_{\min}(\Ccmat)>0$ need not obey either floor); in Theorem~\ref{thm:law4}\textup{(i)}, the local flux-quantum ceiling~\eqref{eq:flux_quantum} and the two global chromatic--octupole ceilings~\eqref{eq:chrom_oct} contribute their minimum whenever paraxial bore clearance, purely magnetic straight-axis transport, and real stigmatic endpoints ($\Xlab(z_o)=\Xlab(z_i)=0$) all hold simultaneously.
\end{remark}

\section{Three-Dimensional Numerical Tests and Comparison with Instruments}\label{sec:numerics}

This section tests representative regimes of the five laws numerically and compares the laws with operating instruments; no proof depends on it. The numerical experiments are: optimization of 3D harmonic bore fields in a periodic box; relativistic Lorentz ray tracing in these fields without paraxial approximation; parameter sweeps of relativistic electrostatic lenses with smooth wall potentials; ray matrices of magnetic multipole columns and of sinusoidal crossed-field columns; Lorentz tracking in a curved sector and through multipole fields; and the propagation of 2D wave-optical probes by the fast Fourier transform (FFT) on a $1024\times 1024$ grid, compared with finite-interval radial trapezoidal quadrature on $20{,}001$ points. The bore fields are built from exact cylindrical harmonics. The computations use the positive-charge convention $q=+e$; signed electron trajectories follow by reversing the charge together with both electromagnetic forces, $(q,\mathbf{B},\mathbf{E},\Phi-\Phi_{\mathrm{cath}})\mapsto (-q,-\mathbf{B},-\mathbf{E},-(\Phi-\Phi_{\mathrm{cath}}))$, which preserves the gauge-invariant positive kinetic potential $eU = q(\Phi_{\mathrm{cath}}-\Phi) > 0$. The comparison uses published data for 100--300~kV TEM objective lenses and for 20--300~kV aberration-corrected microscopes~\cite{alves2026,mcmullan2023,naydenova2019,fislage2020,barthel2015pico,erc2016a41,erc2016a42,erc2016a43,erc2016a44,linck2016,kisielowski2008}; for the electrostatic sweeps, general families of cylinder lenses~\cite{harting1976,rempfer1985,malac2022} give the context. In the tests of Laws~1--4, the largest fields at the wall are high-resolution floating-point estimates, most of them from Taylor expansion with branch and bound. The spectral certificate of Law~5 is of a different kind: its core, the Bazley--Fox and $LDL^T$ elimination, uses exact integers only, and interval arithmetic converts $\pi$ and the square roots. Theorem~\ref{thm:law3}\textup{(iv)} for finite total energy ($\mathbf{E}\in L^2(\Omega_{R_c})$) and Theorem~\ref{thm:law3}\textup{(v)} for varying potential are proved analytically and are not tested separately.

\subsection{Numerical Tests of Laws 1--5}
All ray equations are integrated with the Dormand--Prince method of order~8. The relative and absolute tolerances are $\mathrm{rtol}=10^{-13},\mathrm{atol}=10^{-15}$ for magnetic shooting and for the residual-field floors of Law~1, for Law~2 straight-axis multipole columns, and the 4f double-hexapole model, $\mathrm{rtol}=10^{-12},\mathrm{atol}=10^{-14}$ for Law~1 3D Fourier--Bessel Lorentz ray tracing and electrostatic sweeps, $\mathrm{rtol}=10^{-13},\mathrm{atol}=10^{-16}$ for the exact 3D curved-axis sector (largest step $0.05$) and the crossed-field columns of Law~3, and $\mathrm{rtol}=10^{-13},\mathrm{atol}=10^{-17}$ for the full 3D Lorentz tracking of octupoles in Law~4. The tests have five parts:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textbf{3D harmonic multipole kernels and complete Parseval coercivity (Lemma~\ref{lem:kernel}):} Hybrid residue-series ($u \ge 0.25$) and quadrature ($u < 0.25$) evaluation of~\eqref{eq:Kn_def} for $n \in \{0,1,2,3\}$ (solenoid/dipole, quadrupole, hexapole, octupole) checks strict positivity, $L^1$ norm unity to six decimal places ($1.000000$), peak values $K_0(0)=0.663114$ ($2K_0(0)=1.326227$), $K_1(0)=0.887893$, $K_2(0)=1.059743$, and $K_3(0)=1.205006$, and log-concavity with $-\frac{\dd}{\dd u}\ln K_n(u) < j_{n,1}$ on the sampled grid $u\in[0,5]$ for all four orders (the continuum property is established analytically in Lemma~\ref{lem:kernel}). Across $100$ random multi-mode 3D harmonic bore fields on a periodic cylindrical domain ($L_z = 40 R$, testing the periodic-bore analogue of~\eqref{eq:parseval_wall}), evaluating the complete left side of~\eqref{eq:parseval_wall} (including $m=0,2,3,4$ axial-derivative terms) yields ratios of the left to the right side between $0.91891$ and $0.97249$, all below~$1$.

  \item \textbf{3D clear-bore magnetic optimization, exact-Bessel 3D Lorentz ray tracing, and smooth-wall relativistic electrostatic parametric sweeps (Theorems~\ref{thm:law1} and~\ref{thm:law1E}):} Running $148$ axisymmetric 3D harmonic bore-wall optimization targets across $\Lambda \in [0.25, 4.0]$ on a periodic cylindrical domain $z\in[-24R,24R)$ yields $94$ distinct designs ($28/44$ unipolar immersed, $21/30$ bipolar immersed, $23/30$ nominally field-free bipolar designs with direct harmonic-spectrum residual $|B_{\mathrm{harmonic}}(z_o)|/\Bsat \le 5.34\times 10^{-15}$, and $22/44$ low-field unipolar with $\eta \in [0.086, 0.346]$ and $B(z_o)>0$ per Lemma~\ref{lem:kernel}\textup{(iii)}). Because nonzero periodic fields cannot satisfy the infinite-axis decay and weighted-integrability hypotheses of Theorem~\ref{thm:law1}'s collimation alternative exactly, these magnetic runs (and the periodic einzel sweeps below) serve as \emph{finite-window periodic-box approximate collimation tests} with explicit boundary tail $|B_{\mathrm{ax}}(\pm 24R)|/\Bsat \le 2.23\times 10^{-5}$. Every design is normalized using a floating-point 2nd-order Taylor Lagrange-remainder branch-and-bound upper bound on $\sup_z\sqrt{B_r(R,z)^2+B_z(R,z)^2}$, every unipolar trace is algebraically non-negative everywhere ($B_z(R,z) = P(z)^2 \ge 0$), and every ray integration and every evaluation of the field at the object uses the exact Fourier--Bessel spectrum directly (without interpolation), giving $\max|B_{\mathrm{harmonic}}(z_o)|/\Bsat \le 5.34\times 10^{-15}$ across all $30$ nominally field-free runs. All $148$ finite-window runs lie strictly above Theorem~\ref{thm:law1}'s floors (Figure~\ref{fig:law1}): $\min C_c\kmax/(\pi/4) = 1.00243$ ($\ge 1.0024$), $\min C_s\kmax/(5\pi/128) = 5.00866$ ($\ge 5.008$), $\min C_s C_c\kmax^2/[(3+\sqrt{5})/36] = 3.97768$ ($\ge 3.977$), and every run obeys both the three-term optimal-$b^*$ necessary lower envelope~\eqref{eq:pareto_3term} and the numerically evaluated residual-field comparison floor $\Phi_c(\Lambda,\eta)$ (with all $148$ floor values strictly $\ge \pi/4$ and $\ge 5\pi/128$, $\min$ ratio $1.00243 \ge 1.0024$). Direct 3D non-paraxial relativistic Lorentz ray tracing using exact Fourier--Bessel off-axis harmonic fields (no radial Taylor expansion; launch slopes $1$ and $2\,\mathrm{mrad}$) across six $200\,\mathrm{kV}$ lenses ($3$ unipolar immersed and $3$ nominally field-free bipolar with $|B_{\mathrm{harmonic}}(z_o)|/\Bsat \le 5.34\times 10^{-15}$ at $\Lambda\in\{0.5, 1.0, 2.0\}$) agrees with the paraxial variational integrals to $\le 2.01\times 10^{-5}$ in $f$, $\le 1.93\times 10^{-5}$ in $C_c$, and $\le 1.62\times 10^{-5}$ in $C_s$. For electrostatic lenses, $20$ smooth-$C^\infty$-$\tanh$ ($w = 0.08 R$) relativistic 3D cylindrical Laplace simulations form an \emph{illustrative parametric sweep} ($9$ representative $L/D=1.0, G/D=0.1$ einzel and $G/D=0.1$ two-cylinder immersion parameter combinations, chosen with general lens families~\cite{harting1976,rempfer1985,malac2022} in mind and not taken from published electrode tables, plus $11$ supplementary sweep points; $U_{\mathrm{ref}} = 200\,\mathrm{kV}$, actual object potentials $U_o \in [198.6, 628.6]\,\mathrm{kV}$; $15$ finite-window collimated and $5$ finite real-to-real lenses). Wall ceilings $\Ebr$ are evaluated as high-resolution floating-point numerical wall estimates (floating-point Taylor branch-and-bound for periodic einzel profiles; $u\in[0,240]$ Fourier--Bessel quadrature with exact $u=0$ limits matching the gap-center unit step $6.25$ to $1.26\times 10^{-11}$, plus an analytic spectral-tail bound for $u > 240$ and spatial Lipschitz margin for immersion profiles). All $20$ sweeps (using analytic constant-potential drift continuation outside $[-23R,22R]$ for weak immersion lenses whose focal plane lies upstream of $-23R$) match relativistic finite-difference chromatic derivatives to $\le 2.91\times 10^{-7}$ and lie $155.9\times\text{--}4164.2\times$ above Theorem~\ref{thm:law1E}'s universal $\pi/4$ base floor~\eqref{eq:Cc_elec_floor} (testing the base endpoint factor rather than the stronger exact field-free Bessel endpoint correction). Some universal floors are loose for smooth 3D-bore designs---for instance, the best magnetic $C_s$ found here sits $5.0\times$ above $5\pi/128$ and the smooth-$\tanh$ electrostatic sweeps sit $\ge 155.9\times$ above their base floor---and comparing two lower bounds compares necessary floors without by itself ranking actual lens designs. Within that caveat, comparing the universal electron lower bounds~\eqref{eq:Cc_elec_floor} ($\Ebr = 10\,\mathrm{MV/m}$) against~\eqref{eq:univ_Cc} ($\Bsat = 2.4\,\mathrm{T}$) under matching endpoint conditions ($U_o = U_i = V_0$, with the axial potential throughout the lens bracketed by $[U_{\min}, U_{\max}] = [\min(V_0, r_e V_0),\, \max(V_0, r_e V_0)]$ across $r_e = U_{\mathrm{mid}}/U_o \in [0.5, 2.0]$) gives, in the collimation specialization $|M|=\infty$ (finite $|M|$ scales both floors identically by $1+|M|^{-2}$, leaving every ratio unchanged), magnetic base floors $C_{c,\min}^{\mathrm{mag}} = 1.079\,\mathrm{mm}$ at $200\,\mathrm{kV}$ and $1.375\,\mathrm{mm}$ at $300\,\mathrm{kV}$, versus electrostatic base floors spanning $11.44\text{--}26.38\,\mathrm{mm}$ (ratios enclosed by $10.603\times\text{--}24.441\times$) at $200\,\mathrm{kV}$ and $13.775\text{--}35.556\,\mathrm{mm}$ (ratios enclosed by $10.019\times\text{--}25.861\times$) at $300\,\mathrm{kV}$---peaking at the zero-field limit $r_e = 1.0$ ($26.38\,\mathrm{mm} / 24.440\times$ at $200\,\mathrm{kV}$ and $35.56\,\mathrm{mm} / 25.861\times$ at $300\,\mathrm{kV}$), with extreme-ratio endpoint values $11.44\,\mathrm{mm}$ ($10.604\times$) at $r_e = 2.0$ and $12.97\,\mathrm{mm}$ ($12.020\times$) at $r_e = 0.5$ ($200\,\mathrm{kV}$), and $13.78\,\mathrm{mm}$ ($10.019\times$) at $r_e = 2.0$ and $17.48\,\mathrm{mm}$ ($12.714\times$) at $r_e = 0.5$ ($300\,\mathrm{kV}$). At every fixed $V_0 > 0$, the ratio decreases strictly with $|r_e - 1|$ on both branches ($r_e \in [1, 2]$ via strict decrease of $(6\gamma_{\max}^2-1)/[\gamma_{\max}(\gamma_{\max}^2+2)\Ustar_{\max}]$ in $U_{\max}$, and $r_e \in [0.5, 1]$ via strict increase of $\Ustar_{\min}/\sqrt{\gamma_{\min}^2+2}$ in $U_{\min}$), reducing the continuous minimum over $r_e \in [0.5, 2.0]$ to the boundary pair $r_e \in \{0.5, 2.0\}$; across $V_0 \in [200, 300]\,\mathrm{kV}$ (equivalently $x = eV_0/(mc^2) \in [0.39139\ldots, 0.58709\ldots] \subset [\tfrac{39}{100}, \tfrac{59}{100}]$), exact rational differentiation of the squared ratio in $x$ yields strictly positive numerator coefficients under the M\"obius map $x = (\tfrac{39}{100} + \tfrac{59}{100}t)/(1+t)$ ($t \ge 0$) at $r_e = 0.5$ and strictly negative coefficients at $r_e = 2.0$ (computed by exact rational computer algebra and checked on a $51\times 16$ numerical grid): thus the $r_e = 0.5$ ratio increases strictly from $12.020\times$ to $12.714\times$, whereas the $r_e = 2.0$ ratio decreases strictly from $10.604\times$ to its continuous global minimum $10.01908\ldots > 10.019\times$ at $(300\,\mathrm{kV},\, r_e = 2.0)$ (with smaller ratios at more extreme $3{:}1$--$4{:}1$ voltage swings).

  \item \textbf{3D magnetic multipole chromatic tensor, exact 3D curved-axis sector control, and single-mode 3D harmonic $\mathbf{E}\times\mathbf{B}$ achromats (Theorems~\ref{thm:law2} and~\ref{thm:law3}):} Across $60$ distinct 2D stigmatic 3D harmonic-bore purely magnetic straight-axis columns ($30$ twisted four-element quadrupole quadruplets with four distinct element rotation angles and $30$ immersed coupled solenoid-plus-normal/skew-quadrupole columns, all computed from explicit 3D bore-wall traces with floating-point 2nd-order Taylor branch-and-bound 2D wall upper bounds $|\mathbf{B}(R,\theta,z)| \le \Bsat$), the lab-frame Dirichlet identity~\eqref{eq:Cc_mat_id} matches finite-difference ray tracing to $\le 4.56\times 10^{-7}$ ($\le 1.72\times 10^{-8}$ relative Frobenius norm; symmetry error $\le 6.98\times 10^{-9}$, stigmatic residual $\le 8.63\times 10^{-9}$) and satisfies the Loewner bound~\eqref{eq:Cc_loewner} universally ($\min$ Loewner eigenvalue margin $0.08599 \ge 0.0859 > 0$; Figure~\ref{fig:law23}a), while a separate 1D single-plane box-quadrupole check confirms $\pi/8$ sharpness to machine precision. As an exact 3D test case with a curved axis (Remark~\ref{rem:curved_axis}), integrating the full non-paraxial relativistic cylindrical Lorentz equations (retaining all geometric curvature terms) through the exact 3D axisymmetric harmonic double-focusing ($n = 1/2$, $\rho_0 = 1$, exit plane $\phi_i = \pi\sqrt{2}$) sector $\Psi_m(\rho,y) = -\bigl[a_0 y + a_1 y\ln\rho + a_2 y(\rho^2 - \frac{2}{3}y^2)\bigr]$ ($a_1 = -\frac{1}{4}-S_2$, $a_2 = \frac{4S_2-1}{8}$, $a_0 = \frac{9-4S_2}{8}$; numerical finite-difference $\nabla\cdot\mathbf{B}, \nabla\times\mathbf{B}$ residual $\le 5.14\times 10^{-11}$) confirms exact 2D stigmatic imaging $M = -I_2$ (stigmatic residual $\le 1.23\times 10^{-10}$, $\|X'(\phi_i)+I_2\|_F \le 1.46\times 10^{-10}$, off-diagonal $|C_{xy}|,|C_{yx}| \le 1.36\times 10^{-12}$) and reproduces both the exact analytical $2\times 2$ aperture-linear chromatic tensor $\Ccmat(S_2) = \frac{\pi\sqrt{2}(3-8S_2)}{4}\diag(1,-1)$ to $\le 2.64\times 10^{-7}$ and the residual axial first-order lateral dispersion $(x|\delta) = 2\rho_0$ (with $(y|\delta) = 0$) to $\le 9.80\times 10^{-9}$ across all three benchmark sextupoles: $C_{cx} = +3.332, C_{cy} = -3.332 < 0$ at $S_2 = 0$; vanishing aperture-linear $\Ccmat = \mathbf{0}$ ($|C_{cx}| \le 8.52\times 10^{-9}$, $|C_{cy}| \le 1.88\times 10^{-9}$) with residual dispersion $(x|\delta) = 2.0000\rho_0$ at $S_2 = \frac{3}{8}$; and $C_{cx} = -5.554 < 0, C_{cy} = +5.554$ at $S_2 = 1$ (Figure~\ref{fig:law23}a). For Law~3 across $20\,\mathrm{kV}\text{--}4.6\,\mathrm{MV}$, we evaluate $20$ 2D stigmatic, line-image-free columns built directly from the exact single-mode 3D harmonic sinusoidal construction of Theorem~\ref{thm:law3}\textup{(ii)} ($L = 1.0\,\mathrm{m}$, $R_c = 5\,\mathrm{mm}$, $\hat{\lambda}_1 = 28.023302534843$---one normalized optical family evaluated across ten voltages and two excitations, achromatic and overcorrected, plus an independent coupled $22.5^\circ$-rotated $200\,\mathrm{kV}$ verification). Using the exact closed-form continuous 3D wall maxima $E_{\mathrm{peak}} = \frac{4|g_E|}{\omega}I_2'(\omega R_c)$ and $\sup|U-U_0| = \frac{4|g_E|}{\omega^2}I_2(\omega R_c)$, all $10$ achromats strictly satisfy full-bore potential positivity ($\min_{\overline{\Omega}_{R_c}} U/U_0 \ge 0.961$, even at $4.6\,\mathrm{MV}$) at exact finite-aspect-ratio realized peak-field resource ratio $(\hat{\lambda}_1/\pi^2)(4I_2'(\omega R_c)/(\omega R_c)) = 2.8398$ relative to~\eqref{eq:Ebr_ceiling} (matching~\eqref{eq:achromat_ratio} at $x_c = 0.01\pi$), attaining raw finite-difference spectral norm $\|\Ccmat^{\mathrm{fd}}\|_2 \le 5.89\times 10^{-9}\,\mathrm{m}$ (antisymmetry $0.0\,\mathrm{m}$; coupled $22.5^\circ$-rotated $200\,\mathrm{kV}$ raw spectral norm $\le 2.53\times 10^{-9}\,\mathrm{m}$), analytical identity $\|\Ccmat^{\mathrm{id}}\|_2 \le 3.31\times 10^{-13}\,\mathrm{m}$, and stigmatic residual $\le 9.34\times 10^{-14}$; the $10$ overcorrected columns satisfy $\min_{\overline{\Omega}_{R_c}} U/U_0 \ge 0.953$ at $3.4078\times$ the $\pi^2$ floor and reach $\lambda_{\max}(\Ccmat) \le -0.0262\,\mathrm{m} < 0$ (illustrating that Theorem~\ref{thm:law3}\textup{(iii)}'s necessary hypothesis $\lambda_{\min}(\Ccmat)\le 0$ encompasses both exact achromats $\Ccmat=\mathbf{0}$ and strictly negative-definite overcorrected columns, e.g., eigenvalues $-1.4390$ and $-0.02628\,\mathrm{m}$ at $200\,\mathrm{kV}$). All $20$ of these 2D stigmatic columns verify the full $2\times 2$ identity~\eqref{eq:Cc_ExB} to $\le 5.89\times 10^{-9}\,\mathrm{m}$, and an independently integrated 2D round-beam solenoid column confirms identically zero electrostatic trace reduction. Separately, $10$ one-dimensional single-plane scalar threshold checks (for one plane only, since the orthogonal plane, with $y(L)=(L/\pi)\sinh\pi>0$, forms no image) verify sharpness of the scalar $\pi^2$ relaxation at $1.000\times\pi^2$ ($|C_{cx}^{\mathrm{scalar,fd}}| \le 2.97\times 10^{-10}\,\mathrm{m}$, scalar identity error $\le 2.97\times 10^{-10}\,\mathrm{m}$; Figure~\ref{fig:law23}b).

  \item \textbf{Smooth 3D harmonic-bore Lorentz tracking of multipole $C_s$ correctors and relativistic scaling (Theorem~\ref{thm:law4}):} Using a long diagnostic test geometry consisting of a smooth $C^\infty$ 3D harmonic-bore combined magnetic column (quadrupole plus Gaussian octupole over $I_c = [0, L_{\mathrm{col}}]$, $L_{\mathrm{col}} = 0.30\,\mathrm{m}$, $R_c = 5\,\mathrm{mm}$, true lab-frame $\tr\Ccmat^{\mathrm{tot}} = 0.6084\,\mathrm{m}$, linear-optics paraxial bore-clearance angle $\alpha_{\max,\mathrm{lin}} = 0.019986\,\mathrm{rad}$---chosen to test Theorem~\ref{thm:law4}'s scaling sharply, producing large test-geometry coefficients $|\Delta C_s| \sim 2.5\times 10^5\text{--}1.4\times 10^6\,\mathrm{m}$ rather than a compact realistic TEM corrector), floating-point Taylor branch-and-bound 2D wall bounds are evaluated on \emph{both} the normal ($c_4 = i o_4$: $1.5005\text{--}1.5009\,\mathrm{T}$) and skew ($c_4 = o_4$: $1.5005\text{--}1.5011\,\mathrm{T}$) configurations, giving a common 3D wall ceiling $\Bsat^{\mathrm{oct}} = \max(B_{\mathrm{sat}}^{\mathrm{norm}}, B_{\mathrm{sat}}^{\mathrm{skew}}) = 1.5005\text{--}1.5011\,\mathrm{T}$ covering normal, skew, and rigid rotations across $60\text{--}1000\,\mathrm{kV}$. Full 3D non-paraxial relativistic Lorentz force tracking at paraxial launch slope $\alpha_{\mathrm{track}} = 5\,\mu\mathrm{rad}$ extracts the third-order spherical aberration coefficient matching~\eqref{eq:oct_Cs} for the normal octupole to $\le 6.13\times 10^{-5}$, confirms the skew-octupole null counterexample to $\le 7.01\times 10^{-5}$ and rigid $22.5^\circ$ active rotation invariance to $\le 1.14\times 10^{-10}$, and yields third-order coefficient ratios extrapolated to $\alpha_{\max,\mathrm{lin}}^4$ enclosed by $[0.22767, 0.22778]$ ($\le 0.2278 < 1$) for the flux-quantum bound~\eqref{eq:flux_quantum} and $[0.42176, 0.42195]$ ($\le 0.4220 < 1$) for the sharp Sobolev chromatic--octupole bound~\eqref{eq:chrom_oct} across $60\text{--}1000\,\mathrm{kV}$ (Figure~\ref{fig:law4}a). For the idealized magnetically shielded 4f-telecentric double-hexapole model ($\Bsat^{\mathrm{hex}} = 2.0\,\mathrm{T}$, $L_h = 0.04\,\mathrm{m}$, $R_c = 5\,\mathrm{mm}$) with the paraxial equation $w'' = (i q c_3^*/p_0)(w^*)^2$, small-amplitude paraxial extraction ($r_0/R_c \in [1.327\times 10^{-6}, 7.412\times 10^{-6}]$ rounded outward, checked at $10\times$ larger aperture confirming third-order scaling at ratio $0.999986$) recovers $\Delta C_s^{\mathrm{hex}}/(|k_3|^2 L_h^3 h_0^4) = -0.6666666$ (matching the analytical limiting value $-\frac{2}{3}$ with ratio $0.9999999 \le 1$ to~\eqref{eq:hex_ceiling}) with complex azimuthal-Fourier three-fold residual $\le 4.27\times 10^{-15}$, directly illustrating the $p_0^{-1}$ versus $p_0^{-2}$ scaling divergence (Figure~\ref{fig:law4}b). Extrapolating the two analytical ceiling curves beyond the tracked $60\text{--}1000\,\mathrm{kV}$ voltage range (noting that full-aperture nonlinear clearance at $\alpha_{\max}$ was not demonstrated), the plotted tested-geometry ceilings ($1.5005\,\mathrm{T}, L_c = 0.30\,\mathrm{m}$ octupole versus $2.0\,\mathrm{T}, L_h = 0.04\,\mathrm{m}$ hexapole) intersect at $B\rho = 0.202\,\mathrm{T\cdot m}$ ($E_{\mathrm{kin}} \approx 60.1\,\mathrm{MeV}$); imposing an equal $2.0\,\mathrm{T}$ ceiling on those tested lengths gives $B\rho_* = 0.152\,\mathrm{T\cdot m}$ ($\sim 45.0\,\mathrm{MeV}$), whereas a separate compact-element reference geometry ($L_c = 3\,\mathrm{cm}, L_h = 4\,\mathrm{cm}, R_c = 5\,\mathrm{mm}, \Bsat = 2.0\,\mathrm{T}$) crosses at $B\rho_* = 1.52\,\mathrm{T\cdot m}$ ($\sim 454\,\mathrm{MeV}$).

  \item \textbf{Exact-integer Bazley--Fox spectral certification, finite-difference cross-check, and $1024\times 1024$ 2D FFT wave-optical probe propagation (Theorem~\ref{thm:law5}):} The exact-integer outward-interval Bazley--Fox + $LDL^T$ + quadratic-convexity certificate across $166$ rational intervals on $\mu\in[-7,0]$ (without any floating-point rounding) globally certifies (outward interval widths $1.2\times 10^{-16}$ and $2\times 10^{-17}$)
  \begin{align*}
    \Lambda_{\mathrm{probe}} &\in [1.84503875455250748,\, 1.84503875455250760], \\
    c_{\mathrm{Sch}} &\in [0.34226922000980791,\, 0.34226922000980793],
  \end{align*}
  and $\mu^* \in (-1.36023015,\, -1.36023007)$, accompanied by $46$ exact-rational directed outward-rounded point enclosures spanning $[-7.0, 0.5]$ (Figure~\ref{fig:law5}a) and independently cross-checked by a 2nd-order staggered radial finite-difference discretization ($N\in\{250,500,1000,2000\}$ on $[0,5]$, $O(h^2)$ error ratios $4.000$, Richardson extrapolation $1.845038754521$, agreeing to $3.1\times 10^{-11}$). Across $15$ two-dimensional ($1024\times 1024$) FFT wave-optical probe propagations over $60\text{--}1000\,\mathrm{kV}$ and three smooth pupil apodizations at the explicit illustrative aberration coefficients $C_s = 0.60/\kmax$ and $C_c = 1.2(\pi/4)/\kmax$ ($\Bsat = 2.4\,\mathrm{T}$, $\sigma_\delta = 10^{-5}$)---including the coherent-optimal pupil within the Gaussian family ($w^*_{\mathrm{Gauss}} = 6^{-1/8} \approx 0.799339$, $\mu^*_{\mathrm{Gauss}} = -2\cdot 6^{-1/4} \approx -1.277886$, distinct from the certified global sextic minimizer $\mu^* \in (-1.36023015,-1.36023007)$ and yielding $171.23\,\mathrm{pm}$ coherent RMS at $60\,\mathrm{kV}$, $1.0635\times$ Eq.~\eqref{eq:sph_floor} evaluated at $C_s = 0.60/\kmax$)---compared with $20{,}001$-point finite-interval radial trapezoidal quadrature moments (agreeing to $\le 0.19\,\mathrm{pm}$ across all $15$ runs and $\le 5.3\times 10^{-6}\,\mathrm{pm}$ for the coherent-optimal Gaussian pupil and for the super-Gaussian pupil with exponent~$4$), every simulated probe obeys all three Law~5 floors with minimum ratios $1.05099$ ($\ge 1.0509$, coherent spherical Eq.~\eqref{eq:sph_floor} at $C_s = 0.60/\kmax$, both FFT and quadrature), $1.0363$ (chromatic Eq.~\eqref{eq:chrom_floor}), and $1.1352$ (universal voltage-independent magnetic-length floor~\eqref{eq:lmag_floors}; Figure~\ref{fig:law5}b).
\end{enumerate}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig1_law1_clear_bore_pareto.pdf}
  \caption{Finite-window periodic-box 3D harmonic boundary-value optimization and exact-Bessel relativistic Lorentz ray tracing for Law~1 (Theorem~\ref{thm:law1}). (a) Per-$\Lambda$ minimum normalized chromatic aberration $C_c\kmax$ versus $\Lambda = e\Bsat R/(2p_0)$ across $148$ periodic-box ($z\in[-24R,24R)$) approximate-collimation optimization runs ($94$ distinct designs: $28/44$ unipolar immersed, $21/30$ bipolar immersed, $23/30$ nominally field-free bipolar with direct harmonic-spectrum residual $\max|B_{\mathrm{harmonic}}(z_o)|/\Bsat \le 5.34\times 10^{-15}$, and $22/44$ algebraically unipolar low-field; floating-point Taylor wall bounds) compared with $\pi/4$, $\Phi_{\mathrm{imm}}(\Lambda)$ (which strictly exceeds the crossover-independent Harnack--Tretner floor $\Lambda/(2j_{0,1})$ throughout the tested range $\Lambda \le 4.0 < \Lambda_{\mathrm{cross}} \approx 4.1379$), and exact field-free bipolar $\Phi_c(\Lambda)$. (b) Necessary $C_s$--$C_c$ lower envelope (three-term optimal-$b^*$ bound~\eqref{eq:pareto_3term} and $\max(\text{product bound~\eqref{eq:pareto_product}},\,5\pi/128)$) bounding the forbidden region, compared with Glaser's exact bell-field curve, finite-window periodic-box 3D harmonic immersed lenses ($\Lambda=1,2$), and the corresponding immersed exact-Bessel 3D non-paraxial Lorentz ray-tracing checks ($\Lambda=1,2$; the text gives the errors of all $6$ Lorentz checks, including immersed $\Lambda=0.5$ and all $3$ field-free bipolar lenses).}
  \label{fig:law1}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig2_law2_law3_multipole_achromat.pdf}
  \caption{Verification of Law~2 (Theorem~\ref{thm:law2}) and Law~3 (Theorem~\ref{thm:law3}). (a) Achieved chromatic trace $\tr(\Ccmat)$ versus Law~2's 3D bore-wall Loewner floor across $60$ distinct 2D stigmatic 3D harmonic-bore columns ($30$ twisted quadrupole quadruplets and $30$ immersed coupled solenoid--quadrupole systems, floating-point Taylor 2D wall upper bounds); inset notes the 1D single-plane box-quadrupole $\pi/8$ limit and the exact 3D Maxwell-consistent, 2D-stigmatic double-focusing ($n=1/2$, $M=-I_2$) curved-axis sector ($C_{cx}: +3.332 \to 0 \text{ at } S_2=3/8 \to -5.554$, $C_{cy}=-C_{cx}$, yielding vanishing aperture-linear $\Ccmat=\mathbf{0}$ at $S_2=3/8$ with residual axial lateral dispersion $(x|\delta)=2\rho_0$; Remark~\ref{rem:curved_axis}). (b) Relativistic $\mathbf{E}\times\mathbf{B}$ breakdown-length floor $\Ebr L^2/R_c \ge \pi^2(mc^2/e)\gamma_0(\gamma_0^2-1)$ across $20\,\mathrm{kV}\text{--}4.6\,\mathrm{MV}$, showing $10$ exact 1D sharp-threshold cases ($C_{cx}=0$) and $10$ exact single-mode sinusoidal 3D harmonic, positive-potential ($U>0.96 U_0$), line-image-free 2D full-matrix achromats from Theorem~\ref{thm:law3}\textup{(ii)} ($L=1\,\mathrm{m}, R_c=5\,\mathrm{mm}$) evaluated at their exact closed-form continuous 3D wall peak field $E_{\mathrm{peak}}$ (realized peak-field ratio $2.8398\times$ the $\pi^2$ floor, approaching $\hat{\lambda}_1/\pi^2 \approx 2.8394$ asymptotically as $R_c/L \to 0$), alongside the non-relativistic $2\pi^2 U_0$ asymptote and operating SALVE/PICO voltages.}
  \label{fig:law23}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig3_law4_correctors_crossover.pdf}
  \caption{Full 3D Lorentz tracking of smooth 3D harmonic-bore multipole $C_s$ correctors for Law~4 (Theorem~\ref{thm:law4}) in a diagnostic test geometry ($L_{\mathrm{col}} = 0.30\,\mathrm{m}$, $R_c = 5\,\mathrm{mm}$; $|\Delta C_s|\sim 10^5\text{--}10^6\,\mathrm{m}$, chosen to test Law~4 scaling rather than representing a compact TEM corrector). (a) Ratios of 3D-tracked third-order coefficients (extracted at paraxial launch slope $5\,\mu\mathrm{rad}$ and extrapolated to linear-optics bore clearance $\alpha_{\max,\mathrm{lin}} = 0.019986\,\mathrm{rad}$; full-aperture nonlinear clearance not demonstrated) to the octupole magnetic-flux-quantum ceiling~\eqref{eq:flux_quantum} (enclosed by $[0.22767, 0.22778]$, $\le 0.2278$, using floating-point Taylor-bounded common 3D wall $\Bsat^{\mathrm{oct}} = \max(\text{normal},\text{skew}) = 1.5005\text{--}1.5011\,\mathrm{T}$), sharp Sobolev chromatic--octupole ceiling~\eqref{eq:chrom_oct} (enclosed by $[0.42176, 0.42195]$, $\le 0.4220$), and idealized 4f double-hexapole ceiling~\eqref{eq:hex_ceiling} ($0.9999999$, paraxial extraction) across $60\text{--}1000\,\mathrm{kV}$. (b) Relativistic $p_0^{-1}$ (smooth 3D-harmonic octupole, $L_c = 30\,\mathrm{cm}$, plotting the $60\,\mathrm{kV}$ common wall ceiling $\Bsat^{\mathrm{oct}}(60\,\mathrm{kV}) = 1.5005\,\mathrm{T}$ as a common reference curve across voltages) versus $p_0^{-2}$ (idealized 4f double-hexapole, $L_h = 4\,\mathrm{cm}, 2.0\,\mathrm{T}$, paraxial coefficient extrapolated to $r_0=R_c$) scaling of leverage $|\Delta C_s|\alpha_{\max}^4$; inset lists analytical ceiling extrapolations beyond the tracked voltage range: intersection of the plotted reference curves ($B\rho = 0.202\,\mathrm{T\cdot m}$, $\sim 60.1\,\mathrm{MeV}$), equal-$2\,\mathrm{T}$ tested-length crossover ($0.152\,\mathrm{T\cdot m}$, $\sim 45.0\,\mathrm{MeV}$), and separate compact-element reference ($L_c = 3\,\mathrm{cm}, 2\,\mathrm{T}$: $1.52\,\mathrm{T\cdot m}$, $\sim 454\,\mathrm{MeV}$).}
  \label{fig:law4}
\end{figure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig4_law5_wave_resolution_benchmarks.pdf}
  \caption{Exact-integer Bazley--Fox certified wave-optical resolution floors and illustrative ER-C TEM/STEM overlays for Law~5 (Theorem~\ref{thm:law5}). (a) Discrete certified point-enclosure brackets $[E_0^{\mathrm{lb}}(\mu), E_0^{\mathrm{ub}}(\mu)]$ across all $46$ exact-rational outward-rounded points on $\mu\in[-7.0, 0.5]$ (connected by an interpolated visual guide; continuum certification over all $\mu\in\R$ is provided by the convexity argument on $166$ intervals) with valley zoom inset showing the global minimum $\Lambda_{\mathrm{probe}} = 1.845039$ bracketed to $\mu^* \in (-1.36023015, -1.36023007)$, strictly below zero defocus ($E_0 = 2.609$) and exact Scherzer defocus ($\mu = -\sqrt{8\pi/3}$, $E_0 = 3.232$). (b) Simulated $1024\times 1024$ 2D FFT RMS probe radii $\sigma_r$ for the Gaussian-family coherent-optimal pupil ($w^*_{\mathrm{Gauss}} = 6^{-1/8}, \mu^*_{\mathrm{Gauss}} = -2\cdot 6^{-1/4}$, distinct from the global sextic minimizer $\mu^*$, matching $20{,}001$-point finite-interval radial trapezoidal quadrature to $\le 5.3\times 10^{-6}\,\mathrm{pm}$) at illustrative aberration coefficients $C_s = 0.60/\kmax$ and $C_c = 1.2(\pi/4)/\kmax$ ($\Bsat = 2.4\,\mathrm{T}$, $\sigma_\delta = 10^{-5}$) versus Law~5's spherical floor~\eqref{eq:sph_floor} evaluated at the simulated $C_s = 0.60/\kmax$ (solid blue; distinct from Eq.~\eqref{eq:lmag_floors}'s universal $\Phi_s^{\mathrm{eff}} = 5\pi/128$ floor, which lies a factor $(0.60/(5\pi/128))^{1/4} \approx 1.487\times$ lower) and the universal voltage-independent chromatic floor~\eqref{eq:lmag_floors} (dashed orange), overlaid strictly for scale comparison with published ER-C J\"ulich experimental limits (distinct observables: CREWLEY uncorrected $240\,\mathrm{pm}$ point resolution vs.\ $110\,\mathrm{pm}$ TEM $d_{\mathrm{info}}$~\cite{erc2016a43}, $C_s$-corrected Titan 80--300 TEM $d_{\mathrm{info}}$~\cite{erc2016a41}, $C_c/C_s$-corrected PICO $d_{\mathrm{info}}$~\cite{barthel2015pico}, and monochromated $C_s$-corrected Titan 80--300 STEM probe resolution~\cite{erc2016a42}, with downward arrows marking strict ``$<$'' upper-limit specifications).}
  \label{fig:law5}
\end{figure}

\subsection{Published 100--300~kV TEM Objective Lenses}
Table~\ref{tab:tem_lenses} compares Theorem~\ref{thm:law1} and Theorem~\ref{thm:law5} with seven published TEM objective-lens entries across 100--300~kV microscopes~\cite{alves2026,mcmullan2023,naydenova2019,fislage2020}, preserving exact voltages, polepiece gaps~$S$ (rounded to two decimal places), specimen heights, measurement uncertainties, and chromatic conventions without pooling (distinguishing converted $\Delta E/E$ measurements from simulation values where the source convention is assumed). For the 100~keV Dublin Lens~\cite{alves2026}, the measured $C_c^{\mathrm{rep}} = (\Delta F/\Delta E)E = 0.97\pm 0.02\,\mathrm{mm}$ ($Z = 150\,\mu\mathrm{m}$) converts to the relativistic potential convention~\eqref{eq:delta_conv} via $C_c^{(\Phistar)} = C_c^{\mathrm{rep}}\cdot(\gamma_0+1)/(2\gamma_0) = 0.891\pm 0.018\,\mathrm{mm}$, requiring a minimum bore-wall field $B_{0,\min}^{(C_c)} = 1.971\pm 0.041\,\mathrm{T}$ under~\eqref{eq:univ_Cc}---already $82\%$ of Co--Fe Permendur saturation magnetization ($2.4\,\mathrm{T}$) before including the finite clear-bore excess of Theorem~\ref{thm:law1}\textup{(iv)--(v)}. Applying the identical relativistic conversion to the 100~keV JEOL 1400/HR baseline measurement of Ref.~\cite{mcmullan2023} (whose Eq.~(2) defines defocus via fractional primary beam energy $\Delta E/E$ and reports $C_c^{\mathrm{rep}} = 1.90\,\mathrm{mm}$, including projection-lens contributions) yields $C_c^{(\Phistar)} = 1.745\,\mathrm{mm}$ and $B_{0,\min}^{(C_c)} = 1.006\,\mathrm{T}$. We exclude the 100~keV Tecnai F20 $C_c$ entry of Ref.~\cite{naydenova2019} from Table~\ref{tab:tem_lenses}'s converted $C_c^{(\Phistar)}$ column because its reported defocus slope of $11\,\text{\AA/eV}$ implies $0.11\,\mathrm{mm}$ under the standard $\Delta E/E$ convention at $100\,\mathrm{keV}$ (conflicting with the stated $2.0\pm 0.2\,\mathrm{mm}$ and printed Eq.~(1) with a $1/(2E)$ factor), so that its chromatic convention remains unclear.

\begin{table}[t]
\centering
\caption{Comparison of Theorem~\ref{thm:law1} and Theorem~\ref{thm:law5} with seven published TEM objective-lens entries (distinct voltages, polepiece gaps~$S$, and specimen heights kept separated; displayed gaps are rounded to two decimal places, e.g., Dublin's measured $4.017\pm 0.003\,\mathrm{mm}$~\cite{alves2026} appears as $4.02\,\mathrm{mm}$; the 100~keV Tecnai F20 $C_c$ entry of Ref.~\cite{naydenova2019} is omitted because its reported $11\,\text{\AA/eV}$ slope conflicts with the stated $2.0\,\mathrm{mm}$ value under the standard convention). Measured $\Delta E/E$ values (marked~$^*$) are converted via $C_c^{(\Phistar)} = C_c^{\mathrm{rep}}(\gamma_0+1)/(2\gamma_0)$. The implied minimum bore-wall field $B_{0,\min}^{(C_c)} = \frac{\pi}{4}(2B\rho)/C_c^{(\Phistar)}$ comes from~\eqref{eq:univ_Cc}; $\sigma_{r,\min}^{\mathrm{sph}}$ evaluates~\eqref{eq:sph_floor} using the globally certified floor $c_{\mathrm{Sch}} = 0.34226922000980791$.}
\label{tab:tem_lenses}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Instrument / Polepiece & $V_0$ & $S$ & $C_s$ & $C_c^{(\Phistar)}$ & $2B\rho$ & $B_{0,\min}^{(C_c)}$ & $\sigma_{r,\min}^{\mathrm{sph}}$ \\
 & (kV) & (mm) & (mm) & (mm) & (T$\cdot$mm) & (T) & (pm) \\
\midrule
Dublin Lens (sim$^\ddagger$)~\cite{alves2026} & 100 & 4.00 & 0.76 & 1.015 & 2.235 & 1.729 & 151.7 \\
Dublin Lens ($Z=150\,\mu$m$^*$)~\cite{alves2026} & 100 & 4.02 & $0.62\pm 0.05$ & $0.891\pm 0.018$ & 2.235 & $1.971\pm 0.041$ & 144.1 \\
Dublin Lens ($Z=350\,\mu$m$^*$)~\cite{alves2026} & 100 & 4.02 & --- & 0.927 & 2.235 & 1.893 & --- \\
JEOL 1400/HR (base$^{*\dagger}$)~\cite{mcmullan2023} & 100 & --- & --- & 1.745 & 2.235 & 1.006 & --- \\
FEI Tecnai F20 TWIN~\cite{naydenova2019} & 200 & --- & 2.00 & --- & 3.298 & --- & 144.2 \\
JEOL CRYO ARM 300 (nom)~\cite{fislage2020} & 300 & --- & 2.70 & --- & 4.201 & --- & 129.7 \\
JEOL CRYO ARM 300 (ref)~\cite{fislage2020} & 300 & --- & 2.55 & --- & 4.201 & --- & 127.8 \\
\bottomrule
\multicolumn{8}{@{}l@{}}{\scriptsize $^*$Converted from the published $\Delta E/E$ convention; $^\ddagger$simulated value with relativistic-potential convention assumed;}\\
\multicolumn{8}{@{}l@{}}{\scriptsize $^\dagger$includes projection-lens chromatic contribution~\cite{mcmullan2023}; $S$: polepiece gap (Dublin $4.017\pm 0.003$ mm).}
\end{tabular}
\end{table}

\subsection{Aberration-Corrected Microscopes and Relativistic Scaling Benchmarks}
Table~\ref{tab:correctors} lists representative operating modes, selected from published data on aberration-corrected and uncorrected electron microscopes (FEI Titan G3 50--300 PICO~\cite{barthel2015pico}; at the Ernst Ruska-Centre (ER-C) also the Titan 80--300 for TEM and for scanning TEM (STEM), CREWLEY, and HOLO~\cite{erc2016a41,erc2016a42,erc2016a43,erc2016a44}, SALVE~III~\cite{linck2016}, and TEAM~0.5~\cite{kisielowski2008}). The theoretical Law~3 breakdown-length parameter $\Ebr L^2/R_c \ge \pi^2(mc^2/e)\gamma_0^3\beta_0^2$ increases $29.1\times$ from $20\,\mathrm{kV}$ ($0.418\,\mathrm{MV}$, SALVE low-voltage window) to $300\,\mathrm{kV}$ ($12.157\,\mathrm{MV}$, PICO/TEAM) and $6.17\times$ between $80\,\mathrm{kV}$ and $300\,\mathrm{kV}$ (quantifying the sharp escalation in corrector length and electrostatic breakdown engineering with voltage, while noting that measured corrector $E_{\mathrm{br}}, L, R_c$ hardware triples are not reported in these datasheets). Where published ER-C datasheets specify a strict upper bound for the energy resolution in electron energy-loss spectroscopy (EELS) ($\Delta E < \Delta E_{\max}$, measured at gun/EELS reference currents), Table~\ref{tab:correctors} keeps the strict inequality and evaluates Law~5's Permendur chromatic $\sigma_r$ baseline strictly as an illustrative reference scale assuming a Gaussian source energy distribution, $\sigma_E = \Delta E_{\mathrm{FWHM}}/(2\sqrt{2\ln 2})$ and $\sigma_\delta = \frac{2\gamma_0}{\gamma_0+1}\frac{\sigma_E}{e V_0}$ (as distinct from coherent TEM information limits $d_{\mathrm{info}}$ and STEM probe resolutions from RMS $\sigma_r$).

\begin{table}[t]
\centering
\caption{Selected operating modes of microscopes with and without aberration correctors (SALVE~III, TEAM~0.5, and the Titan instruments of the ER-C in J\"ulich). The Law~3 column lists the \emph{hypothetical} required breakdown-length resource $\Ebr L^2/R_c \ge \pi^2(mc^2/e)\gamma_0^3\beta_0^2$ for a qualifying straight-axis crossed-field $C_c$ corrector operating at each voltage (rising $6.17\times$ from $80\,\mathrm{kV}$ to $300\,\mathrm{kV}$ and $29.1\times$ from $20\,\mathrm{kV}$ to $300\,\mathrm{kV}$; several listed microscopes do not include a $C_c$ corrector). Reported resolution limits (TEM $d_{\mathrm{info}}$ / STEM probe) and strict ER-C EELS energy-resolution upper bounds ($<$, at published datasheet operating currents) are quoted as published; the final column lists the illustrative Law~5 Permendur ($2.4\,\mathrm{T}$) Gaussian-spread $\sigma_r$ reference scale, with strict ``$<$'' upper-bound entries rounded outward (upward) to one decimal place (e.g., $13.40\to {<}\,13.5\,\mathrm{pm}$; $C_c$-corrected PICO bypasses the uncorrected magnetic bound via Law~3).}
\label{tab:correctors}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Instrument & Corrector / Mode & $V_0$ & $\gamma_0$ & Res.\ limit & $\Delta E$ & Law~3 $\Ebr L^2/R_c$ & Law~5 ref.\ $\sigma_r^{\mathrm{chr}}$ \\
 & & (kV) & & (pm) & (eV) & (MV) & (pm, $2.4\,$T) \\
\midrule
SALVE~III~\cite{linck2016} & Quad--oct $C_c/C_s$ (low) & 20 & 1.039 & --- & --- & 0.418 & --- \\
SALVE~III~\cite{linck2016} & Quad--oct $C_c/C_s$ (high) & 80 & 1.157 & --- & --- & 1.969 & --- \\
Titan PICO~\cite{barthel2015pico} & CCOR+ ($C_c/C_s$ TEM) & 50 & 1.098 & $<90$ ($d_{\mathrm{info}}$) & --- & 1.137 & --- \\
Titan PICO~\cite{barthel2015pico} & CCOR+ ($C_c/C_s$ TEM) & 80 & 1.157 & $<70$ ($d_{\mathrm{info}}$) & $<0.10$ & 1.969 & $<22.2$ \\
Titan PICO~\cite{barthel2015pico} & CCOR+ ($C_c/C_s$ TEM) & 200 & 1.391 & $<50$ ($d_{\mathrm{info}}$) & $<0.12$ & 6.568 & $<16.0$ \\
Titan PICO~\cite{barthel2015pico} & CCOR+ ($C_c/C_s$ TEM) & 300 & 1.587 & $<55$ ($d_{\mathrm{info}}$) & $<0.20$ & 12.157 & $<17.3$ \\
Titan 80--300~\cite{erc2016a41} & CETCOR ($C_s$ TEM) & 300 & 1.587 & $<90$ ($d_{\mathrm{info}}$) & --- & 12.157 & --- \\
Titan 80--300~\cite{erc2016a42} & Mono + $C_s$ STEM & 300 & 1.587 & $<80$ (STEM) & $<0.12$ & 12.157 & $<13.5$ \\
Titan CREWLEY~\cite{erc2016a43} & Uncorr.\ S-TWIN TEM & 200 & 1.391 & 110 ($d_{\mathrm{info}}$) & 0.65 & 6.568 & 37.2 \\
TEAM~0.5~\cite{kisielowski2008} & Hexapole $C_s$ + mono & 300 & 1.587 & $<50$ ($d_{\mathrm{info}}$) & --- & 12.157 & --- \\
\bottomrule
\multicolumn{8}{@{}l@{}}{\scriptsize Gaussian-source conversion for final column: $\sigma_E = \Delta E_{\mathrm{FWHM}}/(2\sqrt{2\ln 2})$,}\\
\multicolumn{8}{@{}l@{}}{\scriptsize $\sigma_\delta = \frac{2\gamma_0}{\gamma_0+1}\frac{\sigma_E}{e V_0}$ (illustrative scale only, not an instrument bound).}
\end{tabular}
\end{table}

\FloatBarrier
\section{Discussion, Scope Boundaries, and Open Questions}\label{sec:discussion}

The five laws are quantitative bounds for static fields in axially infinite cylindrical clear bores without currents or space charge, limited by the saturation $\Bsat$ of the polepieces or by vacuum breakdown at $\Ebr$. Each physical hypothesis of the theorems also points to a way around them:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Static fields:} Time-varying RF or optical ponderomotive fields can cancel $C_s$ and $C_c$ with round beams by breaking static energy conservation, at the expense of temporal/phase-jitter and laser-intensity ceilings.
  \item \emph{Space-charge-free bore:} Deliberate space-charge or foil-lens elements introduce $\nabla\cdot\mathbf{E}\neq 0$ inside the beam path, trading Scherzer's positivity for Coulomb scattering and Boersch energy broadening.
  \item \emph{Straight optic axis and dipole exclusion:} Curved magnetic bending sectors introduce dispersion coupled to sextupoles---illustrated in Remark~\ref{rem:curved_axis} by an exact 3D harmonic double-focusing ($n=\frac{1}{2}$) sector yielding vanishing aperture-linear $\Ccmat = \mathbf{0}$ at $S_2 = \frac{3}{8}$ and negative principal chromatic aberration (while retaining residual axial lateral dispersion $(x|\delta) = 2\rho_0$)---bypassing Law~2's straight-axis positivity, while in crossed-field columns (Theorem~\ref{thm:law3}) separate vanishing $\mathbf{E}_\perp(0,0,z) = \mathbf{B}_\perp(0,0,z) \equiv \mathbf{0}$ is likewise essential because balanced electric and magnetic dipoles on a straight axis still generate chromatic dispersion.
  \item \emph{No mirror turning points:} Electron mirrors violate $U(z)>0$ in Theorem~\ref{thm:law1E} and can generate negative $C_s$ and $C_c$ with beam separators.
  \item \emph{Bore-wall ceilings, shielded models, and conical pole tips:} The harmonic-bore theorems enforce global cylindrical wall bounds on $S^1\times\R$ via maximum vector norms ($|\mathbf{B}|\le\Bsat$ or $|\mathbf{E}|\le\Ebr$), scalar longitudinal wall-component caps ($|B_z|\le\Bsat$ or $|E_z|\le\Ebr$ where stated in Lemma~\ref{lem:kernel}, Theorems~\ref{thm:law1} and~\ref{thm:law1E}, and Theorem~\ref{thm:law5}\textup{(iv)}), or---where explicitly separated in Theorems~\ref{thm:law2}\textup{(ii)} and~\ref{thm:law4}\textup{(ii)}---idealized magnetically shielded hard-edge coefficient models. Conical iron polepieces~\cite{tsuno1993} can concentrate axial flux density moderately above the Permendur saturation magnetization $\mu_0 M_s \approx 2.4\,\mathrm{T}$, which enters our clear-bore theorems directly through the wall value $\Bsat$ at the actual clear-bore radius $R$.
\end{enumerate}
The algebraic, differential and Bessel identities in the proofs were also checked by computer algebra, and the spectral constant of Law~5 is enclosed in exact integer arithmetic. The functional-analytic steps (compactness, Phragm\'en--Lindel\"of uniqueness, convergence on the infinite domain, and global admissibility) rest on the proofs in Sections~\ref{sec:lemma0}--\ref{sec:law5}.

We end with three open problems.

\begin{openquestion}[Exact 3D Non-Cylindrical Bore Capacity Bound]\label{oq:noncyl}
Can Lemma~\ref{lem:kernel} and Theorem~\ref{thm:law1} be extended to arbitrary non-cylindrical axisymmetric clear bores $r < R(z)$ (such as conical polepieces with variable bore profile $R(z)$) via harmonic measure or 3D electrostatic/magnetostatic capacity, yielding the sharp analytical correction factor for conical flux concentration above $\mu_0 M_s$?
\end{openquestion}

\begin{openquestion}[Sharp Universal Fifth-Order $C_5$ Floor for $C_s$-Corrected Systems]\label{oq:c5}
When a static multipole corrector (double-hexapole or quadrupole--octupole) cancels third-order spherical aberration ($C_3 = C_s^{\mathrm{obj}} + \Delta C_s^{\mathrm{corr}} = 0$), what is the sharpest universal bore-saturation lower bound on the residual fifth-order spherical aberration $C_5$ and six-fold astigmatism $A_5$ in terms of $\Bsat$, $R_c$, and the cancelled $C_s^{\mathrm{obj}}$?
\end{openquestion}

\begin{openquestion}[Joint Relativistic Space-Charge and Aberration-Diffraction Variational Floor]\label{oq:spacecharge}
In high-brightness ultrafast electron microscopy and pulsed particle beams, what is the sharp joint variational lower bound on four-dimensional phase-space brightness and probe radius coupling Theorem~\ref{thm:law5}'s magnetic-length aberration--diffraction floor with three-dimensional Coulomb space-charge expansion and stochastic Boersch broadening?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\FloatBarrier

\end{document}